\documentclass[10pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=24mm,bottom=25mm,headheight=15pt,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,tikz,microtype}
\usepackage{fancyhdr,enumitem,listings}
\definecolor{navy}{RGB}{24,56,89}
\definecolor{teal}{RGB}{0,105,105}
\colorlet{greenblue}{teal}
\colorlet{deep}{teal}
\colorlet{sea}{teal}
\definecolor{rust}{RGB}{148,65,21}
\newcommand{\imptext}[1]{\textbf{#1}}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\sub}[1]{\leavevmode\par\smallskip\noindent\textbf{#1.}\quad}
\definecolor{brick}{RGB}{167,73,28}
\usepackage[unicode,colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={Three copies in four rounded layouts for geometric bin packing, demand bin packing and rigid parallel tasks},pdfauthor={Klaus Jansen, Felix Ohnesorge},pdfsubject={Asymptotic approximation algorithms}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\E}{\mathbb E}

\newcommand{\LP}{\operatorname{LP}}
\newcommand{\cP}{\mathcal P}

\newcommand{\cost}{\operatorname{cost}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\groupname}{Asymptotic bin packing}

\setlist{itemsep=2pt,topsep=5pt,parsep=1pt}
\definecolor{wash}{RGB}{231,244,243}
\definecolor{sand}{RGB}{250,235,213}
\definecolor{bluepale}{RGB}{226,236,247}
\definecolor{linegrey}{RGB}{76,101,122}
\newcommand{\stage}[1]{\par\medskip\noindent\textcolor{teal}{\textbf{#1}}\enspace}
\newcommand{\auditrow}[1]{\par\smallskip\noindent\textit{#1.}\enspace}

\usetikzlibrary{arrows.meta,calc}

\newcommand{\cas}[1]{\texttt{#1}}
\definecolor{coral}{HTML}{B44D2B}
\definecolor{pale}{HTML}{EFF6F5}

\allowdisplaybreaks[2]
\newcommand{\ratio}{1+\ln(4/3)}

\newcommand{\picbox}[6]{\path[fill=#6,draw=navy,line width=.55pt] (#1,#2) rectangle (#3,#4);
 \node[text=navy,inner sep=.6pt] at ({(#1+#3)/2},{(#2+#4)/2}) {$#5$};}
\newcommand{\barjob}[5]{\draw[#5,line width=3pt] (#1,#3)--(#2,#3);
  \node[anchor=east,text=navy] at (#1,#3) {$#4$};}
\newcommand{\fixpoint}[3]{\draw[densely dashed,linegrey] (#1,0)--(#1,#3);
 \node[below,text=navy] at (#1,0) {$#2$};}
\title{\fontsize{14.4}{18}\selectfont\bfseries\color{navy}Three copies in four rounded layouts\\for geometric and demand bin packing}
\author{Klaus Jansen \qquad Felix Ohnesorge}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given a fractional packing, how much of each bin can we retain after rounding its dimensions? We prove that a mixture of rounded layouts of unit cost supplies at least three quarters of every position, up to arbitrarily small losses on grouped lists. For demand schedules the proof uses the order of the job intervals. For rectangles it uses a finite computation on contact diagrams. By keeping the original dimensions in sampled bins we obtain a deterministic algorithm using at most
$(1+\ln(4/3)+\eps)\LP+O_\eps(1)$ bins in polynomial time for each fixed $\eps>0$, where $\LP$ denotes the configuration LP optimum. The result holds for geometric bin packing with fixed orientations or quarter turns, demand bin packing and rigid parallel tasks. For a family of four-item configurations we determine the exact trade-off between the number of ordered slot types and the number of bins exempt from rounding.
\end{abstract}

\section{Introduction}\label{intro}
A job that occupies two of four processors can use processors 1 and 3 while 2 and 4 are busy. A rectangle of height two in a bin of height four requires contiguous space. This difference affects which exchanges of items between bins preserve feasibility. We give one sampling algorithm for both situations and prove its structural guarantees separately.

\paragraph{Geometric packing.} We are given \(n\) labelled rectangles with rational widths \(w_i\) and heights \(h_i\) in \((0,1]\). We seek the fewest unit squares into which all rectangles can be translated with disjoint interiors and sides parallel to the bin sides. We study fixed orientations and the variant in which each rectangle can be turned through \(90^\circ\).

\paragraph{Scheduling.} We consider \(n\) individually labelled jobs with positive rational durations \(w_i\) after division by the deadline. We minimize the number of bins needed to finish all jobs by the deadline. We reject an item that by itself exceeds a bin limit.
\begin{description}
\item[Demand bin packing.] A bin has time horizon and capacity one. Each job has a rational demand \(h_i\in(0,1]\). Choose a start \(s_i\in[0,1-w_i]\) for each job in its bin. At each time \(t\), the sum of \(h_i\) over jobs with \(s_i\le t<s_i+w_i\) is at most one. A job runs without interruption.
\item[Rigid parallel tasks (PTS).] A bin is a cluster of \(m\) identical processors with a common deadline. Job \(i\) occupies \(q_i\in\{1,\ldots,m\}\) processors of its cluster for its entire processing time. It keeps the chosen subset, whose indices need not be consecutive. Write \(h_i=q_i/m\) for the normalized demand. The integers \(m,q_i\) are given in binary. All jobs are available initially.
\end{description}
\paragraph{Benchmark.} A \emph{configuration} is a subset of distinct labels admitting a feasible packing in one bin in the specified model. Let \(\mathcal C(I)\) be the family of configurations. We use
\[
  \LP(I)=\min\left\{\sum_{C\in\mathcal C(I)}x_C :
       \sum_{C\ni i}x_C\ge1\quad(1\le i\le n),\quad x_C\ge0\right\}.
\]
In each feasible bin the total area is at most one, by integration over the first coordinate. Thus the input area \(A_{\rm in}=\sum_i w_i h_i\), the fractional optimum and the minimum number of bins satisfy \(A_{\rm in}\le\LP(I)\le\OPT(I)\). We suppress \(I\) when the instance is clear. The algorithm never needs a list of all configurations.

All data are rational and encoded in binary. Write \(|I|\) for the input length and fix a rational \(0<\eps<1\).

\paragraph{Why exact dimensions matter.}
In Figure~\ref{fig:pin} two copies each of $T(s)=(s,1-s)$ and $W(s)=(1-s,s)$ fit exactly around a central hole. Compare two bins with parameters $s<s'$. Taking the larger width and the larger height of the two $T$ jobs produces $(s',1-s)$, whose coordinates sum to more than one. The same happens for $W$. Despite the unused area, four such enlarged slots cannot share a bin, even in a demand schedule. Lemma~\ref{lem:four-equality} proves this statement. Three slots can still fit if we choose their positions on the list carefully.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=4.5cm,y=4.5cm]
\fill[teal!22] (0,0) rectangle (.44,.56);
\fill[teal!22] (.56,.44) rectangle (1,1);
\fill[brick!17] (0,.56) rectangle (.56,1);
\fill[brick!17] (.44,0) rectangle (1,.44);
\draw[navy] (0,0) rectangle (1,1) (0,.56)--(.56,.56)--(.56,1)
  (.44,0)--(.44,.56) (.44,.44)--(1,.44) (.56,.44)--(.56,.56);
\node at (.22,.28) {$T(s)$};
\node at (.78,.72) {$T(s)$};
\node at (.28,.78) {$W(s)$};
\node at (.72,.22) {$W(s)$};
\node[below] at (.44,0) {\small$s$};
\node[above] at (.56,1) {\small$1-s$};
\begin{scope}[xshift=6.1cm]
\fill[teal!12] (0,0)--(0,1)--(.44,1)--(.44,.88)--(.56,.88)--(.56,1)--(1,1)--(1,0)--cycle;
\draw[very thick,teal] (0,1)--(.44,1)--(.44,.88)--(.56,.88)--(.56,1)--(1,1);
\draw[navy,->] (0,0)--(1.05,0) node[right] {\small time};
\draw[navy,->] (0,0)--(0,1.08) node[above] {\small load};
\draw[densely dashed,navy!50] (.44,0)--(.44,.88) (.56,0)--(.56,.88);
\node[left] at (0,1) {\small $1$};
\node[below left] at (.44,0) {\small $s$};
\node[below right] at (.56,0) {\small $1-s$};
\node[fill=white,inner sep=2pt] (a) at (.5,.61) {\small $2s$};
\draw[->,teal] (a)--(.5,.86);
\end{scope}
\end{tikzpicture}
\caption{One exact bin. The two rectangles of each type leave a central square of side $1-2s$. As a demand schedule the load is one on the outer intervals and $2s$ in the middle.}\label{fig:pin}
\end{figure}

\paragraph{Main structural result.}
A role is a position occupied by one large item or reserved for smaller items. Group fractional bins with the same description, order them so that the recorded dimensions are monotone and divide the list into equal-mass blocks. A rounded slot takes the two coordinate maxima in a block. Different roles can take their maxima from different blocks.
\begin{theorem}[Three copies in four units of layout mass]\label{central}
In each model the lists of Lemma~\ref{lem:uniform} admit a unit-cost mixture supplying $3/4$ of every role before the end losses of that lemma. For any prescribed $\eta>0$ these losses total at most $\eta$ per unit of list mass.
\end{theorem}
\begin{proof}
For schedules Theorem~\ref{E:final} bounds the cost of the all-ones vector by $4/3$. Scale a feasible cover by $3/4$ and add empty layouts if necessary. For rectangles use the four layouts of Theorem~\ref{struct} with equal weights. Lemma~\ref{lem:uniform} implements the mixture on the list.
\end{proof}
The statement concerns fractional mass. It does not require access to any optimum packing. The next diagram shows how the resulting supply and the exact bins work together.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small\sffamily,align=center},
 box/.style={draw=navy!45,fill=navy!4,rounded corners=2pt,minimum height=1.03cm,inner sep=5pt},
 arr/.style={-{Latex[length=2mm]},thick,draw=sea}]
\node[box,text width=3.0cm] (a) at (0,0) {Sparse templates\\$z_L\le\LP$};
\node[box,text width=4.1cm] (b) at (4.8,.85) {Exact sampled bins\\at most $z_L\ln(4/3)+1$};
\node[box,text width=4.1cm] (c) at (4.8,-.85) {Rounded recovery\\mass $z_L$, supply $3/4$};
\node[box,text width=4.1cm] (d) at (10.3,0) {Integral assignment\\and bounded repair};
\draw[arr](a.east)--(b.west);\draw[arr](a.east)--(c.west);
\draw[arr](b.east)--(d.west);\draw[arr](c.east)--(d.west);
\end{tikzpicture}
\end{center}

A large label is missed by the exact bins with probability at most $3/4$. The same fraction of each role is available in rounded slots. We control deviations over all slot types simultaneously and then assign whole labels. Proposition~\ref{uniformbatch} gives the details.
\paragraph{Main results.}
We measure running time in bit operations. In both theorems $f$ and $g$ are computable functions of the accuracy alone. Section~\ref{time} gives a choice of parameters and an exponent in terms of these parameters.
\begin{theorem}[Geometric bin packing]\label{mainG}
For every rational $0<\eps<1$, in either orientation model a deterministic algorithm constructs a feasible packing of the original rectangles into at most
\[
            (\ratio+\eps)\LP(I)+O_\eps(1)
\]
bins in time $f(1/\eps)|I|^{g(1/\eps)}$.
\end{theorem}
\begin{theorem}[Demand bin packing and rigid parallel tasks]\label{mainD}
For every rational $0<\eps<1$, a deterministic algorithm constructs a feasible schedule in at most
\[
            (\ratio+\eps)\LP(I)+O_\eps(1)
\]
bins in time $f(1/\eps)|I|^{g(1/\eps)}$. For rigid tasks the output includes the sets of processors in compressed form.
\end{theorem}

\begin{corollary}[Asymptotic configuration LP gap]
For each model,
$\displaystyle\limsup_{\LP(I)\to\infty}\OPT(I)/\LP(I)\le\rho$,
where $\rho=1+\ln(4/3)$.
\end{corollary}
\begin{proof}
Divide the algorithmic upper bound by $\LP(I)$ for fixed $\eps$. Take the upper limit first and then let $\eps$ tend to zero.
\end{proof}
The qualification is necessary. For $k+1$ identical rectangles of dimensions $1/k$ by $1$, give every $k$-subset weight $1/k$. Area proves optimality of this fractional cover. The ratio is $2k/(k+1)$ since two bins are necessary and sufficient. This also holds with rotations and for unit-demand schedules.

The running time is polynomial in $|I|$ for fixed accuracy. The constants are very large. For example, at $\eps=10^{-3}$ the analysis considers $800\,001$ candidate size bands and uses one. The finite geometric computation is independent of the input.
\begin{corollary}[Interchanging duration and demand]\label{modes}
In demand bin packing one may give each job the additional option of running with normalized duration $h_i$ and demand $w_i$. The bound in Theorem~\ref{mainD} then holds against the LP allowing these choices. In the parallel task model the same assertion holds if the extra mode is explicitly allowed and $mw_i$ is an integer for each job having that option.
\end{corollary}
The usual rigid task model prescribes a single duration and processor count. The corollary concerns a separate model in which a job may instead choose one of two modes before it starts. In either mode the chosen processor set stays fixed. We prove the corollary along with the two theorems.

\subsection{Equivalence of the scheduling models}\label{equivalence}
For rigid parallel tasks normalize each processing time by the deadline and use \(h_i=q_i/m\). Any processor schedule satisfies the demand inequalities. In the converse direction process starts chronologically, freeing completed jobs before simultaneous starts. At the start of job \(i\) at least \(q_i\) processors are free, and we give it any \(q_i\) of them until its end. This choice never needs revision. Take free indices in increasing order and keep all interval endpoints ever created. At most the last interval taken is split at a start, so this introduces at most one new breakpoint. A release can increase the number of free components. It only returns intervals with previously recorded endpoints. There are at most \(n+1\) elementary intervals, and writing the assigned ranges for all jobs takes \(O(n^2\log(m+1))\) bits. Conversely, multiplying by the product of the demand denominators gives integer processor requirements of polynomial bit length. This proves equality of the two configuration families after scaling.
\paragraph{How to verify the main results.}
The following order separates the existence of the layouts from the computation of the packing.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Start with the fractional benchmark. Appendices~\ref{D:sec:template} and~\ref{G:sec:template} show why the enumerated templates suffice even though the algorithm is never given an optimal configuration solution.
\item For schedules, follow Theorem~\ref{E:final}. For rectangles, follow Theorem~\ref{struct}. The cases with a two-role route are proved in Appendices~\ref{G:sec:pair} and~\ref{G:sec:anypair}. The finite check for the remaining diagrams is given in Appendix~\ref{app:source}.
\item Lemma~\ref{lem:uniform} turns local choices into a common supply. Proposition~\ref{uniformbatch} uses just the fraction $3/4$. Appendix~\ref{app:recover} explains how to assign each label once and repair the discarded items.
\item Section~\ref{time} combines these estimates, including the cost of repair, and proves Theorems~\ref{mainG} and~\ref{mainD}.
\end{enumerate}
\subsection{Related work}
The Round-and-Approx method of Bansal, Caprara and Sviridenko~\cite{bcs} first samples from a fractional solution and then uses an approximation algorithm on the uncovered items. For rectangles, Jansen and Pr\"adel~\cite{jp} obtained a packing in at most $(3/2+\eps)\OPT+69$ bins in polynomial time for each fixed $\eps$, with and without rotations. Bansal and Khan~\cite{bk} combined structural packing with configuration sampling to obtain an asymptotic ratio of $1+\ln(3/2)+\eps$, approximately $1.405465+\eps$, in both models. Their Theorem~1.2 also gives a barrier of $3/2$ when at least one side of each large item is rounded to a value in a constant set chosen independently of the input, with identical items rounded in the same way. Here the number of types used for the residual large items may grow with the fractional optimum. We only need the coefficient of this growth to be arbitrarily small.

Requiring a packing to admit recursive guillotine cuts changes the benchmark. Bansal, Lodi and Sviridenko~\cite{bls} gave an asymptotic approximation scheme for that problem. Khan and Sharma~\cite{ks} studied the relation to general packing for instances in which each rectangle has a sufficiently small side. Their methods for handling thin rectangles motivate the reservations in Appendix~\ref{G:sec:template}. We allow arbitrary rectangles in the original instance and do not require guillotine cuts.

Albers, G\'alvez and \"Ozdemir~\cite{ago} gave an absolute factor of three for demand bin packing and proved hardness below two for the absolute ratio even in restricted cases. In a December 2026 preprint, Kar, Khan, Rau, Str\"omberg and Vesterlund~\cite{kar} give an asymptotic ratio of $1+\ln(3/2)+\eps$ and an absolute factor of two. Their restructuring uses a factor of $3/2+\eps$ before sampling. Theorems~\ref{mainG} and~\ref{mainD} concern the asymptotic ratio. The additive term can absorb the difference between one and two bins, so these results leave the absolute lower bound intact. For rigid tasks on identical clusters, Bougeret et al.~\cite{cluster} minimize makespan with a prescribed number of clusters. Here the deadline is given and we minimize the number of clusters.

A geometric packing in fixed orientations satisfies the demand inequalities on every vertical line. This implication gives a comparison of the two optima in only one direction. For Theorem~\ref{mainD} we work directly with the configuration relaxation for schedules.

Caprara's harmonic bound~\cite{cap02} and the survey of Christensen et al.~\cite{survey} give context for the geometric problem. For hardness see Bansal and Sviridenko~\cite{bs04} and Chleb\'ik and Chleb\'ikov\'a~\cite{cc09}. A second barrier in Bansal and Khan~\cite{bk}, Theorem A.2 of the authors' version, concerns rounding all items to constantly many types and gives $4/3$. Our example develops their complementary rectangles. Proposition~\ref{prop:slot-budgets} shows that even sublinear growth in the number of ordered types cannot by itself give a fixed improvement on this family. The sampled bins retain original dimensions.

The rounding methods of Bansal, Eli\'a\v{s} and Khan~\cite{bek} and Kulik, Mnich and Shachnai~\cite{kms} for vector packing also exploit fractional configurations. In our setting coordinate sums alone cannot certify a placement. In scheduling, demand strip packing~\cite{jrt} minimizes peak demand, and parallel task scheduling on a fixed set of processors minimizes makespan. Here both limits are prescribed and the number of clusters varies.

\paragraph{Proof organization.}
Section~\ref{method} constructs the fractional description. Section~\ref{analysis} converts the structural guarantee to an algorithm. Section~\ref{D:sec:pivot} proves the scheduling bound without numerical enumeration. Sections~\ref{G:sec:diagram}--\ref{sec:verify} prove the geometric bound, including the finite test. Section~\ref{sec:five} examines when the fraction can be raised to $4/5$.
\section{The algorithm in execution order}\label{method}
We first compute fractional templates. Only the analysis uses the optimum configuration LP. Appendices~\ref{D:sec:template} and~\ref{G:sec:template} justify the input reduction. Appendix~\ref{app:recover} gives the final assignment.

\begin{table}[htbp]\centering\small
\caption{Notation shared by the construction and the analysis.}\label{tab:notation}
\begin{tabular}{@{}p{0.20\linewidth}p{0.72\linewidth}@{}}
\toprule
Symbols & Meaning\\\midrule
$n,m$ & Original number of labels and, for rigid tasks, processors in one cluster.\\
$z_0,z,z_L$ & Configuration LP optimum, total template mass, and mass of templates that contain a large label. We compute $z$ and $z_L$.\\
$C,x_C$ & One feasible template and its weight. A template specifies an orientation or job mode for each large label it uses.\\
$R_C,R_C^+$ & All roles of $C$ and its large labels, respectively. The other roles reserve space for items assigned later.\\
$k,\lambda$ & Upper bound on the number of roles and positive lower bound on both dimensions of every role.\\
$p_i,P,d$ & Price of a role, sum of the prices, and excess $(P-1)_+$.\\
$B,N,m_*$ & Number of blocks, length of an extracted list and maximum slot count per rounded layout.\\
$\alpha,\nu,q$ & Uniform supply fraction, number of draws and miss probability in Proposition~\ref{uniformbatch}.\\
$L,R,A,B$ & In the scheduling cases only, the wall sets and the two extremal jobs.\\
$\eps,\eta$ & Requested tolerance and the smaller internal tolerance $\eps/400$.\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{1. Normalize and separate scales.}
Scale to a unit bin. Return the empty packing if \(n=0\). For \(A_{\rm in}<1\) use the area packing in Appendix~\ref{D:sec:template}. Otherwise fix an internal error \(\eta\). Among a finite list of disjoint intervals \((\gamma,\delta)\) select one minimizing the area of items with at least one dimension inside the interval. Set these items aside for a final packing step called \emph{repair}. Among the items left, both dimensions of a large item are at least \(\delta\). A tiny item has both dimensions at most \(\gamma\). The others have one long and one short dimension. Section~\ref{time} specifies the order of the parameter choices.

\paragraph{2. Make a list of candidate bins.}
A template is a feasible display of large labels and fixed reservations. Each reservation provides a specified amount of space or resource for items with a small dimension. Enumerate the lists of possible rounded long dimensions, called palettes, and the displays on each palette as in Appendices~\ref{D:sec:template} and~\ref{G:sec:template}. A bounded display can be tested using linear inequalities after enumerating weak orders of interval endpoints. For each discrete case retain a feasible rational representative. The template constraints use only the labels and reservation capacities of a feasible display. All subsequent comparisons may therefore use its chosen representative. A strict comparison is implemented by maximizing a common slack, capped at one, and testing positivity.

For each palette solve the template LP. A variable \(x_C\ge0\) specifies the mass of template \(C\). Each large label has marginal one. The LP assigns each remaining label fractionally to eligible reservation types or repair, respecting all capacities and the repair allowance. Minimize total mass \(z=\sum_C x_C\) and take a best palette. Hold the nonlarge assignments fixed and choose a basic optimum for the remaining rows.

\paragraph{How to handle rotations.}
For each large rectangle in a candidate bin we enumerate its permitted orientations. A slot in a displayed template then has a definite width and a definite height. If rotations are allowed the same label can occur in different orientations in different templates. There is still just one covering equality for the label, summed over these occurrences. The first draw covering that label uses the orientation in the drawn bin if the bin is opened. If the label goes to recovery, an eligible assignment specifies both a slot and an orientation that fits it. This is a separate decision for each assignment edge. The final unsplit assignment selects one edge, so the rectangle receives a single orientation.

The size band and the area of an item are invariant under a quarter turn. For an item with just one small side the two orientations lead to different types of reservations. The assignment program uses one edge per permitted choice, with the corresponding consumption of the short side. For an item small in both coordinates, area is enough for the fractional assignment and we may keep its original orientation for the final placement. The geometric proofs work throughout with the oriented dimensions in a display. Their reflections and exchanges of axes are symmetries of the analysis and impose no extra permission to turn an input item.

For Corollary~\ref{modes} we use the same enumeration on the normalized pairs of a job. Its eligibility for a reservation depends on the selected mode. A short job with high demand may become a long job with low demand in the other mode. Its size band and area are unchanged. In a template the first displayed coordinate is always a duration. The construction of schedules never exchanges these coordinates for jobs whose mode has already been selected. In the conversion to rigid tasks the extra mode requires precisely $mw_i$ processors for normalized time $h_i$.

\paragraph{3. Generate the local layouts.}
Group the positive displays of the basic solution as in Sections~\ref{D:sec:pivot} and~\ref{G:sec:diagram}. A \emph{role} is a position in this description. Match the roles across displays, keeping the kinds and orientations of the slots and the types of fixed reservations, but allowing different large labels. Write \(R_C\) for the roles of template \(C\). A unit-cost column \(a\) promises \(a_i\) slots of role \(i\) per unit mass, up to a loss at the ends of a list. A mixture realizing this promise may depend on the list. Lemma~\ref{lem:uniform} specifies the columns. For a residual demand vector \(u\) solve
\begin{equation}\label{local}
\begin{aligned}
 \cost_C(u)&=\min\left\{\sum_a y_a:\ \sum_a a_i y_a\ge u_i,\ y\ge0\right\}
 \\ &=\max_{p\in\cP_C}\sum_{i\in R_C}p_i u_i,\qquad
 \cP_C=\{p\ge0:\ a^\top p\le1\text{ for every }a\}.
\end{aligned}
\end{equation}
The first constraint is for every role. We call \(p_i\) its price. The local cost for a full unit of every role is \(P_C^*=\cost_C(\mathbf1)\).
\paragraph{Which lists must a column cover?}
Fix a nonempty group with role set \(R\). Write \(k\) for an upper bound on the number of roles and \(\lambda>0\) for a lower bound on both dimensions, including those of reservations. Let
\[
 m_*=\lfloor 1/\lambda^2\rfloor,\qquad
 \mathcal B=\{b\in\mathbb Z_{\ge0}^{R}:\ \textstyle\sum_i b_i\le m_*\}.
\]
The area bound holds also for schedules by integrating the load. Choose an integer \(B>2k\) with \(2km_*/B\le\eta\).

Record the endpoints, dimensions, separating times and auxiliary extrema used in the proofs below.  On either axis record the sum of the lengths for every subset of roles. Refine the groups by the weak orders used within a display, including the orders of these sums, by the contacts and by the integer multipliers of the section tests. In particular a maximum over a fixed family of path lengths is one fixed scalar on the group. These refinements have boundedly many outcomes. A list is called monotone if each recorded scalar is constant, strictly increasing or strictly decreasing along it.

For a monotone list divide its mass into \(B\) consecutive blocks of equal mass, splitting records at boundaries. The maximum of each dimension in a block is attained at its first or last positive record. We keep \emph{both} records. For instance, a comparison of the largest top of one role with the smallest bottom of another may require values from different displays.

Enumerate ordered tuples \(\tau\) of \(B\) pairs of displays in the group. Retain those that are monotone after consecutive copies of the same display are contracted. Include the constant tuples. This covers every list of block endpoints, even when a single record spans several blocks. Conversely the tuple itself, with equal weights on its \(2B\) entries, has the indicated pairs as blocks. Repeated copies inherit the order of the contracted list. The rounding inequalities use only weak monotonicity in the indicated directions.

\begin{lemma}[One supply for all monotone lists]\label{lem:uniform}
For a tuple \(\tau\), include \(b\in\mathcal B\) in \(A_\tau\) if there is a choice of one offset \(c_i\in\{0,2,\ldots,2k-2\}\) per role such that the following holds for every \(1\le j\le B-2k\). One bin accommodates \(b_i\) copies of each role \(i\), using its separate maximum dimensions in pair \(j+c_i\). Copies of a role use the same offset. Offsets of different roles may coincide.

Let \(\mathcal A\) consist of the distinct sets \(A_\tau\). Use as columns the projections onto \(a\) of the vertices of the polytope
\[
 a\ge0,\qquad
 \theta_{A,b}\ge0,\qquad
 \sum_{b\in A}\theta_{A,b}=1,\qquad
 \sum_{b\in A}\theta_{A,b}b\ge a \qquad(A\in\mathcal A).
\]
There are boundedly many columns, computable in polynomial time at fixed accuracy. Every supply satisfying these constraints can be implemented on every monotone list with total lost slot mass at most \(\eta\) per unit list mass.
\end{lemma}
\begin{proof}
Test all \(b\) and offset choices. For rectangles enumerate a separating axis and order for each pair of copies and test the resulting coordinate inequalities. For jobs enumerate the weak orders of the start and end times, test the duration constraints and sum the demands in each open interval between distinct endpoints. With half-open processing intervals these tests also enforce the loads at the endpoints. Strict inequalities are tested as in Step~2. Retain witnesses for each tuple and accepted vector. With \(l\) displays there are at most \(l^{2B}\) tuples. Each test has bounded size. Only the families of accepted vectors enter the polytope, and there are at most \(2^{|\mathcal B|}\) distinct families. Enumerate independent tight constraints and project the feasible vertices, keeping their weights. Projection commutes with convex hull. This proves the size and time claims.

Consider a list of weight \(W\) with endpoint tuple \(\tau\). Use \(A=A_\tau\) and split each record in the proportions \(\theta_{A,b}\). The same proportions on every record preserve the blocks and all their extrema in each positive copy. For \(b\) and \(j\) use the stored bin with weight \(\theta_{A,b}W/B\). Its slots of role \(i\) dominate every record of block \(j+c_i\). Distribute the slot mass over the records in that block in proportion to their weights there. If all blocks were served, each record would receive the promised supply or more, and excess could be discarded. For each offset exactly \(2k\) blocks are omitted. Summing the lost mass over roles and mixtures gives at most
\[
 \frac{2kW}{B}\sum_{b\in A}\theta_{A,b}\sum_i b_i
 \le \frac{2km_*W}{B}\le\eta W .
\]
An omitted fixed slot loses at most one unit of load. This proves the assertion.
\end{proof}
In the structural proofs, to include a column it therefore suffices to realize its lower bounds for every tuple. The constructions may use larger slots, since shrinking a slot preserves feasibility. In particular a grid of $\lfloor 1/w_i\rfloor\lfloor1/h_i\rfloor$ copies of any role $i$ is available, since these floors are fixed within a group. Its dual constraint implies $p_i\le 4w_i h_i$ and hence $P\le4$ by area. A lower bound obtained by averaging layouts gives a valid dual inequality even if the average is not a vertex.

\section{From fractional layouts to integral bins}\label{analysis}
\subsection{The local estimate needed for the approximation}\label{sec:local-goal}
We explain which facts about the local columns are needed in the rest of the proof. Fix one positive template, its role set $R$ and $p\in\cP_C$. Put
\[
           P=\sum_{i\in R}p_i,\quad d=(P-1)_+,\quad
           W=\sum_{i\in R}p_i^2 .
\]
A \emph{deletion} removes some roles so the remaining ones can be rounded together. If a fixed set $D$ can be deleted on every endpoint tuple, Lemma~\ref{lem:uniform} provides its complementary column. Hence
\[
     \sum_{i\in D}p_i=P-\sum_{i\notin D}p_i\ \ge\ P-1.
\]
If we can choose four pairwise disjoint deletions on each tuple, the average of their complements supplies at least $3/4$ of every role. Different tuples may use different choices. In this case only the common supply is needed to conclude
\begin{equation}\label{four}
                 \tfrac34 P\le1 .
\end{equation}
The same reasoning applies to eight deletions with each role deleted at most twice.

\subsection{One batch of exact configurations}\label{batch}
The only structural information needed here is a uniform fraction of each role. We reserve the rounded layouts before sampling. The random choices then affect only the assignment of the remaining labels and the capacity available to small items.
\begin{proposition}[Uniform recovery]\label{uniformbatch}
Assume the sparse templates of Appendix~\ref{D:sec:template} or~\ref{G:sec:template} and the grouping and assignment properties proved in Appendix~\ref{app:recover}. Fix a rational $0<\alpha<1$. Suppose every monotone list in a group admits a mixture of cost one supplying at least $\alpha$ of every role, subject to the end losses of Lemma~\ref{lem:uniform}. Suppose the mixture on the actual tuple can be found by the bounded tests in that lemma. Then a deterministic algorithm, polynomial for fixed accuracy and $\alpha$, uses at most
\[
             \bigl(1+\ln(1/\alpha)+\eps\bigr)\LP+O_{\eps,\alpha}(1)
\]
bins.
\end{proposition}
\begin{proof}
\sub{Step 1. Prepare the recovery layouts once}
Write $z_0=\LP$. Let $z_L$ be the mass of the templates with large labels and $z_R$ the remaining mass. Thus $z_L+z_R\le z_0$. Reserve the latter templates in full, pooling identical types and rounding up at bounded additive cost. If $z_L=0$, proceed directly to the nonlarge assignment. Otherwise $z_L\ge1$ because every large label has marginal one.

Group the active templates and extract long monotone lists as in Appendix C, using one record of weight $x_C$ per template. For each list construct rounded layouts of total mass at most the list mass, promising $\alpha$ times every occurrence. The rounded recovery mass is at most $z_L$ before taking ceilings. This supply includes the fixed reservations.

Only the endpoint tuple of each \emph{extracted} list is needed by this algorithm. For that tuple enumerate the feasible integer vectors $b$ and offsets of Lemma~\ref{lem:uniform}. Solve
\[
 \theta_b\ge0,\qquad \sum_b\theta_b=1,\qquad
                  \sum_b\theta_b b\ge\alpha\mathbf1 .
\]
The assumed common bound guarantees feasibility. A basic solution uses at most $k+1$ positive vectors for at most $k$ roles. Thus $B(k+1)(m_*+1)$ bounds the number of layouts plus slot types per list, with $B$ blocks and $m_*$ slots per layout. This bound is independent of the extraction length. The full common-column LP can remain a proof device.

\sub{Step 2. Draw and open}
Make $\nu$ independent draws with replacement, selecting each active $C$ with probability $x_C/z_L$. Open every draw, keep its fixed reservations, and retain each large label only on its first appearance. Duplicate removal preserves feasibility. Choose the smallest positive integer $\nu$ satisfying
\[
       q=(1-1/z_L)^\nu\le\alpha .
\]
This test uses rational arithmetic. Since $1-u\le e^{-u}$, we have $\nu\le\lceil z_L\ln(1/\alpha)\rceil$. A label is missed with probability $q$ because its marginal hit probability on each draw is $1/z_L$. The union bound gives
\[
                  1-q\le \nu/z_L,\qquad \alpha+\nu/z_L\ge1 .
\]
The last inequality is the reason the same construction covers fixed reservations. A template of weight $x_C$ contributes $\nu x_C/z_L$ copies in expectation through sampling and $\alpha x_C$ through rounding, before the controlled end losses.
\sub{Step 3. Bound all shortages at once}
The following detail prevents a possible mistake in using the preceding expectation. A missed label has to fit an actual slot. Any loss at the ends of a monotone list must be counted.

For each large label $i$, combine its fractional assignments of total mass $\alpha$ in the recovery layouts, trimming excess. Include a repair row for missing assignments. Retain the allowed orientation or mode on each assignment edge. Division by $\alpha$ gives a probability vector $a_i$ on slot rows and repair. Write $I_i$ for the indicator that label $i$ is missed by every draw, and put
\[
  Z=\sum_{i} I_i a_i,\qquad V=\sum_{t=1}^\nu v(C_t),\qquad Y=(Z,V).
\]
Here $v(C)$ records the fixed capacity supplied by the opened template, in the load units of Appendix C. Each vector $v(C)$ has $\ell_1$ norm at most $k$. We have $\E Z=q\sum_{i} a_i\le\alpha\sum_{i} a_i$. Thus the mean load on each slot row fits its rounded capacity. The expected repair row is bounded by the large assignment losses. For fixed roles use $\alpha+\nu/z_L\ge1$ and charge the fixed end losses separately.

Replacing one draw can change the missed status only of labels in the old and new templates, at most $2k$ labels. The change in $V$ has norm at most $2k$ in $\ell_1$. With $Y^{(t)}$ denoting independent replacement of draw $t$, the following variance bound holds
\[
 \E\|Y-\E Y\|_2^2
 \le \sum_{t=1}^\nu\E\|Y-Y^{(t)}\|_2^2\le16k^2\nu.
\]
Indeed the $t$th conditional expectation increment is the conditional mean of $Y-Y^{(t)}$ given the first $t$ draws. Apply Jensen's inequality and add the orthogonal increments.

\sub{Step 4. Fix the draws and complete the packing}
Fix each draw to minimize the conditional expectation of $\|Y-\E Y\|_2^2$, keeping the original mean fixed. With $h$ draws left, the conditional probability of jointly missing two as yet unseen labels $i,j$ is
\[
 \left(1-\frac{1}{z_L}\sum_{C:\,C\cap\{i,j\}\ne\varnothing}x_C\right)^h ,
\]
where the intersection concerns large labels. It is zero if either has appeared. Use $i=j$ for a single label and the empty product for $h=0$. The moments of $V$ are those of a fixed vector plus a sum of independent vectors. No mixed moment of $Z$ and $V$ is needed. The powers have polynomial bit length since $\nu=O_\alpha(n+1)$.

For $d$ rows the total $\ell_1$ deviation by Cauchy--Schwarz is at most $4k\sqrt{d\nu}$. By choosing a sufficiently large extraction length, $d$ plus the number of layouts is at most $\kappa z_0+O_{\eta,\kappa}(1)$. Choose $\kappa$ after fixing $k$ so that $4k\sqrt{\kappa/\alpha}\le\eta$. The deviation is then at most $\eta z_0+O_{\eta,\kappa,\alpha}(1)$. Round layout counts, solve the final assignment LP and apply the split-label and overflow bounds of Appendix C. For the overflow calculation choose $2\gamma\max\{k,m_*\}(\lceil1/\alpha\rceil+3)\le\eta$ in advance, since $\nu\le z_0/\alpha+1$.

The total before these errors is $z_R+z_L+\nu\le(1+\ln(1/\alpha))z_0+1$. Choose the end, repair and rounding tolerances as in Section~\ref{time}, with $\kappa\le\eta$. 
For clarity, the expected mass sent to the repair row and the lost fixed capacity together cost at most the end losses, since $q/\alpha\le1$. In the realized outcome count the excess in the repair row, the positive excesses on main rows and the deficits of fixed capacity once each. Their sum is bounded by the same $\ell_1$ deviation. Each unit moved to repair costs at most one unit of area. Thus the repair accounting applies also to the fixed sequence of draws.
\end{proof}
\paragraph{Application.}
Theorems~\ref{E:final} and~\ref{struct} allow $\alpha=3/4$. For schedules scale the local cover by $3/4$ and add empty layouts to reach unit cost. For rectangles average the four layouts. For example, when $z_L=100$ the first admissible draw count is $29$, since $0.99^{29}<0.75<0.99^{28}$. A sampled bin keeps the actual dimensions of its first hits. An item missed in every draw can use an eligible slot in the rounded layouts. Neither a fractional assignment nor a repeated draw duplicates a final item.
\section{Demand packing and rigid parallel tasks}\label{D:sec:pivot}
A demand display is a list of intervals \(I_i=[s_i,e_i)\) of positive lengths \(w_i=e_i-s_i\) and positive heights \(h_i\) in the unit horizon. At every instant the total active height is at most one. A \emph{clique} is a set of intervals with a common interior point. Put \(i\prec j\) if \(e_i\le s_j\). After prescribing a duration and a height for each job we may realize the prescription provided every chain in this order has total prescribed duration at most one and every clique has total prescribed height at most one. To see this, start each job at the maximum total duration on a strict predecessor chain, counting the empty chain. Two simultaneous jobs must have been incomparable originally. Any pairwise intersecting family of open intervals has a common point.

Consider a bounded number $k\ge1$ of roles with widths and heights
at least $\lambda>0$. Group displays by the weak order of all endpoints
and by the intervals of a mesh of width $\xi$ containing the widths
and heights. Put $N_0=2k+1$ and $D_0=kN_0+2$. Choose $\xi$ so small that
\begin{equation}\label{eq:class-mesh}
          N_0 D_0^{N_0} k\xi<\min\{\lambda/10,10^{-8}/(k+1)\}.
\end{equation}
In each display consider the consecutive gaps in the ordered list
of endpoints and walls. There are at most $N_0$ gaps. Among the $N_0+1$
values $D_0^j k\xi$, $0\le j\le N_0$, take the first value $\theta$
for which no gap belongs to $(\theta,D_0\theta]$. Such a value exists
since these ranges are disjoint. Merge consecutive coordinates at
distance at most $\theta$, transitively. Every class has diameter
at most $N_0\theta$. The distance between distinct classes exceeds
$D_0\theta$, which is greater than $kN_0\theta+k\xi$.

Refine the groups by these merges, by the index $j$ and by the
integers $\lfloor1/w_i\rfloor,\lfloor1/h_i\rfloor$ for every role.
There are still boundedly many groups. A \emph{route} is an original
chain of at least two jobs whose first start and last end have merged
with their respective walls and whose successive endpoints have
merged. Every chain at risk of exceeding one under the individual
maxima of its durations in the group is a route. Indeed, its total
duration in each display exceeds $1-k\xi$, so all its gaps are smaller
than $\theta$. A surviving route after deletions must use only
retained jobs. Write $L,R$ for the roles merged at their start with
the left wall or at their end with the right wall, respectively.
A role in $L\cap R$ is on no route.

We use one consequence of the height mesh repeatedly. If a surviving clique extends by one deleted job in some display, its height there is at most \(1-\lambda\). Even replacing each height by its maximum in the group adds at most \(k\xi<\lambda\). Thus this clique needs no load arcs. A pair still needs to be checked in every other clique containing it. Deleting additional jobs cannot create a route or an offending clique, since all tests use the original order and the original group maxima.

Call a clique \emph{critical} if the sum of its individual group maximum heights exceeds one. Any such clique is maximal in the original order by the preceding slack estimate. After deletions the only cliques that can require comparisons are the original critical cliques that are still intact.

On a monotone list of displays in a group make starts, ends, durations and heights individually monotone, allowing either direction for each parameter. Directed comparisons are used as follows.
\begin{itemize}
\item For every successive pair \(i\prec j\) on a surviving route draw a time arc \(i\to j\) when \(e_i,s_j\) both increase and \(j\to i\) when both decrease. Draw neither when a coordinate is constant or the trends differ.
\item Draw a load arc \(i\to j\) from a job of increasing height to a job of decreasing height when the pair is in a retained clique whose individual maximum heights in the group have sum greater than one. This sum refers to the whole clique. Pairs with a constant height need no comparison.
\end{itemize}
If these arcs are acyclic, choose distinct even offsets in \(\{0,2,\ldots,2k-2\}\) in a topological ordering. Split the list into \(B>2k\) consecutive blocks of equal weight, dividing records as necessary. For each of the first \(B-2k\) block indices take the maximum duration and height of each retained role in its own offset block. For a route contact \(i\prec j\), the maximum end of \(i\) in its block is at most the minimum start of \(j\) in its block. Equal trends use the prescribed order, opposite trends use the same end of the entire list, and a constant coordinate allows a direct comparison. The rounded durations therefore fit along the route. On a clique of concern all increasing heights are taken from earlier blocks than all decreasing heights. A display lying between the two block families bounds the height sum by one, using one end of the list if only one trend occurs. All other inequalities are safe by the group maxima. These rounded slots can accommodate their corresponding blocks by fractional assignment with loss at most \(2k/B\) of the list weight per role.

\begin{lemma}[Direction of a cycle]\label{D:lem:direction}
In a directed cycle, a maximal run of time arcs goes strictly forward in time or strictly backward. There must be a run of each direction. Every forward run starts with a job whose demand decreases and end increases and finishes with a job whose demand increases and start increases. Every backward run starts with a job whose demand decreases and start decreases and finishes with a job whose demand increases and end decreases.
\end{lemma}
\begin{proof}
Two time arcs cannot reverse direction in a run. At the reversal the same endpoint would need opposite trends. Thus time arcs alone cannot form a cycle. Two load arcs cannot be consecutive, as the intermediate demand would need opposite trends. Hence a cycle alternates time runs with single load arcs. A forward run from \(i\) to \(j\) followed by a load arc to \(q\) gives \(e_q>s_j\ge e_i\) in every actual display. Likewise a backward run gives \(s_q<e_j\le s_i\). A cycle cannot consist exclusively of forward runs or exclusively of backward runs. The endpoint trends follow from the incident arcs.
\end{proof}

\subsection{Local columns and time sections}\label{D:sec:section}
For each template a role is a large job or a reservation. A local column costs one and supplies a specified nonnegative vector of slot counts for these roles. The fractional cost of a demand vector \(u\) is the minimum nonnegative weight of columns giving at least \(u\) componentwise. Slots may be unused. Write \(\cP\) for the dual set of prices \(p_i\ge0\) giving every column value at most one, \(P=\sum_i p_i\) and \(d=(P-1)_+\). The following supplies are feasible in Lemma~\ref{lem:uniform}.
\begin{itemize}
\item Keep all jobs outside a set meeting all time routes or a set meeting all maximal cliques whose group maxima sum to more than one. In either case one kind of arc is absent and block rounding applies. Indeed, the sum of maximum heights on a clique is at most \(1+k\xi\). Removing even one member reduces it by at least \(\lambda>k\xi\).
\item Whenever full block rounding is certified without deletions, include the unit column supplying every role.
\item Whenever the tests in Appendices~\ref{extremejobs}--\ref{app:strict} certify four disjoint deletions or eight deletions with multiplicity at most two, include a column giving \(3/4\) of a slot to each role. The layout choices may depend on the tuple. Split every record equally among its four or eight choices. Every role survives with weight at least \(3/4\). Apply block rounding separately to the resulting weighted lists.
\item A grid of \(\lfloor1/w_i\rfloor\lfloor1/h_i\rfloor\) copies of one role is a column, with reciprocal padding in both dimensions. Thus \(p_i\le4w_i h_i\), and \(P\le4\) by the area bound.
\item Include the section columns described below.
\end{itemize}
Apply the constructions to each tuple of Lemma~\ref{lem:uniform}. They may depend on the coordinate trends of that tuple. The coverage guaranteed for every tuple gives a common supply and hence a constraint on the same price vector. We use this also for the deletion families in the proof of Theorem~\ref{E:final}.

\paragraph{Time-route flow.}
Use a source at the left wall, a sink at the right wall and one vertex of capacity \(p_i\) for each job. Join jobs on successive contacts of time routes and use the wall incidences of \(L\setminus R\) and \(R\setminus L\) respectively. Each directed source--sink path gives a route and conversely. Every vertex cut costs at least \(d\), by the first family of columns. Thus there is flow of value \(d\) by max-flow min-cut. If every route has at least four jobs, the total mass times four is at most \(P\), so \(P\le4/3\). A two-job route gives \(P\le4/3\) by Lemmas~\ref{D:lem:extreme}--\ref{D:lem:micro}.

\paragraph{Time sections.}
Choose an instant away from endpoints and let \(S\) consist of all jobs running at that instant. Give each \(i\in S\) a sequence of \(k_i=\lfloor1/w_i\rfloor\) slots of duration \(1/k_i\) filling the horizon. Each slot fits every duration of this role in its group. Give all copies of a role the same block offset. Order increasing demands before decreasing demands. Since \(S\) is a clique, the intervening display used in Section~\ref{D:sec:pivot} bounds the load in the new schedule by one. This column gives
\begin{equation}\label{timecut}
                  \sum_{i\in S} k_i p_i\le1 .
\end{equation}
Every section between consecutive merged classes meets each time route. If all jobs there have duration at most \(1/3\), then \(k_i\ge3\) for each of them. The time flow and~\eqref{timecut} give \(d\le\sum_{i\in S}p_i\le1/3\). Let \(a\) be the latest end among jobs in \(L\) and \(b\) the earliest start among jobs in \(R\), assuming both sets are nonempty. The left wall jobs are a clique and a cut, and so are the right wall jobs. 

\subsection{How to combine deletion choices}
\begin{lemma}[Weighted deletions]\label{weighteddelete}
Fix an endpoint tuple. For each of four layouts $\ell$, let $D_{\ell,s}$ be alternative deletions, each leaving a valid unit-cost layout on this tuple. If nonnegative weights satisfy
\[
  \sum_s w_{\ell,s}=1\quad(\ell=1,\ldots,4),\qquad
  \sum_{\ell,s:\,i\in D_{\ell,s}}w_{\ell,s}\le1\quad\text{for each role }i,
\]
then there is a unit-cost mixture supplying at least $3/4$ of every role, before end losses.
\end{lemma}
\begin{proof}
Assign mass $w_{\ell,s}/4$ to layout $(\ell,s)$. The masses sum to one and each role is omitted with mass at most $1/4$. The offsets are chosen within each layout. The conclusion holds for the common supply if it works for every tuple, by Lemma~\ref{lem:uniform}.

\end{proof}
This single test includes four disjoint deletions and eight deletions with multiplicity at most two, by pairing the eight arbitrarily and using half weights. For two individually valid alternatives per layout, choosing four disjoint deletions reduces to forbidding conflicting pairs. For $D_{\ell,s}\cap D_{j,t}\ne\varnothing$ with $\ell\ne j$, add
\[
                    (x_\ell\ne s)\ \lor\ (x_j\ne t).
\]
There are only sixteen assignments. If signs must be chosen jointly, first fix a consistent choice or enumerate the allowed joint choices. A negative test says nothing about other mixtures. Cases proved by a price inequality can retain their own direct proof.

\paragraph{How to check a case.}
First identify the routes and critical cliques that survive each deletion. Next rule out one of the two directions required by Lemma~\ref{D:lem:direction}, or use the split test in Lemma~\ref{E:test}. Finally check multiplicities by Lemma~\ref{weighteddelete}. Some cases bound the dual sum directly. In those cases the price inequality replaces the multiplicity argument.

There are two distinct orders. A precedence in Lemma~\ref{lem:extra-precedence} orders actual jobs in time and can eliminate an overlap. A comparison arc orders the blocks from which two rounded sizes are drawn. A new precedence requires a proof that every newly formed time chain fits. It cannot simply be inserted into a topological ordering of block offsets.
\begin{theorem}[Local cost]\label{E:final}
For every demand template the columns of Lemma~\ref{lem:uniform} give \(P\le4/3\). In particular \(\cost_C(\mathbf 1)\le4/3\).
\end{theorem}
\begin{proof}
Lemmas~\ref{D:lem:extreme}--\ref{D:lem:micro} in Appendix~\ref{extremejobs} handle empty or intersecting wall sets, \(a\ge b\), and gaps too short for a job. Otherwise write \([s]\) for the merged class of \(s\). Every route can use at most one job starting in or before \([a]\) and ending in or after \([b]\). Let \(M\) collect all these jobs on routes. Among members of \(M\), write \(X\) for jobs satisfying only the first of \(s_i<a\), \(e_i>b\), and \(Y\) for jobs satisfying only the second. Write \(Z\) for those satisfying neither. A job satisfying both is a strict span.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.1cm,y=.49cm,font=\small]
\draw[->,navy] (0,0)--(10.3,0);
\fill[teal!8] (3.85,.1) rectangle (4.15,5.75);
\fill[teal!8] (5.85,.1) rectangle (6.15,5.75);
\foreach \x/\q in {0/0,4/a,6/b,10/1}{
\draw[dashed,navy!60] (\x,.1)--(\x,5.72);
\node[below] at (\x,0){\(\q\)};}
\foreach \x/\y/\z/\k in {0/4/5/A,6/10/5/B,2/5.93/3.8/X,4.07/8/2.6/Y,4.04/5.96/1.4/Z}{
 \filldraw[fill=teal!12,draw=teal] (\x,\z-.39) rectangle (\y,\z+.39);
 \node at ({(\x+\y)/2},\z) {\(\k\)};}
\end{tikzpicture}
\caption{The time interval between two extreme jobs. The shaded strips indicate merged classes, drawn wider for visibility. An \(X\)-job crosses the left endpoint, a \(Y\)-job crosses the right endpoint and a \(Z\)-job stays inside. Vertical position separates the examples and has no capacity meaning.}
\label{fig:gap}
\end{figure}

\stage{How to find the applicable proof.}
Figure~\ref{fig:gap} classifies the jobs in \(M\). First test for two strict spans using Lemma~\ref{D:lem:gap}. With exactly one strict span use the last row below. Otherwise the sizes of \(X,Y\) determine a unique row up to exchanging left and right.
\begin{center}\small
\begin{tabular}{@{}p{.225\linewidth}p{.57\linewidth}l@{}}
\toprule
Condition & Construction & Result\\\midrule
One side empty & Try two interior splits. If both fail, use additional precedence at the common last job. & \ref{E:newcap}\\
$|X|=|Y|=1$ & Try each separator. If both fail, their witnesses determine the split. & \ref{cor:singletons}\\
$|X|,|Y|\ge2$ & Assign the two extreme jobs on each side to different deletions. Resolve coincident choices in $Z$. & \ref{E:overlap}\\
$|X|=1,\ |Y|\ge2$ or reverse & Use a long job at the right, or use the common first job to separate the two largest ends. & \ref{E:singleton}\\
Exactly one strict span & Use an interior split or assign the strict span to a wall deletion. & \ref{E:strict}\\
\bottomrule
\end{tabular}
\end{center}
Coincident starts and ends stay in their weak order. To reverse a case replace \(s_i,e_i\) by \(1-e_i,1-s_i\), exchange \(L,R\) and \(X,Y\), and reverse endpoint trends. The demands and the prices are unchanged. This covers the other mixed-size case without a symmetry assumption on the input.

All the columns in these tests have descriptions of bounded size. We include the weak endpoint orders, merged classes, floor multipliers and all comparisons with the fixed section boundaries in the groups. When a deletion depends on a trend, we use only a lower bound on coverage that is valid for every trend. In the sign averages one can split each record equally between the two signs. The same lower coverage holds for every tuple, so Lemma~\ref{lem:uniform} gives the required dual constraints before the weighted lists are extracted. Every row gives \(d\le1/3\), hence \(P=1+d\le4/3\). Duality proves the cost claim.
\end{proof}

\section{Geometric diagrams and the rounding criterion}\label{G:sec:diagram}

We now consider geometric packing. All coordinates in this part refer to the displayed orientation. If rotations are allowed, they are chosen when the template is generated. A subsequent assignment to a slot respects its chosen orientation.

Consider at most \(k\) positive-area roles in one square, each side at least \(\lambda>0\). Both constants will be fixed before we choose the precision of the following construction. Select one separating axis for each pair, using the larger of the two gaps when both axes separate it. On that axis direct the pair from left to right or from bottom to top. For each axis this is a directed acyclic graph. A prescription of side lengths can be packed respecting the selected pairs if and only if every directed path has sum of lengths at most one on its axis. Indeed, put the lower coordinate of each role at the maximum sum on a predecessor path ending immediately before it, using zero when necessary.

Group the displays by number and kinds of roles, separation choices, and intervals of length at most \(a\) containing each side length of each role. Put \(t=ka\) and \(\xi=(2k+1)t\). Choose \(a\) so small that \(\xi\le10^{-12}\lambda\). In each display sort the coordinates on each axis, including the walls. Merge consecutive coordinates at distance at most \(t\), taking the transitive closure. Replace a cluster by one of its coordinates, keeping the walls fixed. We call this the \emph{diagram}. Write $[\ell_i,r_i]\times[b_i,t_i]$ for the true rectangle of role $i$, specifying explicitly when we use its diagram coordinates. Each change is at most \((2k+1)t\), the roles remain positive, and weak orders on each axis are preserved in the sense that strict inequalities may become equalities. Refine the groups by the weak orders before and after this operation. There are boundedly many groups. The diagram is used only to select inequalities. All packings use the true lengths.

In the diagram a horizontal arc joins a role to another immediately to its right if their sides touch, their closed vertical intervals intersect, and their chosen separation is horizontal. The vertical definition uses the other axis. Contacts along a positive segment always give the corresponding arc. At an isolated corner contact the pair has just one chosen axis. A horizontal route starts at the left wall, follows these arcs and ends at the right wall. Require at least two roles. Use the same convention vertically. A role spanning a whole axis in the diagram cannot be adjacent along that axis. After deletions use only routes all of whose roles survive.

\begin{lemma}[Chains not spanning the diagram]\label{G:lem:coverpaths}
If the sum of the individual group maxima on a separation path exceeds one, the path is a route in every diagram of the group.
\end{lemma}
\begin{proof}
A singleton cannot have this property. In every display the true lengths on the path sum to more than \(1-t\). Each gap on it and each end gap is smaller than \(t\). If consecutive roles are separated in the transverse direction, that gap is no larger by the choice rule. All the required contacts and wall incidences therefore occur in the diagram.
\end{proof}

\paragraph{Choice at a full junction.}
In making the diagram one may require that, whenever four roles occupy the four quadrants of a point with their respective corners there, exactly one diagonal pair has horizontal separation and the other vertical separation. To do so, first compress the coordinates as before. Consider the southwest, southeast, northwest and northeast roles \(A,B,C,D\), respectively. In the actual display they satisfy
\[
 r_A\le \ell_B,\qquad r_C\le\ell_D,\qquad t_A\le b_C,\qquad t_B\le b_D
\]
for true right, left, top and bottom coordinates. Indeed, positive compressed contact along a side implies actual strict overlap in the transverse direction, and the coordinate order fixes the separation. Thus one or both of \(r_A\le\ell_D\) and \(r_C\le\ell_B\) hold. Likewise at least one of \(t_A\le b_D\) and \(t_B\le b_C\) holds. Each diagonal pair has at least one allowed separation by disjointness of interiors. We can therefore choose different axes for the two pairs. A diagonal pair participates at just one such point. Refine the groups by these choices as usual. Lemma~\ref{G:lem:coverpaths} is unchanged, since each pair whose choice changed already touches in the compressed diagram on both axes. The choice at contacts outside full junctions is unchanged.

\paragraph{Alternating cycles.}
An alternating cycle consists of \(2s\) distinct roles, \(s\ge2\), with consecutive pairs, including the last and first, lying together on horizontal and vertical routes alternately. The two roles of a pair may be far apart on their route. The routes themselves may use further roles. A deletion is called sufficient if no alternating cycle survives. Destroying a route can therefore remove a relation between two retained roles.

\begin{lemma}[Intersection]\label{G:lem:cross}
A horizontal and a vertical route share at most one role. If they share none, they cross at a junction of four roles. The two diagonally opposite pairs at this junction use different separating axes.
\end{lemma}
\begin{proof}
Shrink all roles in the diagram on all sides by the same very small amount \(s>0\). Take \(s\) smaller than one hundredth of all positive differences between distinct coordinates on each axis. Cross an ordinary contact normally at its midpoint, and use normal segments to the walls. At a diagonal contact use ports close to its corner. With that corner as origin, a horizontal passage from southwest to northeast joins \((-s,-2s)\) to \((s,2s)\). A vertical passage from southeast to northwest joins \((2s,-s)\) to \((-2s,s)\). Reflect these choices for the other diagonal pattern, keeping horizontal travel rightward and vertical travel upward. Inside each shrunken role join the ports by a straight segment.

An ordinary contact is away from the corner neighborhoods. A shared role gives one positive crossing because the two chords join opposite pairs of sides. At a junction the same diagonal cannot be used on both axes. With four distinct roles the two diagonal passages have positive oriented determinant, as the displayed displacements show. There are no other intersections. To see the count directly, the horizontal curve is a graph \(y=f(x)\), the vertical one a graph \(x=g(y)\). The continuous function \(g(f(x))-x\) starts positive and ends negative, and every crossing changes its sign from positive to negative. This gives exactly one crossing.

This argument for one curve of each kind also works if a junction has two diagonal contacts on the same axis. In that case the two curves cannot both use diagonals there. In contrast, ordering several disjoint horizontal curves below will require excluding two horizontal diagonals.
\end{proof}

\begin{lemma}[Common role test]\label{G:lem:common}
In testing for a cycle, one may discard any route that contains fewer than two roles on still available opposite routes. If all still available vertical routes contain \(U\), no horizontal route through \(U\) can be used. The analogous assertions hold on exchanging the axes. These tests can be repeated.
\end{lemma}
\begin{proof}
Each route witnessing a cycle has two distinct cycle roles, each on an opposite witness. A horizontal route through \(U\) can meet an opposite witness only at \(U\), by Lemma~\ref{G:lem:cross}. The tests never discard a witness for an existing cycle.
\end{proof}

\begin{lemma}[Rounding a surviving set]\label{G:lem:order}
Consider a list of displays from one group, ordered so that each width and height is monotone, with independent choices of direction. We use increasing and decreasing in the weak sense and treat a constant list separately. After the same sufficient deletion in each display, the surviving roles admit a bounded number of rounded layouts at the original total weight, apart from an arbitrarily small fraction of demands at the ends of the list.
\end{lemma}
\begin{proof}
On the surviving roles draw a rank arc from each increasing dimension to every decreasing dimension on the same route, comparing only dimensions on the axis of that route. Ignore constant dimensions. In a directed cycle each role would have opposite trends on its two axes, and consecutive arcs would alternate axes. A directed two-cycle is excluded by Lemma~\ref{G:lem:cross}, and a longer simple cycle by sufficiency. Choose distinct even offsets \(c_i\in\{0,2,\ldots,2k-2\}\) in a topological ordering.

Regard the ordered weights as an interval of mass \(m_0\). Split it into \(B>2k\) consecutive blocks of equal mass, splitting displays as needed. For each \(j=1,\ldots,B-2k\), give the output layout weight \(m_0/B\). Reserve for role \(i\) its separate maximum width and maximum height over input block \(j+c_i\). These maxima dominate its full block demand. On any route, all blocks for increasing sides precede all blocks for decreasing sides. A display between the two block families dominates all the selected sides on that axis. If only one trend occurs, use the appropriate end display. All other separation paths fit by Lemma~\ref{G:lem:coverpaths}. Longest predecessor sums now give the actual layout. Each role misses mass at most \(2km_0/B\), which can be made as small as required. The argument permits fractional assignments to slots, since only their aggregate capacities are needed.
\end{proof}

\paragraph{Consequences for the local program.}
We call the distinct roles in an alternating cycle its \emph{turns}. By Lemmas~\ref{G:lem:order} and~\ref{lem:uniform}, a fixed sufficient deletion gives the indicator vector of its complement as a unit-cost supply. For a deletion depending on the monotone list, we will use a common supply as in~\eqref{four}.

\subsection{Reduction to triples}\label{sec:pre}
A \emph{triple} is a route of three roles. Call its middle role a \emph{marker} on that axis. We summarize how the shorter cases are resolved. Their detailed proofs are in Appendices~\ref{G:sec:middle}--\ref{G:sec:anypair}.
\begin{enumerate}
\item Theorem~\ref{G:th:anypair} gives four disjoint deletions admitting unit-cost rounding when a two-role route exists. For horizontal triples with a fixed common first role, Lemma~\ref{G:lem:commonwall} gives the same conclusion. Reflections and transposition give the other orientations.
\item On each axis record, for each marker, its set of first partners and its set of last partners in triples. Two markers belong to one class when both sets agree. Lemmas~\ref{G:lem:two-middle} and~\ref{G:lem:equiv} settle the cases of at most two markers, one class, or two classes one of which has just one marker.
\end{enumerate}
In both items some choices may depend on the monotone list. Their common supply still gives~\eqref{four}. All new deletions in the combinatorial argument below use the original junction rule and the alternating cycle criterion. The finite grouping can record every order and contact used here.

\paragraph{Long routes and spanning bars.}
If one axis has no route, all roles can be rounded. If its shortest route uses at least four roles, assign each role its shortest distance, counted in roles, from the starting wall. Every complete route visits the first four levels since a distance increases by at most one at each step. Each level gives one deletion. A role spanning the entire axis has no contact along that axis and is omitted from the distance calculation.

It remains to consider diagrams with shortest route length three on both axes. If there is a spanning bar, deleting it breaks every route on the perpendicular axis by continuity of the projections. On its own axis delete in turn the first wall roles, the last wall roles and the interiors, omitting all bars from these three sets. Each deletion breaks every route on this axis. We can therefore assume that no bar occurs.

\section{Choosing the six triples}\label{sec:selection}
Assume that the cases just listed do not apply. We first choose three triples on each axis. They must have different markers, but their endpoints may repeat.

\begin{lemma}\label{selection}
On either axis there are two disjoint triples. Moreover, one of the following holds.
\begin{enumerate}
\item We can select three triples with distinct markers and distinct ordered pairs of endpoints, including two disjoint triples.
\item There are exactly two possible endpoint pairs. They are disjoint, and each occurs with at least two markers. We may choose either pair twice and the other once, using three distinct markers.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a network with three layers of roles, the first wall, the markers and the last wall. Its arcs are contacts in triples. The layers are disjoint. Any first partner and last partner of the same marker can be used together. Thus the paths through the layers are exactly the triples. Give each role unit capacity. Integral flow and the minimum cut theorem show that if there are no two disjoint triples, then one role meets every triple. This is a common endpoint or the sole marker, both settled above.

Now join each marker to each of its ordered pairs of partners in a bipartite graph. The two disjoint triples give a matching of size two. If the matching can be enlarged, augment once. Both previously matched pairs remain matched, possibly to other markers. Since their endpoints are disjoint, this gives the first conclusion.

Otherwise K\H{o}nig's theorem gives a vertex cover of size two. Two markers in the cover would be all the markers. One marker and one pair would leave only a single fixed pair for every other marker, so there would be at most two classes with one a singleton if there were two. The remaining cover consists of the two pairs from the disjoint triples. A marker realizing both would also realize their two crossed pairs by independence of its partner choices. Hence each marker realizes just one pair. The two classes each have at least two members, as claimed.
\end{proof}

\subsection{When two pairs are forced}\label{sec:mixed}
The next restriction is useful when the second outcome of Lemma~\ref{selection} occurs. We use horizontal terminology. Let the pairs be $(A,C)$ and $(E,G)$, with marker sets $M_1,M_2$. Their horizontal intervals have the form $[u_i,e_i]$, with $u_1=r_A$, $e_1=\ell_C$, $u_2=r_E$ and $e_2=\ell_G$.

\begin{lemma}\label{mixed}
Either four pairwise disjoint sufficient deletions exist or, after reflecting and relabelling, $u_1=u_2=u$ and $A$ lies below $E$. In the latter case all of $M_1$ lies below $M_2$. For the highest marker $D$ in $M_1$ and the lowest marker $F$ in $M_2$,
\begin{equation}\label{pin}
                  t_D\ge t_A,\qquad b_F\le b_E .
\end{equation}
The corresponding assertion holds on the vertical axis.
\end{lemma}
\begin{proof}
Use the two wall sets as the first two deletions. Label every other nonmarker $I$ or $J$. An immediate horizontal successor of a left-wall role must receive $I$, and an immediate predecessor of a right-wall role must receive $J$. Only a marker could require both. The remaining labels are arbitrary.

We seek a red-blue coloring of the interiors, with $M_1$ red, $M_2$ blue, and unlike colors on the horizontal arcs of types
\[
                  I\to J,\qquad I\to M,\qquad M\to J,\qquad M\to M ,
\]
where $M$ denotes any marker. A route with a monochromatic interior would then be a triple. Indeed its first interior is $I$ or $M$ and its last is $J$ or $M$. If there are at least two, the first transition to $J$ or $M$ after the first interior is forbidden. Deleting either color leaves only triples from one class. Each pair of horizontal turns would include one of that class's two fixed endpoints. No vertical route can join this endpoint to another turn, since both occur on some surviving horizontal triple. This excludes every alternating cycle.

At each contact coordinate the constraints form a bipartite graph between roles ending there and roles starting there. Each nonmarker participates at most one coordinate. A conflict with the prescribed colors must therefore occur along a path with marker endpoints and only nonmarkers inside. Two markers of the same class, if at the same coordinate, are on the same side of this graph. For distinct classes, a path requiring unlike colors is compatible. Thus a conflict requires two markers of distinct classes on the same side. Their left coordinates or their right coordinates agree. Reflect to put this conflict on the left.

Order $A$ below $E$. On the line $x=u$ the contacts of $A,E$ with their markers respect this order. A reversal would require both contacts to be diagonal at the same junction, both horizontal. Hence $M_1$ lies below $M_2$. In particular $t_D>b_A$ since at least two vertically disjoint markers touch $A$, and $b_F<t_E$ by symmetry.

Take the conflicting path at $u$ with only nonmarkers inside. Each internal $I$ ends at $u$ and avoids the open height intervals of both $A$ and $E$ by disjointness. Each internal $J$ starts at $u$ and avoids them as well, since positive overlap would have forced label $I$. The union of the internal height intervals is connected by the contacts. It meets both a lower and an upper marker. It cannot lie below $A$, since the upper marker starts at or above $t_D>b_A$. Nor can it lie above $E$, since the lower marker ends at or below $b_F<t_E$. It lies between $t_A$ and $b_E$. Contact at each end of the path now gives~\eqref{pin}.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=.72cm,font=\small]
\fill[navy!8] (0,0) rectangle (2.4,2.1);
\fill[navy!8] (0,4.7) rectangle (2.4,6.8);
\draw[navy,thick] (0,0) rectangle (2.4,2.1) (0,4.7) rectangle (2.4,6.8);
\node at (1.2,1.05) {$A$};\node at (1.2,5.75) {$E$};
\foreach \y/\z/\col/\v in {0.25/1.1/coral/Z,1.4/2.65/coral/D,4.25/5.15/deep/F,5.35/6.55/deep/Z'}{
\fill[\col!10] (2.4,\y) rectangle (4.8,\z);
\draw[\col,thick] (2.4,\y) rectangle (4.8,\z);
\node[\col] at (3.6,{(\y+\z)/2}) {$\v$};}
\draw[deep,thick,fill=pale] (1.15,2.3) rectangle (2.4,3.3) (1.45,3.45) rectangle (2.4,4.55) (2.4,2.9) rectangle (3.35,4.02);
\node at (1.78,2.8) {$I$};\node at (1.92,4) {$I$};\node at (2.88,3.46) {$J$};
\draw[navy,densely dashed] (2.4,-.15)--(2.4,7.05) node[above] {$x=u$};
\draw[navy!65,dashed] (0,2.1)--(4.8,2.1) (0,4.7)--(4.8,4.7);
\node[anchor=west,text width=7.65cm,align=left] at (5.45,3.38) {\textbf{The obstruction at a common coordinate.}\\[3pt]
The path $D,I,J,I,F$ requires equal colors at its ends. Its three internal roles fit between the two dashed horizontal lines. The top of $D$ must reach the lower line, and the bottom of $F$ must reach the upper line. The drawing shows only the relevant contacts.};
\end{tikzpicture}
\end{center}

\subsection{Four wall codes}\label{sec:codes}
Use the shrunken drawing in Lemma~\ref{G:lem:cross}. Horizontal curves can be drawn disjointly from bottom to top. Distinct markers have separate interiors, and two horizontal diagonals cannot cross. Inside a shared wall role choose distinct points on the outside wall in the order of the ports on the other side. Join the ports in this order within the role. The same construction gives three vertical curves from left to right. Inside a role shared by both families, chords connecting opposite sides give a single crossing for each opposite pair. Each pair of opposite curves crosses exactly once, and the crossings occur in the order of the opposite family.

A horizontal role touching the bottom wall must be on the lowest horizontal curve, possibly shared with another curve. Otherwise a segment inside its shrunken role with a short normal extension to the wall would meet a lower curve not using that role. The corresponding restriction holds at every wall. Distinct partners on any one wall appear in curve order.

Record four digits in the order left, right, bottom, top. On each wall use $0$ for three distinct endpoints, $1$ when the first two curves share their endpoint and $2$ when the last two share. Shared endpoints are consecutive, and the selected disjoint pair excludes a triple repetition.
\begin{itemize}
\item With distinct endpoint pairs on both axes, rotations and reflections leave the ten representatives
\[
\cas{0000},\ \cas{0001},\ \cas{0012},\ \cas{0101},\ \cas{0102},\ \cas{0112},\ \cas{0120},\ \cas{0121},\ \cas{1212},\ \cas{1221}.
\]
\item If exactly one axis has the two fixed pairs, consider the two digits on the other axis. If they are both zero, orient the diagram as \cas{0011}. If only one digit is nonzero, orient the distinct-pair family horizontally with digits $0,1$. Choose the repeated vertical pair on the left. This gives \cas{0111} and eliminates the need for \cas{0122}.
\item If the other digits are both nonzero, they must be different. Put the fixed pairs horizontally, with their conflicting side on the left by Lemma~\ref{mixed}. Reflect vertically as necessary to put the vertical digits in order $1,2$. Choose the lower pair twice. This gives \cas{1112}.
\item With two fixed pairs on each axis put the two conflicting sides at left and bottom. Choose the lower horizontal pair twice and the left vertical pair twice. This gives \cas{1111}.
\end{itemize}
In \cas{1112} and \cas{1111} choose $D$ as the second horizontal marker and $F$ as the third. The first is any other marker from $M_1$. Impose the tie and~\eqref{pin}. In \cas{1111} apply the transposed rule vertically too. In \cas{0011} and \cas{0111} no additional restriction is needed.

\section{Certificates for the six triples}\label{sec:verify}
Mark the roles of the selected triples. The proof keeps all possible routes through the unmarked part of the diagram, including routes of unbounded length. We first enumerate the marked rectangles. We then replace the other rectangles by vertices for connected regions, adding a marked rectangle in some cases.

\subsection{Enumerating the marked rectangles}
On each triple number the successive positions $0,1,2,3,4$. Even positions denote roles, odd positions contacts. Write the three crossing positions on each curve as a nondecreasing word.

\begin{center}
\begin{tikzpicture}[x=1.09cm,y=.73cm,font=\small]
\foreach \off/\lit in {0/L,2/M,4/R}{
 \draw[navy,thick,fill=navy!5] (\off,0) rectangle (\off+2,1.3);
 \node at (\off+1,.65) {$\lit$};}
\foreach \x/\i in {1/0,2/1,3/2,4/3,5/4}{
 \fill[deep] (\x,0) circle[radius=1.65pt];
 \node[below=1.5pt,deep] at (\x,0) {$\i$};}
\begin{scope}[xshift=8.05cm]
\foreach \x/\y/\n in {0/0/A,1.5/0/B,0/1.5/C,1.5/1.5/D}{
 \draw[navy!65,fill=navy!4] (\x,\y-.8) rectangle (\x+1.5,\y+.7);
 \node at (\x+.75,\y-.05) {$\n$};}
\draw[coral,thick,-{Latex}] (.85,-.6)--(2.15,2);
\draw[deep,thick,-{Latex}] (2.8,.05)--(.2,1.35);
\end{scope}
\end{tikzpicture}
\end{center}
The two entries for a crossing have the same parity. An odd position cannot repeat. The opposite diagonal at that junction is unique and the opposite step includes a marker, different for the three opposite triples. An even position can repeat only if the corresponding opposite curves share the role there.

Enumerate the six words with these restrictions. First identify endpoint repetitions, then identify the two occurrences at each even crossing. Reject unintended identifications within a family and roles shared by opposite curves without that recorded crossing. At each odd crossing try the two ways of placing the steps on opposite diagonals. Equate the four corner positions. Impose also the wall incidences and contact equalities along the triples.

For each axis independently enumerate the weak orders of the remaining endpoints including the walls. Require positive lengths, intersection of closed transverse projections at contacts, the wall restrictions in Section~\ref{sec:codes} and the stated conditions for the two exceptional codes. The next equal level is a nonempty set of unplaced endpoints. All its strict predecessors must already have been placed and each weak predecessor must be placed by this level. These choices generate every admissible order. Replace distinct coordinates by ranks for the finite check. Combine the two orders and reject overlapping marked interiors and positive side contacts that would give a two-role route.

\subsection{Keeping arbitrary additional roles}
Draw the grid of all marked coordinates and walls. Give each marked role a vertex. Join free open grid cells by side adjacency. Each connected component gets one more vertex, called a \emph{pocket}. Every unmarked role belongs to one pocket because the cells it meets in positive area are connected by sides.

A contact between different vertices is visible on the grid. A positive contact crosses a cell side. An isolated diagonal contact between different vertices must be at a grid vertex. Away from the grid vertices an open neighborhood lies in one cell or straddles the interior of a grid edge. Free cells sharing such an edge are in the same pocket, and a marked role there has no corner.

Build a directed graph on each axis, adding source and sink walls. Include wall incidences and all side adjacencies, directed east or north. At a grid vertex where a marked role occupies adjacent quadrants neither diagonal can be an isolated corner contact. Elsewhere allow a pocket to have a corner in any of its quadrants. Try both assignments of different axes to the two diagonal pairs, respecting all forced steps in the triples. A pocket label can repeat. If some quadrants are empty in the actual display, at most one diagonal is required, so such an assignment still exists. Exclude arcs between marked roles that would form a two-role route.

\subsection{Coverage and the deletion test}
The logical order matters. Fix a concrete diagram, then choose a branch representing it. This choice must work simultaneously for both axes. Once the branch is fixed we may choose a partition into four deletion sets. The four tests use that same partition.
\begin{lemma}[Coverage of the marked grid]\label{gridcoverage} Fix a compressed diagram with the separation choices of Section 5. Assume the selection lemmas have produced six ordered triples with their prescribed disjoint curves, one crossing per opposite pair and one of the permitted wall codes. Suppose there is no two-role route. Then some branch of the marked placement and contact enumeration represents every route simultaneously.
\end{lemma}
\begin{proof}

\sub{From six triples to a marked placement}
Read off the nine crossings in curve order. A shared role gives even positions on both triples. A junction gives odd positions on both and determines which diagonal is horizontal. The words are nondecreasing. An odd position cannot be used twice, since the opposite step at that junction has a unique diagonal and contains a marker unique to its triple. Two uses of an even position require a common role on the opposite curves. Within a family only consecutive curves with the prescribed repeated endpoint can share a role.

Identify the occurrences of each shared role. The intersection lemma ensures that every role shared by opposite triples is recorded at their crossing. The program can therefore choose the actual identities and the actual diagonal signs. Contact equalities and wall incidences hold by construction. The transverse closed intervals at a contact intersect. The extreme-curve restrictions and the additional inequalities for the exceptional codes are precisely where the earlier selection results are used.

On either axis replace distinct coordinates by successive ranks. At a recursion step take every remaining endpoint of minimum rank. Its strict predecessors have been placed. Every weak predecessor has been placed or belongs to the same set. A path of weak comparisons containing a strict one also gives a strict comparison, so propagation cannot exclude this choice. Induction generates the actual weak order, including all ties. The two orders together pass the interior and two-role filters by hypothesis.

\sub{From the marked placement to both graphs}
An unmarked rectangle meets a product of consecutive rows and consecutive columns in positive area. All these cells are free and side-connected, so its vertex is unique. For a contact of positive length choose a relative interior point away from all transverse grid lines. If the point lies inside a cell, both roles belong to the same pocket. Otherwise the two incident cells give the required side arc. At a wall, the same argument gives the wall arc.

An isolated corner between different vertices must be a grid vertex. Away from such a vertex, the incident free cells are identical or side-adjacent, and a marked rectangle has no corner. At a grid vertex a marked rectangle spanning adjacent quadrants precludes an isolated diagonal contact. Otherwise choose the axes from the actual junction. With both diagonals present Section 5 gives opposite choices. With just one diagonal, complete its choice arbitrarily on the other pair using the unused axis. A forced step between marked roles at such a corner is a real diagonal, so the actual choice respects it. No deleted two-role arc is needed by hypothesis.

Contracting adjacent equal images thus gives the required walks simultaneously. If an algorithm accepts the union of several choices, apply Lemma~\ref{delete} below. In a refinement the same argument applies before filtering. Every actual arc between different parent vertices maps to a permitted parent arc, so filtering preserves it.\end{proof}
\sub{A projection lemma}
Fix a physical diagram and a deletion. On each axis $a\in\{x,y\}$ let $G_a$ be the corresponding abstract graph with source and sink. Let $\pi$ send each surviving role to its marked vertex or pocket. Suppose that every surviving route maps to a source-to-sink walk after equal consecutive images are contracted. Some vertices are certified to have at most one surviving preimage.

Let $T_0$ be the nonwall vertices lying on a source-to-sink walk in \emph{each} graph. If any member of $T_0$ lacks the singleton certificate, report undecided. Otherwise define
\[
 T_{j+1}=\{v\in T_j:\ \text{for each }a\text{ there is }w\in T_j\setminus\{v\}
          \text{ with }v\leadsto_a w\text{ or }w\leadsto_a v\}.
\]
All reachability queries use the fixed graphs after the deletion. A vertex removed from $T_j$ remains available inside a walk.

\begin{lemma}[Checking a deletion]\label{delete}
If $\card{T_j}<4$ for some $j$ after the singleton test, no alternating cycle survives.
\end{lemma}
\begin{proof}
Suppose a surviving cycle has turns $i_1,\ldots,i_{2s}$, with $2s\ge4$. Each turn lies on one witnessing route of each axis, hence its image belongs to $T_0$. The singleton test makes the images of these distinct roles distinct. If all images belong to $T_j$, each image has one partner of each axis among them. The route witnessing that pair gives a walk containing both, so one reaches the other. Thus every image belongs to $T_{j+1}$. Induction contradicts $\card{T_j}<4$.

Consequently a graph containing additional arcs is safe for this test with the same vertex map and singleton guarantees. It may preserve spurious turns. It cannot remove a real witness. The converse implication is unnecessary.

For two vertices lying on wall-to-wall walks, reachability in either direction is sufficient for a common walk. Concatenate a prefix, a connecting walk and a suffix. Repeated vertices are allowed, which is essential when a pocket represents several tiles.
\end{proof}

\paragraph{Example of a certificate.}
Number the cells of a $3\times3$ diagram as shown. Give the southwest--northeast diagonals the horizontal axis and the other diagonals the vertical axis at all four junctions. Ordinary side contacts are also present. The three rows and three columns give code \cas{0000}.

\begin{center}
\begin{minipage}{.32\linewidth}\centering
\begin{tikzpicture}[x=1.16cm,y=1.16cm,font=\small]
\foreach \x/\y/\v/\col in {0/0/A/navy,1/0/B/deep,2/0/C/coral,0/1/D/navy,1/1/E/deep,2/1/F/gray,0/2/G/coral,1/2/H/deep,2/2/I/gray}{
 \fill[\col!13] (\x,\y) rectangle ++(1,1);
 \node at (\x+.5,\y+.5) {$\v$};}
\draw[navy] (0,0) grid[step=1.16cm] (3,3);
\foreach \x in {1,2}\foreach \y in {1,2}{
 \draw[coral,thick,-{Latex[length=1.4mm]}] (\x-.25,\y-.25)--(\x+.25,\y+.25);
 \draw[deep,thick,-{Latex[length=1.4mm]}] (\x+.25,\y-.25)--(\x-.25,\y+.25);}
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.63\linewidth}\centering
\small
\begin{tabular}{@{}ll@{}}\toprule
Deleted roles & Possible turns before pruning\\\midrule
$A,D$ & $G,H,I$\\
$C,G$ & $B,E,H$\\
$F,I$ & $A,B,C$\\
$B,E,H$ & None\\\bottomrule
\end{tabular}
\end{minipage}
\end{center}
For example, after deleting $A,D$ any horizontal route must start at $G$ and stay in the top row. After deleting $C,G$ the two routes through the middle row and column still exist, but only $B,E,H$ belong to routes of both kinds. Each row of the table leaves fewer than four possible turns. The deleted sets partition the nine roles.

\paragraph{Splitting a pocket.}
Call an arc between a pocket and a marked role or a wall a \emph{gate} of that pocket. Each gate specifies the coordinate of one side of the pocket tile using it. In particular, a horizontal entry from a marked role specifies the left side at that role's right coordinate. An arc between two pockets remains in the graph and is never used as a gate.

Suppose two nonempty gate families $L,R$ are such that no tile can use a gate from each family. Divide the pocket into two sets, the first containing every tile using a gate in $L$, the second containing every tile using a gate in $R$. Allocate all other tiles arbitrarily. This gives two deletion choices in place of one. Deleting the first set suppresses every arc in $L$, deleting the second suppresses $R$, and deleting both removes the pocket. Each of the four deletions is checked in its own resulting graphs. The same turn test applies, since the surviving pocket can still stand for many roles.

To test incompatibility of two gates, use the following necessary conditions for one tile to serve both.
\begin{itemize}
\item Two specifications of the same side must agree.
\item For opposite sides the coordinates must be strictly ordered. Some grid row or column of the pocket must contain the entire intervening span. Indeed, slice the proposed tile at a transverse coordinate in its interior off the grid lines.
\item For perpendicular sides the cell on the inside of the specified corner must belong to this pocket. Two gates to the same marked role cannot use different axes, by the separation rule for that pair.
\end{itemize}
The test also uses one of three cases. Either no tile spans the bounding width of the pocket, or none spans its bounding height, or the pocket is a rectangle filled by a single tile. Indeed, two spanning tiles on different axes have intersecting interiors, so they coincide and fill the bounding rectangle. In either of the first two cases we exclude a pair of gates specifying the forbidden span. In the last case the pocket can count as one possible turn. For any proposed split the checker only needs pairwise incompatibility across $L,R$. Searching maximal choices suffices for finding certificates. A split can always be used as an ordinary whole-pocket deletion by assigning both sets to the same deletion.

\paragraph{Marking an additional tile.}
For a pocket and an axis, say a tile is a \emph{bridge} if it uses an entering gate and a leaving gate on that axis. In the case that no bridge exists, every entering gate is incompatible with every leaving gate on that axis. If this case has a certificate, it remains to consider the case that at least one bridge exists.

Choose a bridge with lowest lower transverse coordinate, breaking ties arbitrarily. One may instead choose the greatest upper transverse coordinate, consistently for the enumeration. Mark the chosen bridge. Its two axial coordinates are specified by gates. For the other two coordinates enumerate all weak orders relative to the old levels, requiring positive length. Multiplying the old ranks by three leaves two available positions in each open gap. For a single new coordinate in a gap use the first position, and for two use both. Reject a proposed placement that occupies cells outside the chosen pocket.

Construct the refined grid and its pockets as before. Each refined vertex has a unique old vertex containing it. Keep an arc only if it lies inside one old vertex or projects to an allowed old arc. Every actual contact survives this restriction. In each resulting graph pair the new marked tile must still have incoming and outgoing arcs on the chosen axis to old marked roles or the corresponding walls. A branch failing this requirement cannot represent the chosen bridge.

For a lowest bridge, a refined pocket in the original pocket entirely below the bridge in transverse order has no bridge on the selected axis if there is no arc on that axis between the refined pocket and the newly marked tile. Indeed both gates of such a bridge would involve only old marked roles or walls, contradicting minimality. The corresponding highest-bridge test is identical. Apply the gate tests to these graphs, using this additional exclusion whenever available. This procedure only needs a bounded refinement to produce the certificates. Each successful case split covers every possibility for the original unmarked roles.

\subsection{Two examples of refinement}
The first example isolates a gate conflict. The horizontal entries at different coordinates cannot serve the same rectangle.

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=.94cm, every node/.style={font=\small}]
\foreach \offset in {0,7.4}{
\begin{scope}[xshift=\offset cm]
\fill[sea!7] (0,0) rectangle (4,4);
\draw[draw=navy,fill=navy!14] (0,0) rectangle (1,2);
\draw[draw=navy,fill=navy!14] (0,2) rectangle (2,4);
\draw[draw=navy,fill=navy!14] (3,0) rectangle (4,4);
\draw[navy] (0,0) rectangle (4,4);
\node at (.5,1) {$A$};\node at (1,3) {$B$};\node at (3.5,2) {$C$};
\foreach \xx in {1,2,3}{\node[below] at (\xx,0) {$\xx$};}
\end{scope}}
\foreach \x/\y/\a in {1/1/g_1,2/3/g_2,3/1/h}{
 \draw[rust,thick,-{Latex[length=2.2mm]}](\x-.34,\y)--(\x+.34,\y);
 \node[above,rust] at (\x,\y+.08) {$\a$};}
\node[sea] at (2.54,2.1) {$P$};
\node[navy,above] at (2,4.07) {Two different entry gates};
\begin{scope}[xshift=7.4cm]
\draw[draw=sea,fill=sea!26,very thick] (1,.68) rectangle (3,1.52);
\node at (2,1.1) {bridge};
\node[sea] at (2,.34) {$P'$};
\draw[dashed,navy!70] (2,1.53)--(2,2);
\node[navy,above] at (2,4.07) {After marking the lowest bridge};
\end{scope}
\end{tikzpicture}
\end{center}
\imptext{A split.} A tile serving $g_1$ has left coordinate 1. A tile serving $g_2$ has left coordinate 2. Hence no tile serves both. In the actual display put the tiles serving $g_1$ into one part and those serving $g_2$ into the other. Assign all remaining tiles arbitrarily once. Deleting a part suppresses its gates, while deleting both removes the pocket. The argument does not assume the converse, since more contacts might disappear.

In the figure, $P'$ is strictly below the selected tile in its interior, and no horizontal adjacency to that tile is possible. Any horizontal bridge in $P'$ would have both gates at old marked roles or walls. It would already have been a bridge of $P$ with a lower bottom. This explains why the exclusion needs \emph{both} the extremal choice and the missing adjacency.

\paragraph{A complete branch for wall code \texttt{0001}.}
This is the first parent sent to the extra-tile test for code \texttt{0001}, array 2, placement 12\,125 in program order. Its horizontal triples are $(0,1,2),(3,4,5),(6,7,8)$, and its vertical triples are $(0,3,6),(1,4,6),(2,5,8)$. The grid records ranks. At the junctions $(1,1),(1,2),(2,2)$ the southwest--northeast diagonal is horizontal. At $(2,3)$ it is vertical.

\begin{center}
\begin{tikzpicture}[x=1.30cm,y=.82cm, every node/.style={font=\small}]
\foreach \offset in {0,7.2}{
\begin{scope}[xshift=\offset cm]
\foreach \xa/\ya/\xb/\yb/\v in {0/0/1/1/0,1/0/2/1/1,2/0/3/2/2,0/1/1/2/3,1/1/2/2/4,2/2/3/3/5,0/2/1/5/6,1/4/2/5/7,2/3/3/5/8}{
 \draw[draw=navy,fill=navy!6] (\xa,\ya) rectangle (\xb,\yb);
 \node at ({(\xa+\xb)/2},{(\ya+\yb)/2}) {$\v$};}
\foreach \a in {0,1,2,3}{\node[below,gray,font=\scriptsize] at (\a,0) {\a};}
\foreach \a in {1,2,3,4,5}{\node[left,gray,font=\scriptsize] at (0,\a) {\a};}
\end{scope}}
\node[above,navy] at (1.5,5) {Original pocket};
\draw[draw=sea,fill=sea!12] (1,2) rectangle (2,4);
\node[sea] at (1.5,3) {$P$};
\foreach \a/\b in {1/1,1/2,2/2,2/3}{\fill[rust] (\a,\b) circle(1.7pt);}
\begin{scope}[xshift=7.2cm]
\node[above,navy] at (1.5,5) {Bridge at levels $(6,7)$ after scaling};
\draw[draw=sea,fill=sea!12] (1,2.33333) rectangle (2,4);
\node[sea] at (1.5,3.2) {$10$};
\draw[draw=rust,fill=rust!24] (1,2) rectangle (2,2.33333);
\node[rust,font=\scriptsize] at (1.5,2.16666) {$9$};
\draw[rust,thick,-{Latex[length=1.6mm]}] (.7,2.16666)--(1.28,2.16666);
\draw[rust,thick,-{Latex[length=1.6mm]}] (1.72,2.16666)--(2.3,2.16666);
\end{scope}
\end{tikzpicture}
\end{center}

\imptext{If there is no horizontal bridge,} put all tiles using horizontal entries into $P^-$ and all using horizontal exits into $P^+$. Assign the rest once. The four deletions
\[
  \{1,2\},\quad\{0,3,P^-\},\quad\{4,7,8\},\quad\{5,6,P^+\}
\]
pass the test when the respective entry or exit arcs are suppressed.

\imptext{If a bridge exists,} the lowest one fills the width of $P$. Multiply old levels by three. Distinct endpoint classes among $6,7,9,10,12$ yield ten orders, where $7,10$ denote the two open gaps. The two additional orders $(7,8),(10,11)$ have both endpoints in one gap. Eight orders pass with whole pockets. For the other four, the pocket below the bridge admits the no-bridge split described above. All twelve checks work on the union of allowed child arcs after projection.

\sub{How to check the first child by hand}
The new tile $9$ uses the horizontal gates $6\to9\to5$. The remaining pocket is $10$. The original search returned the following partition. The middle column intersects the two sets of vertices on wall-to-wall walks.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Deletion & Initial candidates & Reason to accept\\\midrule
$\{1,2\}$ & $\{0,3,6\}$ & Three marked roles\\
$\{4,6\}$ & $\{2,5,9\}$ & Three marked roles\\
$\{3,5,8\}$ & $\{1,2,4\}$ & Three marked roles\\
$\{0,7,9,10\}$ & $\{2,3,4,5\}$ & Only $2\to5$ gives a vertical pair\\
\bottomrule
\end{tabular}
\end{center}
In the last row, $3,4$ have no vertical partner and the test stops with $\{2,5\}$. This example treats one parent. For the general computation, Appendix~\ref{app:source} includes the generation of the orders, the tests of the four deletion sets and the independent count of placements.
\paragraph{A finite procedure independent of the search order.}
For clarity, the following exhaustive version suffices to define the test. The faster implementation below uses only a subset of the possible certificates. An answer of \emph{yes} may always be used. An answer of \emph{undecided} must lead to a further test or to an unresolved case.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every marked placement, generate the compatible diagonal assignments. For each, construct the two directed graphs. It suffices to treat the union of a family of graph pairs whenever a single certificate works on the two union graphs.
\item Try every assignment of the marked roles and the pockets to four sets. Return yes for this graph pair if all four deletions pass Lemma~\ref{delete}.
\item For every combination of the possible spanning cases of the pockets, try an unsplit pocket or all pairs of incompatible gate families for that pocket. With these units repeat the four-set test, suppressing the corresponding arcs. If every combination of spanning cases has a successful choice, return yes. Different combinations may use different choices.
\item If still needed, try every pocket and axis, and either extremal choice of a bridge. First require a successful Step~3 under the assumption that there is no bridge on that axis in that pocket. Then enumerate all positions of the extremal bridge. For every position and every compatible refined graph pair require a successful Step~2 or~3 on the refinement, with the additional exclusions just proved. Return yes if this succeeds for some pocket, axis and choice of extremum. No second bridge is needed. Otherwise return undecided.
\end{enumerate}
All loops are finite. In a concrete diagram a gate split assigns \emph{actual} roles to the units before any of the four deletions are made. Thus the four successful tests never delete the same role twice. The existential choices in Steps~2--4 may depend on the diagram, while the guarantee of three surviving copies is common to all diagrams.

\paragraph{Why a successful search covers every diagram.}
Fix a realizable diagram and follow its choices through the search. At a junction its arcs are contained in the tested union, or one of the children retains its choices. Removing arcs cannot create a forbidden path. At a gate the actual spanning case selects a tested alternative. At a bridge either the absence test applies or the actual extremal position selects a refinement. Thus at each branch at least one child still represents the diagram. Induction from the terminal tests back to the root gives the four disjoint deletions for this diagram. This argument requires coverage of every realizable case. It allows extra branches that no diagram realizes.

\subsection{What the finite computation checks}
The program \texttt{orders.py} generates the fourteen sets of marked orders. The program \texttt{contacts.cpp} first takes the union of possible arcs over all undecided junctions. If that graph has no certificate under the first test, it branches on the junctions. When one choice adds no arc to the current graph, the other choice already covers their union. It therefore suffices to check this larger graph. The same rule is used after a bridge is marked.

A certificate assigns all deletion units to four disjoint sets. The search tries small sets for the first three deletions and assigns the remainder to the fourth. It may retry earlier successful partitions, always testing them on the current graphs. The file \texttt{simple.hpp} includes a fast path enumeration with a reachability fallback. A separate reachability test rechecks each accepted partition. The files \texttt{gates.hpp} and \texttt{bridges.hpp} implement the refinements, again checking the final sets for disjointness and recomputing reachability. Exceeding a search limit cannot certify a case.

\begin{center}\small
\begin{tabular}{@{}crrrrrr@{}}
\toprule
Code & Arrays & Placements & Splits & Gates & Extra role & Unresolved\\
\midrule
0000 & 171 & 47,603 & 73 & 0 & 0 & 0\\
0001 & 242 & 466,144 & 360 & 21 & 6 & 0\\
0011 & 384 & 2,205,384 & 1,600 & 244 & 8 & 0\\
0012 & 165 & 835,800 & 1,022 & 30 & 0 & 0\\
0101 & 218 & 2,252,856 & 4,196 & 1,274 & 22 & 0\\
0102 & 271 & 2,083,150 & 1,699 & 423 & 49 & 0\\
0111 & 270 & 7,236,844 & 44,525 & 31,890 & 238 & 0\\
0112 & 184 & 2,311,190 & 6,988 & 2,830 & 64 & 0\\
0120 & 381 & 38,137,064 & 398,936 & 392,740 & 620 & 0\\
0121 & 224 & 56,393,360 & 41,576 & 29,252 & 136 & 0\\
1111 & 296 & 162,384 & 14,212 & 616 & 32 & 0\\
1112 & 205 & 701,310 & 13,304 & 3,441 & 71 & 0\\
1212 & 150 & 2,420,320 & 3,616 & 1,914 & 64 & 0\\
1221 & 99 & 1,268,416 & 2,513 & 1,185 & 64 & 0\\
\midrule
Total & 3,260 & 116,521,825 & 534,620 & 465,860 & 1,374 & 0\\
\bottomrule
\end{tabular}
\end{center}
The second column counts oriented crossing arrays with weak orders on both axes, before the additional tests of Lemma~\ref{mixed}. The third counts order pairs after those tests, the interior disjointness test and the positive two-role test. Of these placements, $115{,}861{,}009$ remain consistent with the diagonal rule and the prescribed steps. The next column counts placements needing junction choices after the union test. The following two counts are branches reaching each refinement. Different crossing arrays can describe the same placement.

Two additional checks use different enumerations. The program \texttt{crosscheck.py} builds the nine crossings one cell at a time and inserts coordinate variables successively into existing levels or new gaps. The sets of weak orders agree on both axes with the primary generator. The file \texttt{placements.cpp} groups orders by their pairwise conflicts. It checks both the total number of placements and the number consistent with the diagonal rule, without constructing pockets. The gate checker also rechecks accepted splits by testing the smallest possible grid footprints for a tile serving two gates.

\begin{theorem}[Four complementary layouts]\label{struct}
For every geometric template in the stated model, four unit-cost layouts can be chosen on each monotone list so that each role occurs at least three times altogether. In particular $P\le4/3$.
\end{theorem}
\begin{proof}
Section~\ref{sec:pre} handles the cases outside the triple reduction. Lemmas~\ref{selection} and~\ref{mixed} either give the conclusion or permit one of the selections in Section~\ref{sec:codes}. Every resulting diagram occurs in the enumeration. Its unmarked roles and actual contacts satisfy at least one branch of each refinement. All branches have certificates by the finite check. Lemma~\ref{delete} gives four disjoint sufficient deletions, and~\eqref{four} bounds the price. All tests are uniform after grouping by the diagram and contacts. When needed one can simply try all four-color assignments on the bounded set of roles in the input template. The finite verification is a proof of existence, independent of the input.
\end{proof}

\section{Can four copies be covered by five bins?}\label{sec:five}
Replacing $3/4$ by $4/5$ in Proposition~\ref{uniformbatch} would give $1+\ln(5/4)$. We show why the general replacement fails and give a class where it succeeds.

\subsection{An obstruction to rounding both dimensions}\label{sec:obstruction-five}
First consider demand packing, with duration and demand as the two coordinates. For rigid parallel tasks divide the processor requirement by the number of processors of a cluster. Use half-open time intervals. A rounded slot must dominate its job in both coordinates.
\begin{lemma}[Equality in a four-job bin]\label{lem:four-equality}
Suppose each slot has both coordinates strictly greater than $1/3$,
and its duration plus its demand is at least one. A feasible bin
containing at least four such slots contains exactly four. Each has
duration plus demand exactly one. Up to permutation the four slots
are two of each of the following types, for a single $s\in(1/3,1/2]$,
\[
              T(s)=(s,1-s),\qquad W(s)=(1-s,s).
\]
\end{lemma}
\begin{proof}
There cannot be three pairwise disjoint slots, since their durations
would sum to more than one. There cannot be three pairwise
intersecting slots either, since pairwise intersecting intervals
have a common point. Assign the slots to two tracks, each with
disjoint intervals, by processing them in start order and using an
available track. This works since there is no triple overlap. Each
track has at most two slots. Thus there are exactly four, say
$A,B$ in time order on one track and $C,D$ on the other.

Each slot intersects at least one on the opposite track, since
otherwise it would form a disjoint triple with that track.
There is an intersecting perfect matching across the tracks. Indeed
both vertices on the first track have neighbors and jointly see
both vertices on the second. Hence the sum of all four demands is
at most two. The sum of the durations is at most two as well.
Equality holds throughout, since each slot has coordinate sum
at least one. Both tracks have total duration one, and the two
matched demand sums equal one. The first slots on the two tracks
both start at zero and the last two both finish at one. Thus
$A,C$ intersect and so do $B,D$. They too have paired demands
summing to one. Writing $s$ for the shorter of the first two
durations gives the claimed types.
\end{proof}

\begin{theorem}[A sharp obstruction for rounded slots]\label{th:obstruction-five}
For demand bin packing and rigid parallel tasks there are
arbitrarily long monotone lists of displays on four roles with
the following properties.
\begin{enumerate}
\item Every unit-cost layout using separate coordinate maxima on
nonconstant blocks supplies at most three slots, even with arbitrary
repetitions, offsets and rescheduling. In the block model of
Lemma~\ref{lem:uniform} the cost of one copy per role is exactly
$4/3$. In particular no five layouts cover four copies of each
role, even if fractional mixtures are permitted.
\item For $n_0$ displays in the family, even if unrounded jobs are
permitted, a packing into at most $5n_0/4+o(n_0)$ bins requires at least
$n_0/4-o(n_0)$ bins that each contain the original four jobs of a single
display in exact slots. This requires at least $n_0/2-o(n_0)$ distinct
slot dimensions if all bins are represented by dominating slots.
\end{enumerate}
\end{theorem}
\begin{proof}
Choose distinct increasing parameters $s_j$ in $(0.44,0.46)$.
Display $j$ has two copies of $T(s_j)$ and two of $W(s_j)$.
On the first track put $T$ then $W$, on the second $W$ then $T$,
without gaps. The two outer sections have load one. The middle
section has load $2s_j<1$. These are two-job time routes and all
individual coordinates are monotone. For rigid tasks one may take
$s_j=0.45+j/(100(n_0+1))$ on $100(n_0+1)$ processors. Equivalently
clear a common denominator of any rational parameters. The jobs
can keep fixed processor sets by allocating the required number
of available processors at each start.

Use a monotone block tuple with two distinct records per block.
For any role the separate maxima add to $1+s_{\max}-s_{\min}>1$.
By Lemma~\ref{lem:four-equality} no bin of these rounded slots
contains four jobs. This holds regardless of how its slots are
selected and scheduled. Thus the four prices $1/3$ give a valid
dual constraint for every supply required to work on this tuple.
The parameters may be taken arbitrarily close, and a finite
refinement of an arbitrarily long list still leaves arbitrarily
many distinct parameters in some group.

Conversely every three-role subvector is available. If retaining
two $T$ and one $W$, take the $T$ blocks later in the list than
the $W$ block. Schedule the two $T$ slots consecutively. Their
combined duration is below one and the height of either plus that
of $W$ is at most one. For one $T$ and two $W$, take the $T$ block
earlier and schedule it before both $W$ slots, which can run
simultaneously. The time sum fits by the order of the blocks.
The choices use only offsets $0$ and $2$ and work also on ties,
with reversed choices for a decreasing list. The four triples,
each with weight $1/3$, attain the bound. Five layouts can supply
at most fifteen slots against sixteen required.

For the second assertion, every assigned slot has both coordinates
greater than $1/3$ and coordinate sum at least one. If $b$ bins
contain $b_4$ four-job bins, counting gives
$4n_0\le3b+b_4$. In every such four-job bin equality in the lemma
forces each dominating slot to equal its assigned job. The two
types have a common parameter and the parameters are distinct
across displays. The four jobs must therefore be precisely those
of a single display. This proves both asserted lower bounds.
\end{proof}

The obstruction concerns the replacement of exact jobs by dominating
slots. The original instances have optimum $n_0$. An algorithm may keep
whole displays intact or use a different assignment mechanism. The
example gives no lower bound of $4/3$ on approximation by general
algorithms.

\paragraph{Rectangles and rotations.}
The family also consists of exact geometric packings, as Figure~\ref{fig:pin} shows. Every geometric packing gives a demand schedule. The obstruction therefore applies to the geometric templates with these displayed orientations. Turning a rounded slot interchanges its two coordinates and preserves their sum. Even if turns are permitted after rounding, four slots from nonconstant blocks cannot fit. For the unrounded lower bound the common parameter of a job is the smaller of its two sides, which is invariant under rotation. The three-role layouts above can each be drawn as rectangles by using two horizontal shelves or two vertical stacks. Thus for these geometric lists the bound $4/3$ is sharp as well.
\paragraph{Exact bins and the number of rounded types.}
The complementary rectangles in Figure~\ref{fig:pin} are closely related to
the lower bound for rounding to constantly many types in Bansal and
Khan~\cite{bk}, Theorem~A.2 of the
\href{https://www.csa.iisc.ac.in/~arindamkhan/papers/BansalKhan_SODA14_2DBinPacking.pdf}{authors' version}.
We can determine precisely how many bins are needed on this family
when only some bins must use a common list of rounded types.

\begin{proposition}[A trade-off for the four-job family]\label{prop:slot-budgets}
Take $N$ displays as in Theorem~\ref{th:obstruction-five}, with rational
$0.44<s_1<\cdots<s_N<0.46$. Each display contains two copies of
$T(s_i)=(s_i,1-s_i)$ and two of $W(s_i)=(1-s_i,s_i)$.
Suppose at most $e$ bins are unrestricted. In all other bins each job
uses one dominating slot, the slots in each bin must form a feasible
packing and at most $K$ distinct ordered pairs of slot dimensions are
used in total. For rotations count the two orientations separately if
both occur. Let $0\le e\le N$ and $K\ge4$ be integers, and put
$u=\lfloor K/2\rfloor$ and $R=N-e-u$.

The minimum number of bins under these restrictions is $N$ if $R\le0$.
For $R>0$ the minimum is
\[
 \begin{cases}
  N+\lceil (R+2)/3\rceil &
   \text{for fixed orientations, demand packing and rigid tasks},\\
  N+\lceil (R+1)/3\rceil &
   \text{for geometric packing with rotations}.
 \end{cases}
\]
For rigid tasks take a common denominator of the parameters as the
number of processors.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:four-equality} and the proof of
Theorem~\ref{th:obstruction-five}, a bin holds at most four jobs.
Four jobs in one bin use exactly the two complementary types of one
display, with exact dimensions. This also holds with rotations since
the smaller side determines the display. Thus $\OPT=\LP=N$, since a
packing with $N$ bins exists and the total fractional weight has to be
at least $4N/4$. For $R\le0$ use these exact bins, with $2(N-e)$ types
outside the unrestricted bins.

Assume $R>0$ and designate exactly $e$ bins as unrestricted, adding
designations if necessary. Let $f$ of the other bins hold four jobs.
They use $2f$ distinct types. No job of a remaining display fits any
of these types since both coordinate sums equal one and the parameters
differ. Hence $f\le u$.

If $f=u$, at most one type remains. Three slots of that type cannot
fit, since one side exceeds $1/2$ and the other exceeds $1/3$. Thus
at least $e+u+2R=N+R$ bins are needed, which suffices for both lower
bounds. If $f<u$, put $r=N-e-f$. At least $4r$ jobs remain in bins
holding at most three. This gives
\[
       e+f+\lceil4r/3\rceil=N+\lceil r/3\rceil
\]
as a lower bound. Since $r\ge R+1$, this proves the rotation lower
bound. For fixed orientations it also suffices if $r\ge R+2$ or
$3\nmid r$. The only remaining case is $f=u-1$ and $3\mid r$.

\smallskip
\noindent\emph{The last case for fixed orientations.}
Equality in the counting bound would force every unrestricted bin to
hold four jobs. The remaining $r\ge3$ whole displays would have to fit
in $4r/3$ triples using at most $K-2f\le3$ types. Discard unused slots.

Call a slot narrow if its width is at most $1/2$ and low if its height
is at most $1/2$. These classes are disjoint, since every job has one
coordinate larger than $1/2$. Each triple needs a narrow slot, since
otherwise all three durations contain time $1/2$ in their interiors
and their demands sum to more than one. Each triple needs a low slot,
since otherwise all three durations have to be disjoint and their sum
exceeds one. Only $T$ jobs can use narrow slots and only $W$ jobs can
use low slots.

Let $a<b<c$ be respectively the smallest, an interior and the largest
remaining parameter. If all types are narrow or low, at least one of
these classes consists of just one type. If there is a unique narrow
type it must take all $T$ jobs, so its dimensions are at least
$(c,1-a)$. Every triple uses it, yet it cannot share a bin with $W(b)$
since the two widths and the two heights both sum to more than one.
Likewise a unique low type would dominate $(1-a,c)$ and could not
share a bin with $T(b)$.

Otherwise there is one narrow type, one low type and one type with both
coordinates greater than $1/2$. Each of the first two is used at least
$4r/3\ge4$ times. Since only two jobs of each kind have parameter $a$,
the narrow type has width greater than $a$ and the low type has height
greater than $a$. A slot of the third type holding $T(a)$ could not
share a bin with the low type, since the width sum exceeds one and the
height sum exceeds $(1-a)+a$. Similarly it could not hold $W(a)$ in
a bin with the narrow type. Thus the narrow type must take $T(a)$ and
the low type must take $W(a)$. These two types now exceed one in both
sums and cannot coexist, a contradiction.

\smallskip
\noindent\emph{Construction for fixed orientations.}
Use $e$ unrestricted displays and keep $u-2$ further displays exact.
For the remaining $r=R+2$ displays, list each parameter twice in
increasing order $p_1\le\cdots\le p_{2r}$. Both the $T$ list and the
$W$ list have this order. Set $c_0=\lceil4r/3\rceil$,
$x=\lfloor c_0/2\rfloor$ and $y=c_0-x$. In $x$ bins use one of the
first $x$ jobs of $W$ and up to two $T$ jobs with indices greater
than $y$. In $y$ bins use one of the first $y$ jobs of $T$ and up to
two $W$ jobs with indices greater than $x$. The counts suffice because
$x+2y\ge2x+y=\lfloor3c_0/2\rfloor\ge2r$.

Round each of the four groups to its coordinate maxima. The two $T$
slots in a bin of the first kind fit side by side since $2p_{2r}<1$,
and their shelf fits above $W$ since $p_x+1-p_{y+1}\le1$. In a bin of
the second kind place the two $W$ slots one above the other next to
$T$, using $p_y+1-p_{x+1}\le1$ because $y\le x+1$. These geometric
packings also give demand schedules.

\smallskip
\noindent\emph{Construction with rotations.}
In addition to the $e$ unrestricted displays, keep $u-1$ displays
exact. Sort the remaining $4r$ jobs by smaller side, where $r=R+1$.
Orient the first $\lceil4r/3\rceil$ as $W$ and the others as $T$.
Use one $W$ per bin and up to two $T$ jobs above it. Rounding each
group to its coordinate maxima preserves feasibility since the largest
parameter of a $W$ job is at most the smallest parameter of a $T$ job.
Both constructions use at most $2u$ types outside the unrestricted bins
and $N-r+\lceil4r/3\rceil$ bins altogether.
\end{proof}

For example, consider $N=100$ displays and a budget of $K=4$ types
for the restricted bins. To use at most $125$ bins, one needs exactly
$25$ unrestricted bins at minimum in the fixed-orientation model
and $24$ with rotations. In particular, increasing the number of types
to $o(N)$ while allowing only $o(N)$ unrestricted bins still cannot
give a fixed improvement over $4/3$ on this family.

\subsection{Four bins of an optimum schedule}\label{sec:four-opt}

We first group actual bins, allowing different contents in all four.
For this argument call a schedule \emph{strict} if it has an open
interval of idle time of positive length, or if its peak demand is
strictly below one. This distinction matters for rounding.

\begin{proposition}[Collecting jobs in a fifth bin]\label{prop:four-opt}
Consider a demand or rigid-task schedule in $N$ bins. Suppose that
each job satisfies
\[
                 w_i\le 1/4\qquad\text{or}\qquad h_i\le 1/8 .
\]
One can partition all but at most six of its bins into groups of
four. In each group one can move jobs into a single new bin so
that all four original bins become strict. The jobs staying in
their bins keep their starting times. In particular this applies
to $N=\OPT$.
\end{proposition}
\begin{proof}
Cut time at the distinct starts, ends and walls in each bin.
In the first case some open interval of this partition meets only
jobs of duration at most $1/4$. Remove every job active there.
The removed jobs had total demand at most one. They can all start
together in a quarter of the new bin. The old bin is idle throughout
the chosen interval.

In the second case each open interval meets a job of duration
greater than $1/4$ and hence of demand at most $1/8$. Take an
inclusion-minimal subfamily of these long jobs still covering the
open intervals. At any interior point of an open interval at most
two selected jobs are active. Indeed, among three, one with earliest
start and one with latest finish together cover the third. If a
single job has both extrema, it alone covers the others. Both
possibilities contradict minimality. Removing this subfamily
reduces the peak to at most $1-\min_i h_i$, with the minimum taken
over the selected jobs. The removed jobs can keep their times and
have peak at most $2/8$. Half-open time intervals ensure the same
bounds at endpoints.

Group bins of each case separately into fours. At most three bins
per case remain. In the first case assign one quarter to each
source bin, and in the second superimpose the four removed families.
For rigid tasks assign processors in start order as in
Section~\ref{equivalence}.
\end{proof}

The resulting count is at most $N+\lfloor N/4\rfloor$. The strictness
conclusion concerns the grouped source bins. The available slack
can be arbitrarily small. For example, the open interval used in
the first case may lie between two nearly coincident endpoints.
Thus the proposition by itself does not give a rounding algorithm
with a list length bounded in terms of $\eps$. We next repeat the
argument at the coarser scale of the merged classes.

\subsection{Mixed thin jobs in schedules}
\label{sect:mixed-thin}

A template may have many labels of two different shapes. For example,
some jobs may have almost unit duration and small demand, while
others have large demand and very short duration. The following
test permits both shapes, with different thresholds. It applies
to the actual roles of a demand or rigid-task template, including
its reservations.

\begin{lemma}[Two types of thin jobs]\label{lem:mixed-thin}
Let $q,r\ge4$ be integers. Assume that every role has duration at
most $1/q$ or demand at most $1/r$. Then
\[
  d\le\max\left\{\frac14,\frac{2}{r}+\frac{1}{q}\right\}.
\]
If $q=r=12$, four copies of each role cost at most five in the
local program. If $q=r=16$, five layouts suffice without
fractionally mixing the layouts.
\end{lemma}
\begin{proof}
A section between consecutive merged classes that contains only
jobs of duration at most $1/4$ gives the result directly. Delete
the section in four layouts and use the section column for four
copies of the deleted jobs in the fifth. We may thus assume that
each such section contains a job longer than $1/4$.

Call a job low if its demand is at most $1/r$. Choose an
inclusion-minimal family $D$ of low jobs meeting all the critical
cliques containing a low job. No point lies in the interior of
three chosen intervals. If it did, a leftmost starting and a
rightmost ending interval among the three would together cover
the interior of a redundant one. If the two extreme intervals
coincide they suffice alone. Thus $D$ partitions into two
time-disjoint chains, by assigning the jobs to the two chains
in start order. For each chain we can supply $r$ copies in
one bin. Use identical offsets on the copies of a job, and order
the blocks of increasing durations before those of decreasing
durations to bound the total duration by an intervening display.
The $r$ copies run in parallel. This proves $p(D)\le2/r$.

Consider a critical clique containing no low job. Every member
has duration at most $1/q$. By maximality it consists of all
jobs running at a common interior witness point. Its latest start
and earliest end must belong to one merged class, since otherwise
a section between classes would contain only these short jobs.
This class is interior, since no job ends in the left wall
class or starts in the right wall class.

For each such class, take the job with latest end among endpoints
ending there, and the job with earliest start among endpoints
starting there. These are distinct. Both belong to every such
clique in the class. Indeed each of the two jobs is longer than
the class diameter, so both contain every one of the indicated
witness points. One of the two jobs has demand at most $1/2$
and supplies $2q$ copies by the grid column. Choose this job
as a further deletion, at price at most $1/(2q)$.

There are at most two classes to treat. To see this, choose one
witness point per class, in increasing order, and include both
walls. Between successive points there is a section between
merged classes. The job of duration greater than $1/4$ at this
section cannot contain either bounding witness point in its
interior. Thus all the gaps are longer than $1/4$. The selected
deletions now meet all critical cliques at total price at most
$2/r+1/q$, as claimed.

At $q=r=12$, one can pool the removals from three groups of four
layouts. Twelve copies of each of the two chains use two bins,
and the at most two additional jobs use one bin in two rows of
twelve. At $q=r=16$, use four copies of each chain at total load
at most $1/2$. In the same fifth bin run the at most eight
remaining copies one after another at load at most $1/2$.
All the choices use the grouped orders, floor multipliers and
critical cliques. Hence the supplies apply to every tuple of
Lemma~\ref{lem:uniform}.
\end{proof}

\begin{corollary}
If every job has duration or demand at most $1/12$, the two scheduling models admit a deterministic asymptotic coefficient $1+\ln(5/4)$ against the configuration LP.
\end{corollary}
\begin{proof}
Choose $\eta\le1/144$ and refine the groups by the two threshold tests. Every reservation of Appendix~\ref{D:sec:template} also has a short side at most $1/12$. Apply Lemma~\ref{lem:mixed-thin} with $q=r=12$, scale the cover by $4/5$ and use Proposition~\ref{uniformbatch}.
\end{proof}
\section{Parameter choices and running time}\label{time}
\paragraph{One choice of tolerances.}
The following accounting makes explicit which constants affect the approximation ratio. It suffices to take \(0<\eps\le1\). Set \(\eta=\eps/400\). Write \(r\) for the number of rounded large-slot types and \(s\) for the number of recovery layouts. Choose the parameters in the following order for each size band.
\begin{center}\small
\begin{tabular}{@{}p{.225\linewidth}p{.685\linewidth}@{}}
\toprule
Choice & Condition and purpose\\\midrule
Coarse size \(\delta\) & Begin at \(1/2\). Fix bounds on the sizes of the palettes, subdivision steps and reservation meshes. These fix \(k,\lambda\).\\
Display precision & For jobs use~\eqref{eq:class-mesh}. For rectangles use \((2k+1)ka\le10^{-12}\lambda\) as in Section~\ref{G:sec:diagram}.\\
Block count \(B\) & Choose \(B>2k\) with \(2k\lfloor1/\lambda^2\rfloor/B\le\eta\) in Lemma~\ref{lem:uniform}.\\
Type count & Take $\kappa\le\min\{\eta,\alpha\eta^2/(16k^2)\}$ and choose $N$ as in Appendix~\ref{app:recover}.\\
Fine size \(\gamma\) & Use the overflow bound of Appendix~\ref{app:recover}. Start the next band at \(\gamma/2\). Stop after \(\lfloor2/\eta\rfloor+1\) bands.\\
\bottomrule
\end{tabular}
\end{center}

Choose $\gamma$ to satisfy Proposition~\ref{uniformbatch} and the template bounds. The discarded band costs at most $\eta z_0$ in area since an item occurs in at most two bands. The nonlarge assignments cost at most $42\eta z_0$ by Appendices A and B. End losses, deviations and overflow cost at most $\eta z_0$ each, up to additive constants. Repair costs at most four times this combined area plus three bins. Rounding layout counts and separating split labels add at most $\kappa z_0+O_\eps(1)$. Thus $[4(1+42+3)+1]\eta<\eps$ suffices.
\paragraph{Bit complexity.}
Write $|I|\ge 1$ for the binary encoding length of the instance. We measure the cost of arithmetic in bit operations. Constants hidden in $O_\eps(1)$ may depend on the accuracy and are independent of $I$.
For a size bound, let \(K\ge2\) be the largest of the following integers over the finite ladder for the chosen accuracy. Include the number of input labels needed to specify the palettes and a template together, the number of roles, the monotone list length, the tuple length \(2B\), and the number of scalar coordinates used for monotone extraction. Include the bounds for all finite refinements. There are at most \(f_0(K)(n+1)^K\) individual choices of palettes and displays after increasing the input-independent factor to count their discrete descriptions. The systems for the real coordinates of a fixed display have bounded size. All entries use input rationals, sums and differences of boundedly many of them, and constants fixed by the accuracy. The template programs therefore have bit size at most \(f_1(1/\eps)|I|^{O(K)}\). Rational linear programming has polynomial bit complexity~\cite{schrijver}. Basic solutions can be obtained by restricting successively to faces of the optimal face. Their encoding lengths are polynomial by determinant bounds.

The extraction uses tuples of length $N$, and the local tests have bounded size. The conditional probabilities in Proposition~\ref{uniformbatch} require only pairs of labels and at most $O(n+1)$ factors of polynomial bit length for the two choices of $\alpha$. This proves the running-time claim.
\begin{proof}[Proof of Theorems~\ref{mainG} and~\ref{mainD}]
Let $z_L$ and $z_R$ denote the active and remaining template masses, respectively. Theorem~\ref{central} supplies the hypothesis of Proposition~\ref{uniformbatch} with $\alpha=3/4$. Before losses the charge is at most
\[
 z_R+z_L+z_L\ln(4/3)\le (1+\ln(4/3))\LP(I).
\]
Here the first two terms pay for the reserved layouts and the last term pays for sampling. More precisely, the rational stopping test of Proposition~\ref{uniformbatch} gives $\nu\le\lceil z_L\ln(4/3)\rceil$ when $z_L>0$. Thus the ceiling costs at most one bin. When $z_L=0$ we take no draws. Adding the preceding error budget proves both bounds.
\end{proof}
\begin{proof}[Proof of Corollary~\ref{modes} and the orientation assertion]
In a fractional optimum a label may occur in different modes in different configurations. Use the displayed dimensions in the template construction. The size band depends only on the unordered pair of dimensions, so that all modes of one label undergo the same classification by size. The marginal equation for the label sums over its modes. In particular, for a large label of marginal one, its probability of being sampled in one active draw is $1/z_L$ regardless of how its mass is divided among modes. Keep the first sampled occurrence. For a missed label the integral assignment selects one edge, hence one admissible mode. A label sent to repair may use its original dimensions since its area is unchanged. For rigid tasks each permitted choice has an integral processor count, so Section~\ref{equivalence} constructs the processor sets.
\end{proof}
\section{Open questions}

In follow-up work, we use the dual prices of the rounded layouts to guide the choice of exact bins. We also modify the sampling rule to reduce the probability that several selected bins cover the same item. Together, these changes improve the asymptotic approximation ratio from $1+\ln(4/3)+\eps$ to $1.277377+\eps$ in all four models.

\begin{enumerate}
\item Can exact configurations and rounded layouts be combined to obtain an asymptotic ratio of $5/4$ for arbitrary demand schedules? Theorem~\ref{th:obstruction-five} rules out a particular supply of rounded slots. It leaves open how best to select the exact bins.
\item Can the geometric four-layout theorem be proved without enumerating the placements of the six triples? A proof via the order of the crossings could also help classify near-equality cases.
\end{enumerate}
\paragraph{Funding.}
Funded by the Deutsche Forschungsgemeinschaft (DFG, German Research Foundation) -- Project number 453769249, Fine-grained complexity and algorithms for scheduling and packing.

\paragraph{Use of AI.}
AI assistance was used to develop proof strategies, examine configurations, formulate and test numerical inequalities, write verification programs and edit the exposition. The reductions and the programs for the finite calculations appear in this paper. Appendix~\ref{app:source} gives the complete source for these computations.

\appendix

\section{Sparse templates for a demand packing}\label{D:sec:template}
Let \(z_0\) be the optimum fractional covering by feasible demand bins. A configuration is a subset of the input labels, each included at most once. We only use \(z_0\) in existence arguments. It satisfies \(A_{\rm in}\le z_0\le\OPT\) for the total input area \(A_{\rm in}\).

\paragraph{Area repair.}
An arbitrary set of total area \(A_0\) fits in \(4A_0+3\) bins. Pack rectangles taller than \(1/2\) by Next Fit side by side. Their total width is less than twice their area, and consecutive bins have combined width greater than one. Apply the transpose to the remaining wide items. Pack the rest by Next Fit Decreasing Height (NFDH) in shelves. In a closed bin, if \(h_1,\ldots,h_s\) are the shelf heights and \(h_{s+1}\) starts the next bin, their sum exceeds one. Each shelf uses width greater than \(1/2\) with minimum height at least the following shelf height. Thus the closed bin uses area greater than \((1-h_1)/2\ge1/4\).

A rectangular packing is feasible under the load constraints, so this gives the same bound for jobs.

Fix a small rational \(\eta>0\). Select \(0<\gamma<\delta<1\) from a finite sequence of more than \(2/\eta\) disjoint intervals \((\gamma,\delta)\), each finer endpoint chosen sufficiently small after its coarser endpoint. Some interval contains a dimension of jobs of total area at most \(\eta z_0\), since a job contributes to at most two intervals. Choose one minimizing the lost area, and send those jobs to area repair. A retained job is large if both dimensions are at least \(\delta\), tiny if both are at most \(\gamma\), long if only its duration is at least \(\delta\), and short if only its demand is at least \(\delta\).

\begin{lemma}[Sparse demand templates]\label{D:lem:sparse}
One can compute a fractional list of feasible demand templates of total mass \(z\le z_0\), with at most \(z_0/\delta^2+O_\eta(1)\) positive entries. Every large label has marginal one and occurs at most once per template. The other retained jobs have fractional assignments to fixed reservation types or to repair, at repair area \(O(\eta)z_0\). The number of roles per template is bounded by a constant \(k=k(\delta,\eta)\), their dimensions are at least \(\lambda=\lambda(\delta,\eta)>0\), and the area of each reservation is at most \(\eta\). None of these constants depends on \(\gamma\). The running time is polynomial in the binary input length for fixed \(\eta\).
\end{lemma}
\begin{proof}
First work with a fractional optimum. Split its weights to remove all excess coverage, preserving the original intervals of retained occurrences. Keep the large jobs fixed. Temporarily allow long jobs to be split in demand, short jobs to be split in time and tiny jobs to be represented by area alone.

Sort the long occurrences by nonincreasing duration, measuring an occurrence of height \(h\) and fractional weight \(x\) by volume \(xh\). Split this list into consecutive blocks of volume \(\eta z_0\), except possibly the last. The total volume is at most \(z_0/\delta\). Send the first block to repair, round each other block's durations up to its maximum and inject its stream into the preceding block's positions. Each received stream of volume \(v\) at an occurrence of weight \(x\) has physical height \(v/x\). Use the same construction for the short jobs, ordering by demand and measuring weighted duration. There are boundedly many rounded values of the large dimensions, all selected from the input. Together the two charges to repair are at most \(2\eta z_0\) in area.

\paragraph{Bounding the time coordinates of long jobs.}
It remains to bound the number of reservations per bin in the presence of the fixed large jobs. In one bin a long piece has level \(j\) if \(j\) is the maximum length of a chain of disjoint long intervals ending at that piece, using the current intervals before the following modifications. There are at most \(J=\lceil1/\delta\rceil\) levels. Two intervals at one level overlap in their interiors. Let \(T_0\) consist of zero, one and all endpoints of the large jobs. Inductively choose a step \(s_j<\delta\) so small that \(|T_{j-1}|s_j\le\eta/J\), using reciprocal integers bounded in terms of the previous cardinality bound. Write \(\mathcal W\) for the rounded list of long durations and form
\[
 S_j=T_{j-1}\cup\{q s_j:q\in\mathbb Z,\ 0\le q s_j\le1\},\qquad
 T_j=(S_j+(\mathcal W\cup\{0\}))\cap[0,1].
\]
The following operation at level \(j\) places both endpoints of its long pieces in \(T_j\) without disturbing earlier ones.

Cut time at \(T_{j-1}\) and at the current ends of \emph{all} long pieces, including those not yet processed. Split the short pieces at every cut. In a cut interval \([b,c)\) beginning at \(b\in T_{j-1}\), remove the short load from \([b,\min(b+s_j,c))\) and shift the remaining short load to the left by \(s_j\). Leave all other cut intervals unchanged. The charge is at most \(|T_{j-1}|s_j\) area. Whenever a positive short load is shifted to time \(t\), it comes from \(t+s_j\) in the same cut interval. No large or long job active at \(t\) can have ended by \(t+s_j\). Thus the shift is feasible at the current large and long intervals.

For each level-\(j\) piece of start \(\ell\), put \(b=\max(T_{j-1}\cap[0,\ell])\) and move it left, preserving duration, to \(\max(b,\lfloor\ell/s_j\rfloor s_j)\). If \(b<\ell\), there is no end of a large or long piece in \((b,\ell]\). For large jobs and earlier levels this follows from the grid. A still unprocessed piece ending there would have preceded this one in the original chain order, so its level would be lower. In particular every time newly occupied by this piece lies in the shifted cut interval beginning at \(b\).

We verify feasibility also for simultaneous moves. Fix a time \(t\) at which some pieces first become active through the moves. Each such piece started in \((t,t+s_j]\) and its old duration is at least \(\delta>s_j\). If positive short load remains there, compare with the old profile at \(t+s_j\) in that cut interval. All pieces now active there, including the newly started ones, were active at \(t+s_j\), except possibly previously shifted short pieces whose aggregate is exactly the transferred short load. If no short load remains, compare instead with the latest old start among the newly active pieces. No previous large or long piece active at \(t\) ended between these times by the absence of an intervening end just proved. This proves the claimed capacity inequality. The sum of the charges over all levels is at most \(\eta\) per unit mass.

\paragraph{Replacing the streams by boundedly many slots.}
Collect all long pieces with identical time intervals into one reservation of height equal to their total demand. In a cell between two successive final time coordinates, large and long load is constant. The short pieces present at an instant give a multiset of rounded heights with at most \(J\) members. Group equal multisets consecutively inside the cell, preserving their total durations. Each occurrence of a height in one such pattern gives a reservation of that height and of the duration of its subinterval. This change uses no extra capacity because the available load was constant there. Reserve the unused demand over each subinterval as a rectangular area slot for tiny jobs. The total area available for tiny jobs has not decreased, as we only shortened, reduced or discarded pieces.

Split long reservations into parts of height at most \(\eta\), short reservations into parts of duration at most \(\eta\), and area slots into rectangles of both dimensions at most \(\eta\). Round the small capacities of the first two kinds, and both dimensions of an area slot, down on a fixed mesh of reciprocal integer step \(\xi_0\). Drop zero pieces. The number of pieces before this rounding was bounded in terms of \(\delta,\eta\). Choose \(\xi_0\) so small that the total loss of short and long load units plus tiny area is at most \(\eta\) in every template. These losses can all be sent to area repair since a unit of either stream represents at most one unit of area. This gives the asserted bounds \(k,\lambda\), taking \(\lambda=\min\{\xi_0,\delta\}\).

\paragraph{Computing the list.}
Enumerate the two bounded sets of rounded long durations and short demands. For a fixed choice enumerate all templates with at most \(k\) roles, choosing large labels without repetition and reservations from the bounded sets just described. Enumerate the weak endpoint orders, requiring a feasible display for each retained template. The time equalities and inequalities are linear. For strict inequalities maximize a common positive margin bounded above by one. The load constraints can be checked directly from the order.

Minimize the total nonnegative template mass by linear programming. Use equality of all large-label marginals to one and an assignment equation for each other retained job. Such a job can go fractionally to repair or to eligible reservation types. A long job consumes its true demand in a type of sufficient duration, a short job its true duration in a type of sufficient demand, and a tiny job its area in an area slot. Limit the total assigned load in each type by the type's capacity in the weighted templates. If \(A_{\rm in}<1\), area repair already suffices. Otherwise allow nonlarge repair area \(35\eta A_{\rm in}\). This covers the at most \(4\eta z_0\) above since \(z_0\le4A_{\rm in}+3\le7A_{\rm in}\), and is \(O(\eta)z_0\). Take the cheapest solution over the enumerated choices. Its mass is at most \(z_0\). With the nonlarge assignments fixed, take a basic solution of minimum template mass still giving those capacities. There is one row per large job and a bounded number of other rows, proving the support bound. The enumeration is polynomial at fixed precision, with polynomial bit lengths throughout.
\end{proof}

\section{Sparse templates for geometric packing}\label{G:sec:template}
We give the algorithmic details because the number of items in a physical bin is unbounded, and because an existence proof using a small fraction of input-dependent slot types would not by itself give an algorithm. Let \(\eta>0\) be a small rational number. The constants for the rest of the proof may depend on it. Write \(z_0=\LP\). We use only a fractional optimum for the existence arguments. It may have arbitrary denominators. An integral optimum would give the same analysis with \(\OPT\) in place of \(z_0\).
The area repair procedure in Appendix~\ref{D:sec:template} packs rectangles first and thus applies here unchanged.

\paragraph{Size separation.}
For a pair of constants \(0<\gamma<\delta<1\), remove items with either side in \((\gamma,\delta)\). Use more than \(2/\eta\) disjoint intervals of this kind, choosing each fine endpoint after its coarse endpoint and then the next coarse endpoint smaller still. Some interval costs at most \(\eta z_0\) in area since a label contributes to at most two intervals. Select one minimizing that area. Call the remaining items large if both sides are at least \(\delta\), tiny if both are at most \(\gamma\), and skewed otherwise. A horizontal skewed item has long width and short height. The vertical definition is transposed. Sizes are classified before grouping. Rotate occurrences only if permitted.

\begin{lemma}[Sparse geometric templates]\label{G:lem:sparse}
For fixed accuracy one can compute a rationally weighted list of displayed templates of total mass \(z\le z_0\), with at most \(O_\eta(z_0+1)\) positive entries. Large labels have unit marginal coverage, each present at most once per template. All other retained labels have fractional assignments to fixed reservation types and area repair, with repair area \(O(\eta)z_0\). Each template consists of at most \(k=k(\eta,\delta)\) roles of both sides at least \(\lambda=\lambda(\eta,\delta)>0\). Each reservation has area at most \(\alpha=\eta\). Neither bound depends on \(\gamma\), which can be chosen arbitrarily small afterwards.
\end{lemma}
\begin{proof}
We first prove existence. Delete excess occurrences from a fractional configuration optimum by splitting weights, obtaining unit marginals and preserving the displays of all retained occurrences. The positions of the large rectangles will stay fixed. Allow skewed items to be sliced parallel to the long side and temporarily pool tiny items by area. The following discretization uses the approach of Khan and Sharma~\cite[Theorem 19 in the conference version]{ks} with the large rectangles as fixed obstacles.

Sort horizontal skewed occurrences by nonincreasing width, treating an occurrence of weight \(x\) and height \(h\) as a stream of volume \(xh\). Split this stream into blocks of volume \(\eta z_0\), except possibly the last. Its volume is at most \(z_0/\delta\). Send the first block to repair, round the long sides of each later block to its maximum and inject its stream into the preceding block's positions. Divide the weighted volume received at an occurrence by the weight of its display to obtain its physical height there. Use the transpose for vertical items. This yields a bounded number of long-side types taken from the input, at area cost at most \(2\eta z_0\). The tiny area formerly available in each display is preserved.

We explain the bounded description despite the many possible slices. In one bin let \(T_0\) consist of zero, one and the vertical sides of the large obstacles. Give each horizontal slice its level, the largest number of horizontally disjoint slices on a left-to-right chain ending there, counting itself. Equivalently a predecessor ends no later than its successor starts, independently of ordinate. There are at most \(J=\lceil1/\delta\rceil\) levels. Slices at one level overlap in open horizontal projection, hence their vertical interiors are disjoint.

Process the levels in increasing order. For level \(j\) choose a rational step \(s_j<\delta\) so small that \(|T_{j-1}|s_j\le\eta/J\), with reciprocal bounded in terms of the preceding size bound and the parameters. Put
\[
 S_j=T_{j-1}\cup\{m s_j: m\in\mathbb Z,\ 0\le m s_j\le1\},\quad
 T_j=(S_j+(\{0\}\cup\mathcal W))\cap[0,1],
\]
where \(\mathcal W\) is the rounded width list and the set sum takes all pairwise sums. Temporarily keep all horizontal slices and large obstacles fixed. Cut the abscissa interval at \(T_{j-1}\) and all right edges of fixed rectangles. Split the mobile vertical slices at these cuts. Within any interval \([b,c]\) beginning at \(b\in T_{j-1}\), discard mobile portions in \([b,\min(b+s_j,c)]\), then shift the others left by \(s_j\). Leave the other intervals alone. This is feasible because the mobile slices stay in their intervals and cross no right edge of a fixed rectangle. The lost area is at most \(|T_{j-1}|s_j\).

For a horizontal slice at this level starting at \(l\), let \(b=\max(T_{j-1}\cap[0,l])\). There is no fixed right edge in \((b,l]\). Earlier levels have their right edges in \(T_{j-1}\), and a later slice ending there would have been a predecessor. The strip from \(\max(b,l-s_j)\) to \(l\) on this slice's vertical range is now clear. Any mobile portion shifted there would have originated between \(l\) and \(l+s_j\), inside the original slice. Thus move the slice left to the greater of \(b\) and the largest step multiple at most \(l\). These moves are compatible within a level. Both edges now belong to \(T_j\).

Transpose the procedure to discretize the ordinates of vertical slices, using the horizontal ones as mobile pieces. The latter retain their abscissae. The two passes cost at most \(2\eta\) area per unit mass. Cut the horizontal slices at the final ordinate grid and vertical ones at the final abscissa grid. In any open elementary cell a horizontal slice spans the cell width, a vertical one its height. They cannot both occur, and an obstacle intersecting the cell occupies it. Within each grid row collect identical horizontal patterns consecutively, obtaining rectangular stack slots. A pattern is the list of disjoint rounded intervals at an ordinate, with their types. Do the transpose for vertical patterns in each grid column. These rearrangements use disjoint cell families. The number of slots is bounded by the grid sizes and type counts alone.

Reserve tiny area in the complement by subdividing at all role edges. Use the resulting free cells as area slots. To make every nonlarge role small in area, split each stack or row along its short-load direction into parts of thickness at most \(\alpha\), and subdivide free cells to sides at most \(\alpha\). Round thicknesses and free-cell side lengths down on a fixed mesh of reciprocal integer step \(\xi\), dropping zero parts. Choose \(\xi\) after bounding the number of parts. Require the total discarded skewed thickness plus lost free-cell area to be at most \(\eta\) per template. This is possible since every lost thickness is at most \(\xi\) and a cell loses at most \(2\xi\) area. For skewed slots a loss of thickness costs at most that thickness in true area. The long widths or heights remain input lengths. This gives the asserted \(k\) and \(\lambda\), since a positive rounded side is at least \(\xi\). All losses concern fractions of original demands and can be assigned to area repair.

\paragraph{Computing the list.}
Enumerate the two bounded long-side palettes and every template of at most \(k\) large labels and fixed roles on those palettes and meshes. Test all orientations and choices of separating orders by the predecessor sums of Section~\ref{G:sec:diagram}. A skewed slot is typed by its orientation, long length and thickness, and its capacity is the thickness. A tiny slot is typed by its dimensions and its capacity is area. The number of types is bounded. Solve a linear program with nonnegative template weights, equality of all large-label marginals to one, and one assignment equation for each nonlarge label. It can split among eligible types, consuming true short side or area times the assigned fraction, or use repair. Each type's assigned load is at most its total template capacity. Minimize total template mass.

For clarity, the following choice of allowance uses only input area \(A_{\rm in}\) and suffices for the implementation. We have \(z_0\le4A_{\rm in}+3\) by area repair. If \(A_{\rm in}<1\), the whole input already costs fewer than seven bins and we may return it directly. Otherwise allow \(42\eta A_{\rm in}\) total nonlarge repair area in the LP. This covers the at most \(6\eta z_0\) above and costs \(O(\eta)z_0\). Take the cheapest solution over palettes. It has \(z\le z_0\). Holding its nonlarge assignments fixed, take a basic minimum-mass template solution preserving their required loads. With one row per large label and a bounded number of other rows, its support is at most \(z_0/\delta^2+O_\eta(1)\). Each template containing a large label has weight at most one. A template without large items already has fixed roles and may have larger weight. This construction uses only polynomially many rational operations and polynomial bit lengths for each fixed accuracy.
\end{proof}

\section{Recovering an integral packing}\label{app:recover}
\paragraph{Constructing a short list of layouts.}

For each active template take one record of weight $x_C\le1$ with assignment $\alpha$ per role. Use the same group description for all records with identical structural tests, ignoring large label identities. The support bound in the preceding appendices gives $C_0(z_0+1)$ records independently of $N$. Within each group, repeatedly remove a monotone subsequence of length $N$ until none remains.
Here are explicit finite bounds for this extraction. In a sequence of more than \((s-1)^3\) numbers either some value occurs \(s\) times, or there are more than \((s-1)^2\) distinct values. In the latter case take one representative per value in sequence order. The pairs of lengths of the longest increasing and decreasing subsequences ending at each representative are distinct, so at least one length is at least \(s\). Iterate \(s\mapsto(s-1)^3+1\) from \(N\) once per scalar to bound the number of records needed. After extraction stops only a bounded remainder is left per group. Its assignments go to repair at bounded cost, since a record weighs at most \(4/3\) and its total supply per unit weight is at most \(m_*\).

Form the equal-mass blocks of each extracted list, read their endpoint tuple and use the witnesses in Lemma~\ref{lem:uniform}. Write \(s\) for the number of layouts and \(r\) for the number of large-slot types constructed. The list needs at most \(B|\mathcal B|\) layouts, each with at most \(m_*\) slots. Hence \(Q=(m_*+1)B|\mathcal B|\), maximized over groups, bounds the contribution to \(r+s\) independently of \(N\). Keep the original reservation capacities even in larger slots. The fraction of a record assigned to a role may be distributed independently of the other roles. At each record trim its supplied mass to its actual assignment if necessary. Any shortfall is at most the omitted mass there, because before the omissions the column covered this assignment. We obtain
\[
         r+s\le \kappa z_0+O_{\eta,\kappa}(1)
\]
since there are at most \(C_0(z_0+1)/N\) lists. Take \(N\ge Q C_0/\kappa\). The new fractional layout weight is at most $z_L$. The loss of fixed capacity, in units of area, and of large assignments, in units of count, is at most \(O(\eta)z_0+O_{\eta,\kappa}(1)\) altogether. Record missing large assignments as fractions in a repair row. For a fixed role the lost short side or area is bounded by the lost slot count. No count for an unknown optimum layout is being rounded.

\paragraph{Restoring whole items.}
With all capacities now fixed, minimize repair area again using fractional assignments to eligible large-slot and reservation types or repair, only for the items still to be placed. The preceding argument gives a feasible fractional solution at the charged cost. In a basic optimum at most \(r+O_\eta(1)\) labels split. Indeed there is one equality per label and only that many further capacity constraints. Give split labels separate bins. Each remaining large label assigned to a slot type uses one distinct slot of that type. Thus the fractional use of several slots by one label in the witness never duplicates an item in the packing.

For a demand schedule, fill long reservations greedily by total demand, starting each job at its reservation start. In a short reservation pack the assigned jobs in sequence by duration. Each replacement uses a demand profile bounded by that of its reservation. For rigid tasks, assign processor sets as in Section~\ref{equivalence}.

In geometric packing, place each skewed stream greedily into its assigned shelves, respecting the chosen orientations.

Close a reservation when the next item fails to fit, wasting less than \(\gamma\) short-side capacity. Pack tiny items in the assigned cells by NFDH. A closed cell of width \(w\) and height \(h'\) wastes area at most \(\gamma(w+h')\). If a side is below \(\gamma\) this is immediate. Otherwise each closed shelf uses width greater than \(w-\gamma\), and the sum of the succeeding shelf heights including that of the first rejected item exceeds \(h'-\gamma\). The used area is at least \((w-\gamma)(h'-\gamma)\). Move any overflows to area repair.

The bins before overflow repair number at most $(1+1/\alpha+\kappa)z_0+O_\eps(1)$, including the reservation-only bins. Each contains at most $\max(k,m_*)$ slots, and each overflow costs at most $2\gamma$ per slot in area. The choice of $\gamma$ in Proposition~\ref{uniformbatch} therefore suffices.
\section{Two extreme jobs and the gap between them}\label{extremejobs}
Recall the convention of Section~\ref{D:sec:pivot}. A pair \(i\prec j\) consists of intervals in time order with \(e_i\le s_j\). Write \(L\) for the jobs whose starts belong to the merged class of zero, and \(R\) for those whose ends belong to the merged class of one. In a cycle every time arc lies on a surviving route, and the time runs must have both directions. The first aim is to use these two facts when there is no open gap between the extreme jobs.
If \(L\) or \(R\) is empty, the whole list rounds by the absence of routes. Otherwise proceed as follows. Select \(A\in L\) with largest actual end \(a\), and \(B\in R\) with smallest actual start \(b\). One may take either of these in \(L\cap R\) when tied. A role in this intersection cannot be used on a route with two jobs and will never need to be removed twice.

\begin{lemma}[Extremal jobs]\label{D:lem:extreme}
Suppose \(L\cap R=\varnothing\) and \(a\ge b\). There are four disjoint deletions after each of which all surviving roles round at unit cost up to the block losses.
\end{lemma}
\begin{proof}
For each row delete the wall set together with every job outside both walls satisfying all three conditions. Arrows denote strict trends along the list. Constants have neither trend.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
 & Wall deletion & Supplement outside both walls & Impossible run endpoint\\
\midrule
1 & $A$ & $h_i\downarrow,\ e_i\uparrow,\ e_i>a$ & forward source\\
2 & $B$ & $h_i\uparrow,\ s_i\uparrow,\ s_i<b$ & forward terminal\\
3 & $L\setminus\{A\}$ & $h_i\uparrow,\ e_i\downarrow,\ s_i\ge a$ & backward terminal\\
4 & $R\setminus\{B\}$ & $h_i\downarrow,\ s_i\downarrow,\ e_i\le b$ & backward source\\
\bottomrule
\end{tabular}
\end{center}
Rows 2 and 3 cannot share a supplementary job since $s_i<b\le a\le s_i$ is impossible. Rows 1 and 4 would require $e_i>a\ge b\ge e_i$. Opposite height trends are disjoint. This checks even $a=b$. This also handles equality at the two thresholds.

After deleting \(A\), any clique that can support a load arc must have every member ending after \(a\). Indeed, a clique having a member ending no later than \(a\) has all starts before \(a\). Every end is later than \(s_A\) since \(A\) meets the left wall after compression and each duration is at least \(\lambda\). Thus the original clique extends by \(A\). Its sum of group maxima is at most \(1-\lambda+k\xi<1\). Consequently after \(D_1\) every possible forward run in a cycle would need a deleted source by Lemma~\ref{D:lem:direction}. A role of \(R\) cannot be such a source because it has no successor on a route. For \(D_2\) transpose the argument in time. Deleting \(B\) forces all members of a clique supporting a load arc to start before \(b\), so every possible forward terminal has been deleted.

After \(D_3\) all surviving routes start at \(A\). Every other job on a surviving route starts at or after \(a\). In particular none overlaps \(A\), so \(A\) cannot be a cycle job. Indeed any load neighbor in a cycle must also lie on a surviving route. A backward run in a cycle now needs a terminal in the supplementary part of \(D_3\), since a job in \(R\) has no successor on its route. This is impossible. After \(D_4\) all surviving routes end at \(B\). Every other job on those routes ends at or before \(b\), and \(B\) cannot be a cycle job. A backward source would lie in \(D_4\).
\end{proof}

When \(L\cap R\ne\varnothing\), delete one job \(U\) of this intersection. Every clique in the remaining display extends by \(U\), since all starts are below its end and all ends are above its start. Thus all load arcs disappear. For the other three deletions use \(L\setminus R\) and split the nonleft jobs by their start trends, assigning constants arbitrarily. The former kills all time routes. The two latter leave time arcs of at most one chronological direction. This proves the same conclusion.

\begin{lemma}[Two intervals spanning the middle]\label{D:lem:gap}
Suppose \(L\cap R=\varnothing\), \(a<b\). Define
\[
  H=\{i:s_i\le a,\ e_i\ge b\},\qquad T=\{i:s_i=a,\ e_i=b\}.
\]
There are four disjoint deletions admitting unit-cost block rounding whenever \(|H\setminus T|\ge3\), or whenever two jobs in \(H\) both strictly span the gap.
\end{lemma}
\begin{proof}
The application in this paper needs only the case of two strict spans.

Introduce two orientations. In orientation \(+\) let \(E_+\) be the negative jobs with end increasing and \(S_+\) the positive jobs with start increasing. In orientation \(-\) let \(E_-\) be the positive jobs with end decreasing and \(S_-\) the negative jobs with start decreasing. Every cycle uses a job in each of these four sets by Lemma~\ref{D:lem:direction}. A job in \(E_\pm\) witnesses its respective time run at the earlier end of the run in chronological order, so it cannot be in \(R\). Similarly a witnessing job in \(S_\pm\) cannot be in \(L\).

For a choice \(\sigma\in\{+,-\}\) let \(\bar\sigma\) be the opposite choice. Call \(i\in H\) eligible if neither \(s_i=a, i\in E_{\bar\sigma}\) nor \(e_i=b,i\in S_{\bar\sigma}\) holds. Every member of \(H\setminus T\) is eligible for at least one choice since it has at most one tied endpoint and the two sets for that endpoint are disjoint. Choose an orientation for which two distinct eligible jobs exist.

Two strict spans are eligible for either sign. Select two eligible jobs and name them \(M,N\) so that if \(N\in E_\sigma\), then \(e_N\le e_M\), and if \(M\in S_\sigma\), then \(s_M\ge s_N\). Indeed \(E_\sigma\) and \(S_\sigma\) concern opposite demand trends. Give an \(E_\sigma\) job preference for \(M\), breaking ties by latest end, and an \(S_\sigma\) job preference for \(N\), breaking ties by earliest start. The four deletions are
\begin{align*}
 D_1&=\{A,M\}\cup\{i\in E_\sigma\setminus R:e_i>e_M\},\\
 D_2&=\{B,N\}\cup\{i\in S_\sigma\setminus L:s_i<s_N\},\\
 D_3&=(L\setminus\{A\})\cup\{i\in E_{\bar\sigma}\setminus R:s_i\ge a\},\\
 D_4&=(R\setminus\{B\})\cup\{i\in S_{\bar\sigma}\setminus L:e_i\le b\}.
\end{align*}
The supplementary parts avoid the wall sets. They avoid \(M,N\) by eligibility and the naming rule. The sets \(E_\sigma,S_\sigma\) are disjoint by height trend, and likewise for the opposite orientation. A job in both the first and fourth supplements would have \(e_i>e_M\ge b\) and \(e_i\le b\), and the second and third supplements are disjoint for the symmetric reason. All other pairs are disjoint by the definitions.

After deleting \(A,M\), a retained clique with a member ending no later than \(e_M\) extends in the original display by at least one of these two deleted jobs. If every end exceeds \(a\), all the starts are below \(e_M\) and \(s_M\le a\), so use \(M\). Otherwise use \(A\). Thus every job on any surviving load arc ends strictly after \(e_M\). In a cycle there must be a time run with direction \(\sigma\). Its earlier job in time belongs to the first supplement, a contradiction. Deleting \(B,N\) gives the reverse localization, so the later job in the run lies in the second supplement. For \(D_3\) and \(D_4\), use the common first job and common last job arguments of Lemma~\ref{D:lem:extreme}, respectively, now excluding a run with direction \(\bar\sigma\).
\end{proof}

\begin{lemma}[A narrow gap between the walls]\label{D:lem:micro}
Suppose \(L\cap R=\varnothing\), \(a<b\), and no job has \(a\le s_i<e_i\le b\). We can choose either four disjoint deletions or eight deletions with each job deleted at most twice. All admit unit-cost block rounding up to the end losses.
\end{lemma}
\begin{proof}
Two jobs strictly spanning the gap, that is, satisfying \(s_i<a<b<e_i\), are both eligible in Lemma~\ref{D:lem:gap}, so its proof applies. Suppose there is at most one such job.

Among jobs starting in \([a,b)\) name one with earliest start \(V\), if any. It is not in \(L\) or \(R\) and ends strictly after \(b\). Among jobs ending in \((a,b]\) name one with latest end \(U\), if any. It is also interior and starts strictly before \(a\). Deleting \(A,V\) prevents a clique supporting a load arc from having any job ending at or before \(c=e_V\). Indeed if all its starts are below \(a\), the clique extends by \(A\). Otherwise its largest start is at least \(s_V\) and every end strictly exceeds this largest start, so the clique extends by \(V\). If \(V\) does not exist take \(c=b\). In this case only the first alternative can occur for a clique with a job ending at or before \(c\). In reverse time deleting \(B,U\) prevents such a clique from having any job starting at or after \(d=s_U\), using \(d=a\) for absent \(U\).

Use independent orientations \(\sigma,\tau\in\{+,-\}\). Omitting absent jobs take
\begin{align*}
 D_1&=\{A,V\}\cup\{i\in E_\sigma\setminus R:e_i>c\},&
 D_2&=\{B,U\}\cup\{i\in S_\tau\setminus L:s_i<d\},\\
 D_3&=(L\setminus\{A\})\cup\{i\in E_{\bar\sigma}\setminus R:s_i\ge a\},&
 D_4&=(R\setminus\{B\})\cup\{i\in S_{\bar\tau}\setminus L:e_i\le b\}.
\end{align*}
Each deletion separately is valid by the localization just proved and the common first and last job argument of Lemma~\ref{D:lem:extreme}. By the hypothesis no supplementary job is common to \(D_3,D_4\). By \(c\ge b\), \(d\le a\) the only possible further common supplementary job is the unique strict span \(F\), if present, in \(D_1,D_2\). Choose \(\sigma,\tau\) to avoid \(V\in E_{\bar\sigma}\) and \(U\in S_{\bar\tau}\). If we can make these choices without counting \(F\) twice we are done.

Otherwise \(U,V,F\) all exist and
\[
 V,F\in E_\sigma,\qquad U,F\in S_\tau,\qquad
 s_F<s_U,\qquad e_F>e_V.
\]
Indeed if an orientation remained free we could choose it to omit \(F\) from its supplementary set. In particular all three jobs have the same demand trend. We use two systems of four deletions.

In the first, keep the chosen orientations, replace \(V\) in \(D_1\) and \(U\) in \(D_2\) by \(F\), and replace \(c,d\) by \(e_F,s_F\). The localization holds by the overlap of \(F\) with both \(A\) and \(B\). Only \(F\) is counted twice. Neither \(V\) nor \(U\) is counted, by the strict inequalities and their demand trend. In the second, return to the displayed system, keeping \(V,U,c,d\) as originally defined but reversing both orientations. Then \(F\) is absent and only \(V,U\) may be counted twice. Every job is therefore absent in at most two of the eight complementary layouts.
\end{proof}

In particular the preceding lemmas cover every two-job time route. In fact if \(i,j\) form such a route then \(a\ge e_i,\ b\le s_j\) and \(s_j-e_i\le(2k+1)\theta<\lambda\), so no positive job fits inside the gap.

\section{The middle of the time axis}\label{app:middle}
Let \(L,R\) denote the jobs starting and ending in the respective wall classes. By the tests in Appendix~\ref{extremejobs} assume that \(L,R\) are disjoint, \(A\in L\) ends latest at \(a\), \(B\in R\) starts earliest at \(b\), and \([a]<[b]\). The time-route flow of value \(d\) with capacities \(p_i\) is available because every vertex cut has price at least \(d\). Indeed deleting it removes all time comparisons. Write \([s]\) for the merged class of \(s\). Use the sets
\begin{align*}
 M&=\{i\text{ on a route}:[s_i]\le[a],\ [e_i]\ge[b]\},\\
 W_a&=\{i\notin L\cup R:a<e_i,\ [e_i]=[a]\},\\
 W_b&=\{i\notin L\cup R:s_i<b,\ [s_i]=[b]\}.
\end{align*}
The two endpoint sets \(W_a,W_b\) are disjoint. They do not meet \(M\).

\paragraph{Restricting the two interior layouts.}
We repeatedly use \(L,R\) as two deletions. The following reduction permits us to prescribe two subsets \(U,V\subseteq M\) retained in the third and fourth layouts. All surviving routes there must pass through a member of the corresponding subset. Take a cut between consecutive classes from \([a]\) to \([b]\). Let \(J\) be the jobs on routes crossing that cut, one per route. Delete \(J\setminus U\) in the third layout. In the fourth delete \(M\setminus V\) and a set \(Q\) formed as follows. For each \(j\in J\setminus M\) with \([s_j]>[a]\) take all its immediate predecessors on routes. For every other \(j\in J\setminus M\) take all its immediate successors, using \([e_j]<[b]\). A chosen predecessor ends in a class strictly after \([a]\) and strictly before \([b]\), on the left of the cut. It is interior and belongs to none of \(J,W_a,W_b\). It ends too late to precede a member of \(M\) and starts too early to follow one. Reverse time for a chosen successor. Consequently \(Q\) misses every route through \(M\) and meets every route whose crossing job lies in \(J\setminus M\). This proves the claimed restriction in the fourth layout. In the third it follows directly from the deletion at the cut. The choices thus far are disjoint when \(U,V\) partition \(M\).

\begin{center}
\begin{tikzpicture}[x=1.03cm,y=.55cm,font=\small]
\fill[bluepale] (3.3,0) rectangle (4.1,5.75);
\fill[bluepale] (8,0) rectangle (8.8,5.75);
\fixpoint{3.65}{a}{5.8}\fixpoint{8.45}{b}{5.8}
\draw[navy,->] (.7,0)--(12,0) node[right] {$t$};
\barjob{1}{3.65}{5.15}{A}{navy}\barjob{8.45}{11.7}{5.15}{B}{navy}
\barjob{2.1}{3.91}{4.15}{u}{brick}\barjob{8.16}{10.2}{4.15}{v}{brick}
\barjob{2.72}{8.2}{3.15}{x}{teal}\barjob{3.86}{9.5}{2.15}{y}{teal}
\barjob{3.74}{8.32}{1.15}{z}{teal}
\draw[thick,dashed,navy] (6.3,0)--(6.3,5.85) node[above] {cut};
\end{tikzpicture}
\parbox{.94\linewidth}{\small\textbf{The interior split.} The shaded intervals denote the merged classes \([a]\) and \([b]\), enlarged for clarity. Jobs at different levels illustrate possible positions. The cut meets each job of \(M\), and neither \(u\in W_a\) nor \(v\in W_b\).}
\end{center}

\begin{center}\small
\begin{tabular}{@{}llp{.47\linewidth}@{}}
\toprule
Layout & Base deletion & Why this base is used\\\midrule
1 and 2 & \(L\) and \(R\), respectively & Each destroys all time routes.\\
3 & \(J\setminus U\) & A surviving route meets the cut in \(U\).\\
4 & \((M\setminus V)\cup Q\) & A surviving route meets the cut in \(V\), since a route through \(J\setminus M\) loses a neighbor.\\
\bottomrule
\end{tabular}
\end{center}
For \(U\cup V=M\), the two interior bases have empty intersection. For general \(U,V\subseteq M\), their intersection is exactly \(M\setminus(U\cup V)\), since \(Q\cap J=\varnothing\). This is the first place to count a deliberate repetition. A trend supplement is chosen outside the bases unless its second use is expressly charged.

In either interior layout write prefix and suffix for the jobs of a surviving route before and after the member of \(M\). Off \(J\cup Q\), divide the other interior roles before the cut by start trends and after the cut by end trends. This gives opposite directions of internal prefix arcs in the two layouts, and independently opposite directions of internal suffix arcs. This assertion follows by looking at the later job of a prefix contact and the earlier job of a suffix contact. Constant trends may be handled either way. When an extra deletion is specified before dividing the roles, a role can be omitted from this division if it cannot participate in a route in the other layout.
\paragraph{Separators.}
A coordinate \(s\) lying between the earlier ends and later starts at several contacts can be made monotone with the other coordinates. We then need only time arcs in its direction at these contacts. For increasing \(s\), when both endpoints decrease the first separator value separates their extrema. Use the last value for decreasing \(s\). If no load arc of a cycle can cross the boundary, a cycle cannot pass from one side to the other and return. In particular this works on each side of a single retained job through which every surviving route passes. All possible prefixes finish before that job and all suffixes start after it.

For a job in \(M\), the two strict inequalities \(s_i<a\) and \(e_i>b\) give four possibilities. We call the jobs satisfying just the first inequality \(X\), just the second \(Y\), neither \(Z\), and both strict spans. A job of \(Z\) can be on a route with \(A\) and \(B\) even if it leaves tiny gaps at both contacts. Price tests must respect the actual order within a merged class.

Write
\[
 X=\{i\in M:s_i<a,\ e_i\le b\},\quad
 Y=\{i\in M:s_i\ge a,\ e_i>b\},\quad
 Z=\{i\in M:s_i\ge a,\ e_i\le b\}.
\]
\subsection{Extra precedence at a common wall}
We can discard certain load comparisons by imposing additional
precedence constraints. The choice of classes in
\eqref{eq:class-mesh} ensures that doing so needs no extra time
comparisons.

\begin{lemma}[Additional precedence]\label{lem:extra-precedence}
Fix a set of retained jobs. Start with all original precedences
$i\prec j$ on this set and add edges $i\to j$ only when
$[e_i]=[s_j]$. Suppose every directed path using an added edge
has a gap between distinct classes, counting its gaps to the two
walls. Then the original time comparisons suffice. For load
comparisons we need only test antichains of this enlarged order,
using the sum of the group maximum heights on the entire antichain.
\end{lemma}
\begin{proof}
These are precedence edges for scheduling. They are separate from
the directed rank comparisons used in block rounding. Every
precedence edge advances the start class strictly, since each
duration exceeds a class diameter. The enlarged precedence graph
is acyclic.

For a path $i_1,\ldots,i_m$ add the two wall gaps
$s_{i_1},1-e_{i_m}$ and the $m-1$ signed gaps
$s_{i_{r+1}}-e_{i_r}$. This sum is one minus the total duration
of the path. Only an added edge can have a negative gap and
each such gap is at least $-N_0\theta$. On a path using an added
edge, some gap exceeds $D_0\theta$. Thus its duration is less than
$1-D_0\theta+kN_0\theta<1-k\xi$. This path still fits under all
group maximum durations. Paths using original edges alone fit by
the original route comparisons. The same argument applies to
chains in the transitive closure, since each is contained in
a directed path and durations are positive.

Assign starts by the longest predecessor path in the enlarged
graph, with the rounded durations. Jobs active together form
an antichain, and each such antichain is a clique in the original
interval display. Hence the load comparisons on these sets suffice
by the original block argument. In particular extension by a
deleted job is always tested in the original display. The cycle
test of Lemma~\ref{D:lem:direction} is unchanged, since all its
time comparisons are original and its load comparisons still
require an original clique.
\end{proof}

\begin{lemma}[Common wall]\label{E:newprecedence}
If the only retained member of $L$ is $A$, then in a layout we
may forbid an antichain to contain both $w\in W_a$ and any job
$i$ starting at or after $a$. If the only retained member of $R$
is $B$, we may likewise forbid an antichain to contain both
$w\in W_b$ and any job ending by $b$.
\end{lemma}
\begin{proof}
For the first assertion add the precedence $w\to i$ whenever
missing. Then $a\le s_i<e_w$ and $[e_w]=[s_i]=[a]$.
Every path using such an edge contains $w$, which starts strictly
before $a$ and in a class earlier than $[a]$. A path from $A$
to $w$ is impossible. The first step from $A$ would have to be
original and would reach a start at or after $a$, and subsequent
steps only increase the start class. A path from $w$ to $A$ is
also impossible since $A$ starts in the first class. Consequently
a path using an added edge begins outside the left wall class.
Apply Lemma~\ref{lem:extra-precedence}. The second assertion follows
by time reversal.
\end{proof}

\paragraph{Thresholds at a common wall.}
In a layout retaining only $A$ from $L$, the job $A$ cannot belong
to a comparison cycle, as every other job on a surviving route
starts at or after $a$. If $y\in Y$ is deleted, every antichain
supporting a load comparison in a cycle must have earliest end
strictly after $e_y$. Indeed, both cycle vertices start at or
after $a$. An earliest end at most $s_y$ would lie in
$(a,s_y]$, hence belong to $W_a$, excluded by
Lemma~\ref{E:newprecedence}. An earliest end in $(s_y,e_y]$
makes the original clique extend by $y$. Accordingly we need
no additional representative from the class $[a]$ to use the
threshold $e_y$. The reversed statement gives the threshold
$s_x$ for a deleted $x\in X$ when only $B$ is retained from $R$.
\section{Which jobs can carry a cycle across the gap?}\label{app:exposure}
We now use comparisons in both directions. Let \(\alpha_i,\beta_i,\delta_i\in\{+,0,-\}\) denote the trends of \(s_i,e_i\) and demand respectively. Here \(\delta_i\) is a sign. Call a job straight if \(\alpha_i=\beta_i\ne0\), and call this common value its straight sign. In sign tests we use only strict signs. Write
\[
 S(i)=\alpha_i\quad\text{if }\alpha_i=\delta_i\ne0,\qquad
 E(i)=\beta_i\quad\text{if }\beta_i=-\delta_i\ne0.
\]
Leave either undefined if its condition fails. The earlier job in a time run on a cycle must have its \(E\) sign equal to the direction of that run. The later job must have the corresponding \(S\) sign. Here earlier and later always refer to time in the display.

Choose disjoint subsets of \(M\) to retain in the two interior layouts. A job assigned to neither is paid for twice. If a retained set is empty, the deletions of Appendix~\ref{app:middle} leave no route in that layout, so it needs no sign test. For a nonempty retained set \(U\) with nonempty deleted set \(D=M\setminus U\), define
\[
             l=\min_{i\in D}s_i,\qquad r=\max_{i\in D}e_i.
\]
A retained job can have a load comparison only in a clique with earliest end at most \(l\) or latest start at least \(r\). Otherwise the open intersection of the clique meets the union of the deleted intervals, which contains \((l,r)\) since they meet at the chosen cut. We call the two possibilities left and right, respectively. They are mutually exclusive. In particular only jobs in
\[
            U_L=\{i\in U:s_i<l\},\qquad U_R=\{i\in U:e_i>r\}
\]
can have the respective load comparisons. At most one layout has any left exposure, and at most one has any right exposure.

Sometimes all right exposures can be discarded. Suppose \(r\) belongs to \([b]\), and a job \(i\) under consideration ends by \(b\). Delete in that layout the earliest starting job \(v\) of \(W_b\), if any. Any clique with latest start \(t\ge r\) containing \(i\) has \(r\le t<b\). This start must come from \(W_b\) and the clique extends by \(v\) since \(s_v\le t< b<e_v\). Thus omit \(i\) from \(U_R\). Use this deletion only in the layout with right exposure. If there is no such job \(v\), the clique was impossible anyway. The reverse rule omits jobs starting at or after \(a\) from \(U_L\) when \(l\) belongs to \([a]\), by deleting the latest ending member \(u\) of \(W_a\). The extra deletions of \(u,v\) in these rules must be coordinated with the prefix and suffix directions below.

\begin{center}\small
\begin{tikzpicture}[x=1.05cm,y=.57cm,font=\small]
\draw[navy,->] (.7,0)--(11.9,0);
\fill[wash] (4.4,.15) rectangle (8.2,3.8);
\fixpoint{4.4}{l}{3.8}\fixpoint{8.2}{r}{3.8}
\barjob{4.4}{7.64}{3.35}{j_1}{navy}\barjob{5.06}{8.2}{2.56}{j_2}{navy}
\barjob{2.6}{7.8}{1.7}{i_L}{teal}\barjob{5.2}{9.8}{.8}{i_R}{teal}
\draw[brick,thick,<-] (1.55,3.2)--(4.2,3.2);
\draw[brick,thick,->] (8.42,3.2)--(11,3.2);
\end{tikzpicture}
\parbox{.94\linewidth}{\small\textbf{Where a load comparison can survive.}
Deleted middle jobs \(j_1,j_2\) cover the open interval \((l,r)\).
A supporting clique meeting that interval would extend by a deleted job. A surviving comparison involving a middle job must therefore be supported to the left or to the right, with the strict tests \(s_i<l\) and \(e_i>r\), respectively.}
\end{center}
\begin{lemma}[Test for a split]\label{E:test}
Make the interior deletions described in Appendix~\ref{app:middle}. Choose opposite prefix directions in the two layouts and, independently, opposite suffix directions. In each layout with a nonempty retained set assume \(D\ne\varnothing\) and require the following.
\begin{enumerate}
\item All defined \(S(i)\) on \(U_L\) agree with the internal prefix direction. All defined \(E(i)\) on \(U_R\) agree with the internal suffix direction.
\item Give each \(i\in U\) a list of possible crossing directions, initially empty. For each applicable row below, enter the indicated sign.
\[
\begin{array}{ll}
 \alpha_i &\alpha_i=\beta_i\ne0,\\
 E(i)     &i\in U_L,\\
 S(i)     &i\in U_R .
\end{array}
\]
No two distinct jobs in \(U\) carry opposite crossing directions.
\end{enumerate}
If \(v\) was deleted in one layout by the extra rule, choose the internal suffix direction in the other to agree with \(\beta_v\) when nonconstant. Impose the reversed requirement using \(\alpha_u\) on prefixes for an extra deletion of \(u\). Under these conditions both layouts round successfully.
\end{lemma}
\begin{proof}
The requirements on \(u,v\) ensure that we can make the prescribed internal directions using disjoint deletions. Consider a simple directed cycle. All its jobs are on routes through \(U\). Jobs in prefixes end before the cut and those in suffixes start after it. There is no load comparison between the two sides. There is no direct time comparison between them either, since every surviving route has a job at the cut.

Assign each cycle load arc involving \(U\) to its left or right side as just defined. An arc meeting a prefix must be left, since a prefix job ends before the cut. Similarly an arc meeting a suffix must be right. Other load arcs stay in their respective sides. A job of \(U\) having a load arc on the left and a time neighbor in the prefix can use only its \(S\) sign for this time run. The right-hand analogue uses \(E\). If the entire cycle remains on one side, all chronological directions on the cycle therefore agree, which is impossible.

For precision, trace the cycle assigning each time edge its side according to the job outside \(U\). At each vertex outside \(U\) no side change is possible. A change at \(i\in U\) between two time comparisons needs equal strict trends at its two endpoints. A change from a left load to a suffix comparison, or conversely, requires the sign \(E(i)\), because \(i\) is earlier than its time neighbor. A change between a right load and a prefix comparison similarly requires \(S(i)\). In each case a traversal from left to right has sign \(+\), and a traversal from right to left has sign \(-\). Successive load comparisons are impossible. A cycle visiting both sides needs changes in both directions at distinct vertices, contrary to the test.
\end{proof}

\paragraph{A singleton.}
A singleton retained set can always be handled separately by the two separators at that job. In particular the direction test need only be imposed on the other layout in that situation. The prescribed internal directions must still be respected.

\section{One-sided crossings}\label{app:oneside}
We orient time so that the crossing jobs lie on the side considered below. The wall sets are larger than the lists of jobs on the routes whenever additional jobs meet the same wall conditions.

Use $W=W_b$ and retain the notation of Appendices~\ref{app:middle}
and~\ref{app:exposure}. In particular $W_a,W$ include jobs outside
the routes.

\begin{theorem}[One-sided crossings]\label{E:newcap}
If every member of $M$ ends by $b$, or every member starts at or
after $a$, four disjoint successful deletions exist.
\end{theorem}
\begin{proof}
By reversing time suppose that every member of $M$ ends by $b$.
Write $M=X\cup Z$, where $X$ starts strictly before $a$ and $Z$
starts at or after $a$. We use two interior splits to identify
when a choice of four wall deletions is needed. If $M=\varnothing$
the interior split already suffices.

\paragraph{The first two starts.}
Order $X$ by increasing start, writing $x_1,x_2$ for the first two
when present. We first prove the theorem if $|X|\le1$ or if some
$w\in W_a$ starts strictly before $s_{x_2}$. Take $x$ with earliest
start in $M$, choosing $x_1$ when possible. Use $L,R$ and the
interior split. Assign each straight job to the layout of its
straight sign and assign $x$ by $E(x)$ when defined. These
assignments are compatible. Distribute the remaining jobs
arbitrarily. If only one layout is nonempty, isolate $x$ in its own
layout. In this last case the other layout has no left exposure and
all its straight signs agree. Use the extra rule of
Appendix~\ref{app:exposure} in the layout with right exposure to
remove all such exposures, choosing internal suffix directions to
respect the single extra deletion there. The singleton uses its two
separators. Thus this case succeeds.

In the ordinary split let $u$ end latest in $W_a$ if that set
is nonempty. If $|X|\le1$, deleting $u$ when present in the layout
retaining $x$ removes all possible left exposures other than $x$.
Indeed a clique witnessing such an exposure needs an earliest end
strictly after $a$ and by the first deleted start, which is at most
in class $[a]$. Such an end belongs to $W_a$.

For $|X|\ge2$ and $s_w<s_{x_2}$ delete $w,u$ in the layout retaining
$x$, counting a coincidence just once. The two jobs overlap at $a$
and now protect every possible left exposure except $x$. To see
this, the earliest end of a witnessing clique would have to be
strictly after $s_{x_2}$ and at most the first deleted start. If this
end is above $a$, it is at most $e_u$. If $u$ itself starts strictly
before $s_x$, use $u$ alone, which also removes the exposure of $x$.

Here are the internal directions in these tests. A deleted member
of $W_a$ with start at or after $s_x$ cannot have a load comparison
in the other layout, since its clique would extend by $x$. It need
not determine the direction of a run inside that prefix. Such a run
can be tested at its last job in time, which has a load comparison
on the cycle. A deleted member of $W_a$ starting before $s_x$
removes the left exposure of $x$ too, and we have at most one such
extra deletion. Choose the prefix directions to respect it, or use
$S(x)$ if defined and $x$ remains exposed. As before, one extra
deletion on the right removes all right exposures. At most $x$ has
left exposure, so the possible crossing signs in each layout agree
by construction. Lemma~\ref{E:test} proves the assertion.

\paragraph{A singleton chosen by its end.}
We can now assume $|X|\ge2$ and $s_w\ge s_{x_2}$ for every
$w\in W_a$. Put
\[
           e_*=\max(e_{x_1},e_{x_2}),\qquad
           e_h=\max_{i\in M}e_i
\]
and choose a maximizing job $h$. If no member of $W$ starts in
$[e_*,e_h)$, isolate in one interior layout a job
$x\in\{x_1,x_2\}$ ending at $e_*$. In the other retain
$M\setminus\{x\}$ and delete all members of $W$ starting before
$e_h$. These extra jobs start before $e_*$, so cannot follow $x$ in
the singleton layout. The other layout has a separator at $e_h$.
Any clique at a retained member of $M$ extends by $x$ unless its
earliest end is at most $s_x$, since a latest start in
$[e_*,e_h)$ is impossible. Thus only $x_1$ can have a load arc, and
only if $x=x_2$. Give the prefix its $S$ sign if necessary, with
opposite internal directions in the singleton layout. The internal
suffix directions can be chosen freely as an opposite pair. This
proves the theorem in this case.

Consequently $e_h>e_*$ and $h$ differs from $x_1,x_2$. An earliest
starting member $v$ of $W$ exists and satisfies $s_v<e_h$.

\paragraph{Four wall deletions.}
Let $F$ consist of all immediate successors of $A$ on routes.
It includes $Z$ and every job of $F\setminus Z$ ends in a class
strictly before $[b]$, by the one-sided hypothesis. Choose a sign
$q$ different from $E(v)$ when defined. Choose $t=S(x_1)$ if
defined and any sign otherwise. All sign supplements below are
restricted to jobs on routes. Use the four deletions in the table.
In the first row omit $u$ if $h\in X$ or $W_a=\varnothing$, and
otherwise take $u$ ending latest in $W_a$.
\begin{center}\small
\begin{tabular}{@{}cll@{}}
\toprule
& Base deletion & Additional witnesses\\\midrule
$D_1$ & $A,h,u$ & $i\notin R,\ E(i)=q,\ e_i>e_h$\\
$D_2$ & $B,x_1,v$ & $i\notin L,\ S(i)=t,\ s_i<s_{x_1}$\\
$D_3$ & $(L\setminus\{A\})\cup(F\setminus\{h\})$
          & $i\notin R,\ E(i)=-q,\ s_i\ge e_h$\\
$D_4$ & $(R\setminus\{B\})\cup\{x_2\}$
          & $i\notin L,\ S(i)=-t,\ s_i<s_{x_2}$\\
\bottomrule
\end{tabular}
\end{center}

In the first layout a clique supporting a load comparison must have
earliest end above $e_h$. Indeed if its latest start is below $a$
use $A$. Otherwise a clique ending by $s_h$ has earliest end in
$(a,s_h]$, so use $u$. In the remaining case an earliest end by
$e_h$ allows us to use $h$. The first supplement now excludes
direction $q$ by the earlier witness of a time run. In the third
layout any surviving route begins with $A$ and then $h$. Neither
can have a load comparison with another job on a surviving route.
The third supplement thus excludes direction $-q$.

In the second layout consider a clique having a job starting at
or after $s_{x_1}$. Its earliest end is above $s_{x_1}$. It
extends by $x_1$ if its latest start is below $e_{x_1}$. Otherwise
the latest start is at least $s_v$, since any start in
$[e_{x_1},b)$ would belong to $W$. The clique then extends by $v$
or $B$. The second supplement therefore excludes direction $t$ by
the later witness of a time run.

In the fourth layout use Lemma~\ref{E:newprecedence} at the common
last job $B$. The job $B$ cannot occur on a cycle and all other
cycle jobs end by $b$. In any clique supporting a cycle load arc,
a latest start at or beyond $e_{x_2}$ would have to belong to $W$.
The added precedence forbids such a job in a clique with a cycle
job ending by $b$. Thus if a member starts at or after $s_{x_2}$
the clique extends by $x_2$ in the original display. The fourth
supplement excludes direction $-t$.

Finally the bases are disjoint. The supplements avoid the wall
jobs and each other. Indeed within each pair the signs differ,
and a job on a route starting before $s_{x_2}$ and ending after
$e_h$ is impossible by maximality of $e_h$ in $M$. The first
supplement misses $F$ by its end threshold and $v$ by its sign.
The third misses $v$ because $s_v<e_h$. The second and fourth miss
$u$ by $s_u\ge s_{x_2}$, and the choice of $t$ prevents a second
charge to $x_1$. All other exclusions follow directly from the
thresholds. Thus all four deletions are disjoint.
\end{proof}
\section{Two competing endpoint classes}\label{app:competing}
Before counting the crossings on each side, we compare the first and last endpoints. Several jobs can attain the same extremum, so we keep the whole endpoint class.

In this section assume \(M=X\cup Y\cup Z\), with \(X,Y\ne\varnothing\). This imposes no conditions on jobs outside \(M\). Set
\[
  s_*=\min_{i\in Y}s_i,\quad e_*=\max_{i\in X}e_i,\quad
  s_0=\min_{i\in X}s_i,\quad e_0=\max_{i\in Y}e_i.
\]
We have \([s_*]=[a]\) and \([e_*]=[b]\). In particular all \(X\) end in \([b]\), and all \(Y\) start in \([a]\).

\begin{theorem}[Competing endpoints]\label{E:mixed}
Assume the following order conditions.
\begin{itemize}
\item All \(Y\) start together, or every \(z\in Z\) starts by \(s_*\).
\item All \(X\) end together, or every \(z\in Z\) ends at or after \(e_*\).
\end{itemize}
Suppose a sign \(\sigma\) agrees with every defined \(S(i)\) and every straight sign in \(X\). Suppose a sign \(\tau\) agrees with every defined \(E(i)\) and every straight sign in \(Y\). Then four disjoint successful deletions exist. In particular this gives the pooled three-to-four result whenever \(|X|=|Y|=1\), with no restriction on the number, order or trends of the jobs in \(Z,W_a,W_b\) or on routes not using \(M\).
\end{theorem}
\begin{proof}
Use the two wall deletions and the reduction of Appendix~\ref{app:middle} throughout. The proof first tries a separator in each layout, then uses a different split if both trials fail.

\paragraph{First trial.}
Retain \(X\cup Z\) and \(Y\) respectively in layouts three and four. Delete \(W_b\) in the third layout. No job in this set can be on a route through \(Y\), since a job of \(Y\) ends after \(b\). In the third layout the suffix is now separated by \(b\). Every route suffix starts at or after \(b\), and every member of \(X\cup Z\) ends by \(b\). Direct boundary comparisons consistently by this separator. In the fourth layout separate the prefix at \(s_*\). If the starts of \(Y\) are equal this is automatic. Otherwise delete the members of \(W_a\) ending after \(s_*\) in the fourth layout. These jobs cannot be used on routes through \(X\cup Z\) by the first order condition. All prefix jobs in the fourth layout now end by \(s_*\).

Prescribe direction \(\sigma\) for the internal prefix comparisons in the third layout and \(\tau\) for the internal suffix comparisons in the fourth, with opposite directions in the complementary layouts. In the fourth layout, a cycle on the suffix side of its separator can use a member of \(Y\) only as an earlier job on a time run, so the \(E\) condition rules it out. In the third layout a cycle on the prefix side can use members of \(X\cup Z\) only as later jobs on time runs. Only \(z\in Z\) with \(S(z)=-\sigma\) could cause trouble. A load clique containing such a \(z\) extends by a deleted earliest member of \(Y\) unless its earliest end is at most \(s_*\), since all its starts precede \(e_z\le b\). In particular we need only consider \(s_z<s_*\).

For any such problematic clique its earliest end lies in \((a,s_*]\), and thus belongs to a job in \(W_a\). Take \(u\) ending latest among members of \(W_a\) ending by \(s_*\). If there is none the trial succeeds. Otherwise delete \(u\) in the third layout. Every problematic clique extends by \(u\), since \(s_u<a\) and \(e_u\) reaches the earliest end in the clique. The job \(u\) was not assigned to the fourth deletion above. The only possible expense is a conflict with the prescribed prefix direction in the fourth layout.

If \(s_u\ge s_0\), every clique containing \(u\) in the fourth layout extends by a deleted job of \(X\) starting at \(s_0\). Its starts are below \(e_u\le s_*\), which is strictly before all ends of \(X\). Moreover a contact out of \(u\) on a route through \(Y\) must lead directly to \(Y\), since its end is in \([a]\) and no further job fits in that class. Thus \(u\) cannot be on a cycle inside the prefix. We may leave it in the fourth layout even if its start trend disagrees with the prescribed direction. This completes the first trial unless
\[
  s_u<s_0,\qquad
  \exists z_L\in Z:\ s_{z_L}<s_*,\ S(z_L)=-\sigma .
\]

\paragraph{Second trial.}
Reverse time and interchange the two sides. The second order condition is exactly what is needed for the reversed argument. In the original coordinates, let \(v\) be an earliest starting member of \(W_b\) starting at or after \(e_*\). If the second trial fails, \(v\) exists and
\[
  e_v>e_0,\qquad
  \exists z_R\in Z:\ e_{z_R}>e_*,\ E(z_R)=-\tau .
\]
Time reversal negates the endpoint signs and exchanges \(S\) and \(E\) with a sign change. The two displayed tests already use the original signs.

\paragraph{Using the two failed trials.}
Name the retained sets by signs and assign all straight jobs to their signs. Put all \(X\) in layout \(\sigma\) and all \(Y\) in layout \(\tau\), consistently with those assignments. If the two signs agree, put \(z_L,z_R\) in the other layout. This is feasible even if they coincide, since if either job is straight its specified sign forces the opposite layout. Distribute the remaining nonstraight jobs arbitrarily. In either case the layout containing \(X\) deletes some member of \(M\) starting by \(s_*\), and that containing \(Y\) deletes some member ending at or after \(e_*\).

In the layout retaining \(X\) delete \(u\), and in the layout retaining \(Y\) delete \(v\). In the first of these layouts every possible left exposure needs a clique with earliest end at most \(s_*\). Its earliest end is strictly greater than \(s_0>s_u\). If it is above \(a\), it is at most \(e_u\) by the definition of \(u\). In the other case the bound holds directly. The clique therefore extends by \(u\). The other layout has no left exposure since it deletes a job starting at \(s_0\). The reverse argument with \(v\) removes all right exposures. Thus no job of \(M\) on a surviving route can be incident to a load comparison. In Lemma~\ref{E:test} only straight jobs can now change sides. The two internal directions on each side are free apart from the one requirement coming from \(u\) or \(v\), and all straight signs within a layout agree. This proves the theorem.
\end{proof}

\begin{corollary}[One job across each endpoint]\label{cor:singletons}
If \(X=\{x\}\), \(Y=\{y\}\) and \(M=X\cup Y\cup Z\), then \(d\le1/3\).
\end{corollary}
\begin{proof}
Both order conditions in Theorem~\ref{E:mixed} are automatic. If \(x\) is straight and \(S(x)\) is defined, both signs equal the start trend. Otherwise at most one sign is prescribed. Choose \(\sigma\) accordingly. The end trend gives the same choice for \(\tau\) at \(y\). These choices are independent. There are four disjoint deletions, so \(4d\le P=1+d\).
\end{proof}
\section{Two or more crossing jobs on each side}\label{app:both}
The counts here refer only to crossing jobs in $M$. The deletion sets must also account for other jobs that share their endpoints.

Here we use the sets \(X,Y,Z\) of the previous section, still with no strict span in \(M\), but impose no sign or order restriction. Suppose \(|X|,|Y|\ge2\). The two lists defined below include \emph{all} jobs satisfying the indicated conditions, even those outside \(M\).
\[
 I=\{i:s_i\ge a,\ [s_i]=[a]\},\qquad
 J'=\{i:e_i\le b,\ [e_i]=[b]\}.
\]
Order the first by increasing start, the second by decreasing end. Write \(I_2,J_2\) for the first two in each, breaking ties in a fixed way. Every common member is in \(Z\), since it admits the route through \(A\) and \(B\).

\begin{theorem}[Two crossings on each side]\label{E:overlap}
When \(|X|,|Y|\ge2\) and \(M=X\cup Y\cup Z\), four disjoint successful deletions exist. This includes coinciding lists \(I_2=J_2\) and arbitrary behavior inside both endpoint classes.
\end{theorem}
\begin{proof}
We use two different constructions. All sign supplements below are restricted to jobs outside \(L\cup R\) on the routes that are still possible prior to that supplement. In the first and second layouts this follows from the numerical thresholds on the witnesses and the fact that an earlier witness cannot end a route and a later one cannot start it. In the third layout every route starts with \(A\). Since every other job on those routes is disjoint from \(A\), no cycle load comparison can involve \(A\), and it has no predecessor. It cannot be a time-run witness. In the fourth layout the same observation excludes \(B\). When a job is not on any original route we can omit it from the sets of run witnesses, even if it helps a clique. In particular a strict span outside \(M\) cannot be such a witness.

\paragraph{Four wall deletions with additional jobs.}
Begin with the bases
\[
          \{A\},\quad\{B\},\quad L\setminus\{A\},\quad R\setminus\{B\}.
\]
Call bases one and three the right pair, and bases two and four the left pair. The ordinary rule places the first job of \(I_2\) with the first base and the second with the third. Alternatively, place \(u\), a latest ending job of \(W_a\), with the first base, using nothing if \(W_a\) is empty. In that case place \emph{either} member of \(I_2\) with the third base. Use the reversed options for the left pair, with \(v\) earliest starting in \(W_b\).

In the right pair also assign the two latest ending members \(y_1,y_2\) of \(Y\) to different deletions. Honor any assignments already made to these jobs. This is possible since at most one member of \(I_2\) was assigned to each deletion. For the left pair similarly assign \(x_1,x_2\), the two earliest starting members of \(X\).

For each right deletion let \(t_0\) be the end of its assigned \(y_i\). A load clique supporting a cycle arc cannot have an end at most \(t_0\). For the first base its latest start must be at least \(a\), since otherwise it extends by \(A\). With the ordinary rule that latest start reaches the first start in \(I\). For the third base all surviving routes start at \(A\), which cannot itself be on a cycle. Thus the load arc would have two distinct jobs starting at or after \(a\), and the latest start reaches the second start in \(I\). In either case, if this latest start lies in \([a]\), the assigned job from \(I_2\) covers that start and extends the clique. If later, the assigned \(y_i\) extends it. In the alternative for the first base, a clique with latest start at least \(a\) and earliest end at most \(s_{y_i}\) extends by \(u\), since that end lies in \((a,s_{y_i}]\) and hence belongs to \(W_a\). Otherwise \(y_i\) suffices. This proves the claim. The left pair has the reversed property with thresholds \(s_{x_i}\).

Give the right deletion assigned \(y_1\) sign \(E(y_1)\) if defined, otherwise a free sign. Give the other right deletion the opposite sign. To a right deletion of sign \(\gamma\) add the jobs with \(E(i)=\gamma\) outside \(R\) on original routes ending strictly after its threshold. This excludes one direction of time runs by the claim. Similarly give the left deletion assigned \(x_1\) sign \(S(x_1)\) if defined and the other the opposite sign, adding jobs with that \(S\) sign outside \(L\) on original routes starting strictly before the assigned threshold. The supplements avoid the wall sets and each other. Indeed a job in both a right and a left supplement would strictly span the gap on a route. They also avoid the ordinary assignments. Indeed, in the right pair only \(y_1\) could be charged by the other threshold and its sign prevents this. A member of \(I_2\) ending later than \(b\) on a route is itself in \(Y\). The left argument is identical.

\begin{center}\small
\begin{tabular}{@{}cp{.215\linewidth}p{.255\linewidth}p{.345\linewidth}@{}}
\toprule
Layout & Wall base & Ordinary assigned job & Threshold and possible extra witnesses\\\midrule
1 & \(\{A\}\) & First member of \(I_2\) & End of its assigned \(Y\) job. Use earlier witnesses strictly above it.\\
3 & \(L\setminus\{A\}\) & Second member of \(I_2\) & End of the other \(Y\) job. Use the opposite end sign.\\
2 & \(\{B\}\) & First member of \(J_2\) & Start of its assigned \(X\) job. Use later witnesses strictly below it.\\
4 & \(R\setminus\{B\}\) & Second member of \(J_2\) & Start of the other \(X\) job. Use the opposite start sign.\\
\bottomrule
\end{tabular}
\end{center}
\auditrow{Where the assignments can collide}
The four bases partition \(L\cup R\). Within each pair, the two supplements have opposite signs. Across the two pairs, an intersection would require a job on a route with \(s_i<a\) and \(e_i>b\), excluded here. A tie at a threshold never incurs that strict supplement. The ordinary assigned jobs on opposite sides can coincide only in \(I_2\cap J_2\subseteq Z\). The next cases replace the conflicting choices. This table describes the ordinary assignments before these replacements.

\paragraph{A short job at one end.}
Suppose every \(w\in W_a\) starts at or after \(s_{x_2}\). In this case none of them can be in either left supplement. In the first deletion use the alternative with \(u\). In the third we may now choose either member of \(I_2\). If at most one is in \(J_2\), choose one outside it, using the ordinary rule in the left pair. This works even if \(W_a\) is empty.

It remains that \(I_2=J_2=\{z_1,z_2\}\). Put \(t=\max(s_{z_1},s_{z_2})\). If \(u\) is absent or \(e_u\le t\), the third deletion needs no member of \(I_2\). Indeed the latest start on a proposed cycle load clique is at least \(t\), and no job can end strictly after that start and by the start of the assigned \(y_i\), since such an end would be in \(W_a\). The assigned \(y_i\) therefore suffices. Use the ordinary left pair.

Otherwise \(e_u>t\). Give the first job of \(J'\) to the second deletion, its second job to the third deletion, and its \emph{third} job to the fourth deletion. There is such a job because \(X\) has at least two members outside \(J_2\). Keep the assignments of \(x_1,x_2\) to different deletions, respecting the third job if necessary. If this third job is on a route and starts before \(a\), it is a member of \(X\), so the same threshold argument still protects it from double charging. It is not in \(I_2\) and ends by \(b\). In the fourth deletion also put every \(w\in W_a\) with \(e_w\le t\). These jobs are distinct from \(u\) and do not meet the supplements.

Only the fourth layout needs a new check. All surviving routes end at \(B\), which is excluded from a cycle. Consider the earliest end on a clique supporting a load comparison in a cycle. If that end is no later than the end of the third job of \(J'\), the same localization works as before. In detail, for an earliest end in class \([b]\) the third job extends the clique, since its start is earlier than the class. For an earlier class and a latest start at least the assigned \(x_i\)'s start, that \(x_i\) extends it. Thus the usual supplement excludes the chosen orientation unless there is a supporting clique with earliest end strictly later than the third end.

In this last event both cycle vertices of the load comparison end by \(b\) and strictly after the third end. They must be \(z_1,z_2\). Either job on such a route is immediately followed by \(B\), because no job fits before \(b\) in the remaining class gap. Hence both time neighbors in the cycle must be predecessors. All surviving predecessors end by \(a\), since a later end would be in \(W_a\) and at most \(t\). The separator \(a\) therefore allows only one chronological direction for these contacts. But at the two ends of the directed load comparison one time comparison must enter and one must leave, which with two predecessors requires opposite chronological directions. This contradiction proves the claim. By reversal it also proves the theorem when all members of \(W_b\) end by \(e_{y_2}\).

\paragraph{Longer jobs at both ends.}
We are left with some \(w\in W_a\) starting before \(s_{x_2}\) and some \(w'\in W_b\) ending after \(e_{y_2}\). Use the two wall sets and the interior split of Lemma~\ref{E:test}. Assign each straight role of \(M\) to its sign. Assign \(x_1\) according to \(E(x_1)\) if defined, and \(y_1\) according to \(S(y_1)\) if defined. The instructions are consistent and concern distinct jobs. Distribute the other roles freely. If this gives only one nonempty set, isolate \(x_1\) in its own layout, retaining all other jobs of \(M\) in the second. Use the two separators of the singleton in that case.

We explain the left end in the ordinary split. Delete both \(w\) and \(u\) in the layout retaining \(x_1\), counting the same job only once. Their intervals overlap at \(a\). Any left exposure other than \(x_1\) would require a clique with earliest end strictly greater than \(s_{x_2}\) and at most the first deleted start. The latter is in class \([a]\) or earlier. Hence the earliest end is at most \(e_u\), and the clique extends by \(w\) or \(u\). In the other layout there is no left exposure since \(x_1\) was deleted there.

There is one point to check about internal directions. If \(s_u<s_{x_1}\), delete \(u\) alone in place of the pair. It removes every left exposure, so the two prefix directions are free subject to respecting \(u\) in the opposite layout. Otherwise \(s_u\ge s_{x_1}\), and in the opposite layout every clique at \(u\) extends by the deleted \(x_1\). Its latest start precedes \(e_u\), strictly earlier than the end of \(x_1\). Thus \(u\) cannot be a later endpoint of a time run on a cycle there. The same applies to \(w\) when \(s_w\ge s_{x_1}\). If \(s_w<s_{x_1}\) it removes the remaining left exposure as well, so we are free to respect its start trend in the opposite layout. In the case of remaining exposure use \(S(x_1)\) if defined.

Here the internal direction rule of Lemma~\ref{E:test} only needs the direction of a time run inside the prefix. This follows by looking at its chronologically last job. A prefix job with no load comparison cannot be that job, since it is an endpoint of the run. If the run ends chronologically at a member of \(M\) with a left load, its \(S\) sign applies instead. Runs changing sides are handled by the crossing test without any assumption about the prefix along the way. This justifies freeing the protected jobs from the internal direction requirement. If \(x_1\) was isolated, we need neither left deletion, since the other layout deletes \(x_1\) and the singleton has its own separator.

Use \(w',v\) in reverse in the layout retaining \(y_1\), also when \(x_1\) is isolated. Outside the singleton case only \(x_1\) can be left exposed and only \(y_1\) right exposed. Their possible crossing signs were respected, as were all straight signs. Lemma~\ref{E:test} now finishes the proof.
\end{proof}

\section{One job on one side and at least two on the other}\label{app:single}
Orient time so that the singleton is in $X$. Reversing time after the construction preserves disjointness and feasibility.

\begin{theorem}[A single crossing on one side]\label{E:singleton}
If $M=X\cup Y\cup Z$, $X=\{x\}$ and $|Y|\ge2$, four disjoint
successful deletions exist. In particular $d\le1/3$. The
time reversal also holds.
\end{theorem}
\begin{proof}
Order $y_1,y_2$ by decreasing end in $Y$. Let $u$ be a latest
ending member of $W_a$ if one exists.

\paragraph{A long job at the right.}
Suppose some $w\in W_b$ ends strictly after $e_{y_2}$. Use
$L,R$ and the two interior layouts of Lemma~\ref{E:test}.
As in the last case of Theorem~\ref{E:overlap}, assign the straight
jobs to their signs, $x$ by $E(x)$ and $y_1$ by $S(y_1)$ when
defined. If this leaves one layout empty, isolate $x$ and use its
two separators. In that case the other layout has no left exposure.
Otherwise delete $u$ if present in the layout retaining $x$.
This removes every possible left exposure except $x$, since the
first deleted start is at most in class $[a]$, and any earliest
end strictly above $a$ and by that start belongs to $W_a$.
If $s_u<s_x$ it also removes the exposure of $x$, freeing the
prefix directions to respect $u$. If $s_u\ge s_x$, every clique
at $u$ in the opposite layout extends by the deleted $x$, so $u$
cannot be a run witness there. Use $S(x)$ if defined for the
internal prefix direction in the layout with the possible exposure.
The same reasoning applies without $u$ when $W_a$ is empty.

On the right use the long-job argument of
Theorem~\ref{E:overlap} with $w$ and an earliest starting member
of $W_b$. Only $y_1$ can remain exposed. If $x$ was isolated,
the same protection applies in the layout deleting $x$, since
$e_x$ lies in class $[b]$. The two internal suffix directions
can be chosen as in that proof. The crossing test of
Lemma~\ref{E:test} now gives the disjoint deletions.

\paragraph{All remaining orders.}
We have $e_w\le e_{y_2}$ for every $w\in W_b$. Let $v$ be an
earliest starting member of $W_b$ if present. In the following
table omit absent jobs. The signs in the final column specify
the run witnesses to delete, restricted to interior roles on
routes still possible before this supplement. Choose
$\sigma=E(y_1)$ if defined and arbitrarily otherwise. Choose
$\tau$ different from $S(u)$ if defined, otherwise arbitrarily.
Let $T_B$ denote the immediate predecessors of $B$ on original
routes.
\[
\begin{array}{c|c|c|l}
 &\text{wall base}&\text{additional jobs}&\text{witnesses}\\\hline
1&\{A\}&u,y_1&E(i)=\sigma,\ e_i>e_{y_1}\\
2&\{B\}&x,v&S(i)=\tau,\ s_i<s_x\\
3&L\setminus\{A\}&y_2&E(i)=-\sigma,\ e_i>e_{y_2}\\
4&R\setminus\{B\}&T_B\setminus\{x\}&S(i)=-\tau
                         \text{ inside the prefix of }x
\end{array}
\]
For the first layout the localization of
Theorem~\ref{E:overlap} applies. A clique with latest start below
$a$ extends by $A$, and an earliest end in $(a,s_{y_1}]$ is
covered by $u$. All other cliques with earliest end by $e_{y_1}$
extend by $y_1$. For the second, a latest start at least $s_x$
is covered by $x$ before $e_x$, by $B$ from $b$ onward, and by
$v$ in $[e_x,b)$ since any start there belongs to $W_b$.
In the third layout Lemma~\ref{E:newprecedence} gives the
threshold $e_{y_2}$ using only the deletion of $y_2$ in addition
to the wall base. Thus each of the first three layouts excludes
a direction of time runs. In the fourth every surviving route
ends with $x,B$. Neither can be on a cycle, since all other jobs
on these routes end by $s_x$. The prefix witnesses suffice.

The choices of signs protect $y_1$ and $u$ from a second charge.
The end bound on $W_b$ protects $v$. The fourth prefix cannot
contain $u$ since $e_u>a>s_x$. Every member of
$T_B\setminus\{x\}$ is interior, ends by $b$, and starts at or
after $a$, since any earlier start would yield another member
of $X$. It is therefore used only once. The supplements in each
pair have opposite signs, while a common member across pairs
would be on a route with $s_i<a$ and $e_i>b$, excluded here.
Thus the four deletions are disjoint.
\end{proof}
\section{A job strictly spanning the gap}\label{app:strict}
Check the strict inequalities first. A job that only touches an endpoint cannot serve as the witness $f$ in this argument.

\begin{theorem}[One strict span]\label{E:strict}
If some $f\in M$ satisfies $s_f<a<b<e_f$, four disjoint successful
deletions exist. In particular $d\le1/3$.
\end{theorem}
\begin{proof}
Two such jobs suffice by Lemma~\ref{D:lem:gap}. Assume $f$ is
unique, and write $M=X\cup Y\cup Z\cup\{f\}$.
Use $u,v$ for a latest ending member of $W_a$ and an earliest
starting member of $W_b$, respectively. Omit either job if absent.

\paragraph{Reduction to a right threshold.}
Call the left side short if $X\ne\varnothing$ and every member
of $W_a$ starts at or after the second earliest start in
$X\cup\{f\}$. Call the right side short if $Y\ne\varnothing$ and
every member of $W_b$ ends by the second latest end in
$Y\cup\{f\}$. Tied positions count separately.

If neither side is short, use the interior split of
Lemma~\ref{E:test}. On a side with at least two jobs in the
corresponding list, the long-job argument of
Theorem~\ref{E:overlap} leaves only the first job of that list
possibly exposed. With just $f$ on one side, use the corresponding
one-job rule in the first part of Theorem~\ref{E:singleton}.
These arguments are applied independently to prefixes and suffixes.
In detail, if the first jobs in the two lists are distinct, assign
all straight jobs by their signs, the first on the left by its $E$
sign and the first on the right by its $S$ sign when defined.
The instructions are consistent. Choose the internal directions
as in those proofs. If all jobs went to one layout, isolate the
first job on the left and use its two separators. The other layout
has no left exposure, and the same protection on the right applies.
This gives four disjoint deletions.

It remains in this case that $f$ is first on both sides. If
$X=\varnothing$, isolate $f$ and delete $W_a$ in the layout
retaining $Y\cup Z$. No member of $W_a$ can be in a prefix or
suffix on a route through $f$. In the second layout there are no
load comparisons at $Y\cup Z$, since all their intervals are
contained in the deleted $f$. The separator $a$ applies between
the prefix and the middle jobs. With opposite internal directions
in the two layouts this suffices. Reverse the argument if
$Y=\varnothing$.
If $X,Y\ne\varnothing$ but $e_v>e_f$, deleting $v$ in the layout
retaining $f$ removes all right exposures there. Indeed a
supporting clique would have latest start at least the last
deleted end, in class $[b]$ or later, and strictly before $e_f$.
Such a start reaches $s_v$, so the clique extends by $v$.
The opposite layout deletes $f$ and has no right exposure.
Assign $f$ by $E(f)$ if defined, all straight jobs by their signs,
and use the long-job argument on the left. The suffix directions
are free to respect $v$. If needed, isolate $f$, in which case
the other layout has no exposure on either side. This again
proves the theorem.

Consequently, up to reversing time, we need only consider a short
right side or the case
\[
 X,Y\ne\varnothing,\qquad
 e_f\ge\max_{y\in Y}e_y,\qquad e_v\le e_f .
\]
In particular $Y\ne\varnothing$. Write $y_1,y_2$ in decreasing
end order when present.

\paragraph{The four bases.}
Use $\{A\},\{B\},L\setminus\{A\},R\setminus\{B\}$ in that order.
As before, for thresholds $r_1,r_3>b$ use opposite $E$ signs in
the first and third supplements on interior jobs ending strictly
after the respective threshold. A sign supplement is restricted
to jobs on routes still possible before that supplement.
In the first deletion an assigned $f$ gives threshold $e_f$.
An assigned $y\in Y$ together with $u$ gives threshold $e_y$
as in Theorem~\ref{E:singleton}. If $f,y$ are both assigned,
$f$ reaches beyond $s_y$ and $u$ is unnecessary. In the third
layout an assigned $y\in Y$ gives threshold $e_y$ by
Lemma~\ref{E:newprecedence}. Thus the supplements exclude the
chosen direction in each layout. The job $f$ cannot occur on a
route in the third layout.

\paragraph{Both $X$ and $Y$ present.}
Assign $f$ to the first deletion. If the right side is short,
use the two largest ends in $Y\cup\{f\}$ as $r_1,r_3$, assigning
their jobs to different deletions. If $f$ is one of these jobs
use it as the first, and otherwise add $y_1$ to the first and
$y_2$ to the third. The job $v$ is protected by both thresholds.
Choose the opposite signs so that the first supplement avoids
the assigned job of the third if its end is larger than $r_1$,
or the third avoids the assigned job of the first if its end
is larger than $r_3$. Only one restriction can apply. In the
remaining case use $r_1=e_f$ and $r_3=e_{y_1}$, with $y_1$ in
the third deletion. Then $r_1\ge e_{y_1},e_v$. Choose the third
sign different from $E(v)$ if defined.

Let $x$ start first in $X$. Put $x,v$ in the second deletion.
Its threshold is $s_x$ by the argument of
Theorem~\ref{E:singleton}. For its supplement use $S=\tau$ on
interior jobs starting strictly before $s_x$, choosing $\tau$
different from $S(f)$ if defined. In the fourth deletion use
all immediate predecessors of $B$ on original routes except $x$.
If $x$ is not such a predecessor this leaves no route. Otherwise
all surviving routes end with $x,B$. Exclude $S=-\tau$ by later
witnesses inside the prefix of $x$. Neither $x$ nor $B$ can be
on a cycle, so this suffices.

Every predecessor deleted in the fourth layout ends by $b$ and
starts at or after $s_x$, because a predecessor with start below
$a$ belongs to $X$. These jobs are interior and avoid the first
three assignments and supplements. The supplements in each pair
use opposite signs. An intersection across pairs would require
a strict span on a route and hence $f$, already protected in
the second and impossible in the fourth. All assignments are
therefore disjoint.

\paragraph{No member of $X$.}
If $Y=\{y_1\}$, isolate $f$ in the interior split and delete
$W_a,W_b$ in the layout retaining $Y\cup Z$. Neither set occurs
on a route through $f$. The separator $a$ separates the prefix,
and every clique at a job of $Z$ extends by $f$. Thus only
$y_1$ can require an earlier witness sign at the suffix boundary.
Use $E(y_1)$ if defined as the internal suffix direction there,
with opposite internal directions in the singleton layout.

For $|Y|\ge2$ use the four bases above. Place $y_2$ in the third
deletion. Of $f,y_1$ assign the later ending job to the first
and the other to the second, breaking ties arbitrarily. Put
$u$ with $y_1$. The first and third thresholds are
$\max(e_f,e_{y_1})$ and $e_{y_2}$. Choose the third sign to
avoid $E(y_1)$ when defined. The first supplement cannot charge
either of the two assigned jobs of the second and third layouts.
In the second layout use threshold $s_f$ if assigned $f$ and
$a$ otherwise. In the latter case a latest start at least $a$
is covered by $y_1$ or $B$ unless the earliest end lies in
$(a,s_{y_1}]$, in which case $u$ supplies the extension.
Use the later witnesses strictly below this threshold, choosing
their $S$ sign to avoid $f$ or $u$, whichever is in the first
deletion. In the fourth delete all immediate predecessors of
$B$. This leaves no route. All such predecessors are interior,
start at or after $a$ and end by $b$. They meet none of the
other deletions. Again an overlap of the two kinds of witnesses
would require the protected $f$. This completes the proof.
\end{proof}

\section{Middle roles and sign-dependent deletions}\label{G:sec:middle}

The arguments below use the opposite-diagonal convention of Section~\ref{G:sec:diagram}. A horizontal interior role means a role off the two vertical walls, even if it touches a horizontal wall. We seek two interior deletions to accompany the two wall deletions. The only possible horizontal routes with just one interior role are the triples.

\begin{lemma}[A common middle role]\label{G:lem:middle-color}
Suppose every horizontal route has at least three roles, and every horizontal route of length three has the same middle role \(C\). Four pairwise disjoint deletions exist whose complementary layouts can be rounded at unit cost. Thus \(P\le 4/3\) for the corresponding local covering problem.
\end{lemma}
\begin{proof}
Use the two wall sets \(L_x,R_x\) as the first two deletions, excluding bars as usual. Write \([u,v]\) for the horizontal interval of \(C\) in the diagram. Call an interior role an exit if it has a horizontal arc to a role in \(R_x\). Give a coordinate \(x\) the color red when \(x=u\) or \(x>v\), and blue otherwise. Color \(C\) blue. For every other interior role use the color of its right endpoint if it is a nonexit, and the opposite of the color of its left endpoint if it is an exit. Take the red roles and the blue roles as our remaining two deletions.

Consider a horizontal route avoiding \(C\) and locate its first exit. Its predecessor cannot belong to \(L_x\), since otherwise a route of length three through this exit would avoid \(C\). Thus the predecessor is an interior nonexit. Its right endpoint is exactly the left endpoint of the exit. These two roles have opposite colors, so neither of the last two deletions leaves this route intact.

Every interior horizontal neighbor of \(C\) is red. Indeed a predecessor ends at \(u\) and starts strictly before \(u\). A successor starts at \(v\) and ends strictly after \(v\). Both color rules give red in each case. Thus after the red deletion every surviving horizontal route has the form \(i,C,j\) with \(i\in L_x\) and \(j\in R_x\). In each display take the maximum width over the possible first roles, and likewise over the last roles. These two maxima and \(w_C\) sum to at most one, since every choice of endpoints gives a route. Include both maxima in the monotone extraction. Order the first roles, \(C\) and the last roles as three groups, placing increasing maxima before decreasing ones. Within a group order increasing heights before decreasing heights. No vertical route meets two groups by Lemma~\ref{G:lem:cross}, since any two roles from different groups lie on a common horizontal route. Place roles outside the horizontal routes before these groups for increasing heights and after them for decreasing heights. Constant coordinates need no comparison. The block argument of Lemma~\ref{G:lem:order} now bounds the three rounded widths by a single intervening display, and likewise the heights on each vertical route. Nonroute paths use their original group bounds. The blue deletion leaves no horizontal route at all. Each role is deleted at most once in the four layouts for every trend. By Lemma~\ref{lem:uniform} the common column has every entry at least \(3/4\), giving \(P\le4/3\).
\end{proof}

\begin{lemma}[At most two middle roles]\label{G:lem:two-middle}
Suppose all horizontal routes have at least three roles, and the middle roles of the routes of length three form a set of size at most two. With the full-junction convention above, four pairwise disjoint deletions exist whose complementary layouts can be rounded at unit cost. Thus \(P\le4/3\) with these columns included.
\end{lemma}
\begin{proof}
Zero or one middle is already covered by distance layers or Lemma~\ref{G:lem:middle-color}. Let the two middle roles be \(C_1,C_2\). Assign them colors red and blue respectively. If they share a left or a right coordinate, number them so that \(C_1\) lies below \(C_2\). Their positive widths imply that their vertical interiors are then disjoint.

Take \(L_x,R_x\) as the first two deletions. Give every remaining interior role other than the two middles a label \(I\) or \(J\), forcing an immediate successor of a left-wall role to have label \(I\), and an immediate predecessor of a right-wall role to have label \(J\). No such role requires both labels. The other labels are arbitrary. We color these roles so that every horizontal arc from an \(I\) to a \(J\) has unlike colors. All the constraints at a coordinate \(x\) involve only \(I\)'s ending there and \(J\)'s starting there. Assign the \(I\)'s ending there a common color \(\sigma(x)\), and the \(J\)'s starting there the opposite color, subject to the exceptions at tied endpoints below.

At an untied left coordinate of a middle, take \(\sigma\) opposite to its color. At an untied right coordinate of a middle, take \(\sigma\) equal to its color. A shared coordinate that is the left end of one middle and the right end of the other imposes compatible prescriptions. If both right endpoints coincide at \(e\), take \(\sigma(x)\) blue for \(x>e\). If both left endpoints coincide at \(u\), take \(\sigma(x)\) red for \(x<u\). These choices are compatible with all the others. Elsewhere away from ties either color works.

At a tied right endpoint \(e\), give each \(I\) ending there the color red below \(C_2\), blue above \(C_2\). Give a \(J\) starting there the color blue if it receives an arc from \(C_1\) or from an \(I\) below \(C_2\), red otherwise. No such \(J\) can receive an arc from roles both below and above \(C_2\). Indeed it would span the vertical interval of \(C_2\), yet there is a direct right-wall neighbor of \(C_2\) starting at \(e\). That neighbor could touch \(C_2\) only at a corner. At that corner \(J\) would have to contact its other predecessor on the same side of \(C_2\) by a diagonal as well. This gives two horizontal diagonals at one full junction. Thus the unlike-color requirement holds. Moreover at most one blue \(J\) receives an arc from \(C_2\). Each such \(J\) contains the lower endpoint of the vertical interval of \(C_2\). Two of them would have to meet at that endpoint, with the upper one touching a lower predecessor diagonally and the lower one touching \(C_2\) diagonally, again impossible. At a tied left endpoint use the reflected rule, interchanging \(I,J\) and reversing the arcs. This leaves at most one blue \(I\) with an arc to \(C_2\).

Take the two color classes as the remaining deletions. Every surviving horizontal route must contain the retained middle, since otherwise it starts its interior part with an \(I\) and ends with a \(J\), requiring a forbidden monochromatic transition. All its interior roles before the middle have label \(I\), and all after it have label \(J\). In red the only routes are therefore left wall, \(C_1\), right wall. In blue a route through \(C_2\) has at most one interior role on each side, fixed if present. Indeed a blue suffix can start with an interior role only at a tied right endpoint \(e\), in which case every \(J\) starting farther right is red. The prefix statement follows by reflection.

For completeness we justify rounding the blue case. Partition the roles on horizontal routes into the left part, \(C_2\) alone, and the right part. Every combination of prefix and suffix is a route. Consequently the three maxima of the total widths of a prefix, the middle, and a suffix sum to at most one in each display. On a monotone list include these maxima among the coordinates. Put the three parts in an order with increasing maxima before decreasing ones, with constant ones arbitrary. Assign consecutive ranges of offsets in this order. A vertical route cannot use two different parts by Lemma~\ref{G:lem:cross}, since any two such roles occur together on some horizontal route.

Within a part, use the usual vertical rank arcs. Add horizontal rank arcs within each prefix or suffix, comparing the original width trends. In the left part, each prefix with two roles uses the same fixed interior role. A simple directed cycle could have at most one horizontal arc, since these arcs are all incident to that role and a single role cannot be both an origin and a destination of horizontal rank arcs. One horizontal arc is also impossible by Lemma~\ref{G:lem:cross}. The same holds in the right part. Use a topological order within each part. Roles outside the horizontal routes have only vertical constraints and can be put before all parts for increasing heights and after all parts for decreasing heights, with constants arbitrary.

Now use the block construction of Lemma~\ref{G:lem:order}. On any prefix, its rounded widths sum to at most the maximum prefix width over the blocks of the left part, by the internal horizontal rank comparisons. The same holds for the other parts. The three resulting bounds sum to at most one by the order of the parts and comparison with an intervening display. Vertical routes and nonroute paths fit as in Lemma~\ref{G:lem:order}. This proves the claimed rounding, and disjointness gives \(4d\le P\).
\end{proof}

\begin{lemma}[Two families with interchangeable middles]\label{G:lem:equiv}
Assume the shortest horizontal route has length three. For every middle role \(m\), record the two sets \(D_m,E_m\) of possible first and last roles in such a triple. Partition the middles into classes by equality of these ordered pairs. Suppose there are at most two classes. If there are two classes, require either that one is a singleton or that their left coordinates differ and their right coordinates differ. Then \(P\le4/3\) upon including the four complementary layouts constructed below.
\end{lemma}
\begin{proof}
Every class has one common left and one common right coordinate in the diagram. All choices of its first role, middle role and last role form a horizontal route, by the two contacts. As in Lemma~\ref{G:lem:two-middle}, give all roles of the first class red and all roles of a second class blue. For unequal same-side coordinates use the identical coordinate rules at their endpoints. In one class alone one may take red and choose \(\sigma\) blue at its left end and red at its right end. Use the same \(I,J\) labeling for the other interior roles.

For a tie between classes choose the singleton as the blue class. Its role \(C_2\) must lie wholly above or wholly below all the red middles. Indeed if it lay between two of them, fix a common first role and a common last role of these red triples. Those two wall roles both span the gap in height, including the full height of \(C_2\). The horizontal projection of \(C_2\) must lie between them. The tie fixes one of its two endpoints. The opposite endpoint must reach the other wall role as it has a contact with a wall role and that side is blocked throughout its height. At the two extreme heights there could in principle be additional corner contacts. But a wall role there touching \(C_2\) would also occupy the height of one of the two red middles, which must already have the common wall partner. More explicitly, its projection extends from that wall at least to the corresponding red endpoint. It either overlaps the common partner or meets the red middle instead of that partner over a positive interval. In the latter case the partner and the red middle can meet only diagonally and the additional contact into \(C_2\) is the other horizontal diagonal at the same junction. This is excluded. Thus the wall partners of \(C_2\) are precisely those of the red class, a contradiction. After reflection take \(C_2\) above the red middles.

Use the tied-coordinate rule of Lemma~\ref{G:lem:two-middle}, referring to any red middle in place of \(C_1\) when testing whether a contact comes from below \(C_2\). The proof there uses only the facts that all these contacts come from below \(C_2\) and that \(C_2\) has a direct wall partner. Consequently the blue class in the tied case has the same possible extra roles as before. No surviving route contains two middles of the same class since they overlap in open horizontal projection. All other surviving routes have precisely the three roles of a triple in one class.

For these triples, separate the three sets of roles into three parts. The sum of the three maximum widths is at most one by the product of choices. No vertical route meets two parts by Lemma~\ref{G:lem:cross}. On a monotone list order the three offset ranges by the trends of their maximum widths and order the roles within each range by the vertical comparisons. This gives the claimed rounding by the same intervening-display argument. The four deletions again consist of the two walls and the two color classes.
\end{proof}

\subsection{Testing all possible directions}\label{G:sec:finite}
We can test the four-deletion condition on an arbitrary diagram without knowing the trends of the list in advance. This also applies when two choices of directions require different deletions.

Call the roles of a subset \(Q\) positive and the others negative. On each surviving horizontal route put all arcs from positive to negative roles. On each surviving vertical route put all arcs from negative to positive roles. Say that a set of deletions passes the test for \(Q\) if each deletion in it leaves an acyclic directed graph.

\begin{lemma}[Testing all trends]\label{G:lem:signtest}
Suppose for every \(Q\) some four pairwise disjoint deletions pass the test for \(Q\). A unit-cost column with coefficient \(3/4\) on every role can be used, giving \(P\le4/3\).
\end{lemma}
\begin{proof}
After extracting a monotone list, give a role positive sign if its width increases and its height decreases, and negative sign for the reverse. Break ties and assign all other signs arbitrarily. Every role in a directed rank cycle must have strictly opposite trends, since one of its dimensions must receive a rank arc and the other must send one. Thus every such cycle would also be a directed cycle for the test. For the chosen signs, split each record's column weight equally among the four complementary layouts. Every role appears at least three times. Apply Lemma~\ref{G:lem:order} separately to the four lists, with at most four times as many layout types and the same fractional bound on end losses per unit weight. This justifies using the column before the list is extracted. The test takes bounded time for fixed \(k\) by enumerating signs and partitions.
\end{proof}

\section{Two short routes amid arbitrary longer ones}\label{G:sec:pair}

\begin{theorem}[A two-role route on each axis]\label{G:th:short}
If the diagram has a two-role horizontal route and a two-role vertical route, there are four pairwise disjoint sufficient deletions. In particular \(P\le4/3\).
\end{theorem}

Indeed, four such sets give \(4d\le P\), as each deletion costs at least \(d\). We construct them below. A set of roles left unassigned can always be added to one of the deletions because deleting more roles cannot create a route.

\subsection{Two routes without a common role}
Choose short routes sharing a role if possible. Otherwise the two selected short routes cross at a junction by Lemma~\ref{G:lem:cross}. Name the four roles in the northwest, northeast, southeast and southwest quadrants \(A,E,B,D\), respectively, with \(AB\) horizontal and \(DE\) vertical, reflecting if necessary. Each reaches its own wall, respectively left, top, right and bottom. None reaches a second wall. For example, if \(B\) reached the bottom, \(BE\) would be a short vertical route sharing \(B\) with \(AB\), since the width intervals overlap positively. The other cases follow by symmetry.

\begin{center}
\begin{minipage}{.37\linewidth}\centering
\begin{tikzpicture}[x=.51cm,y=.51cm,font=\small]
\draw[navy,thick] (0,0) rectangle (8,8);
\picbox{0}{4}{4}{5.8}{A}{sand}
\picbox{4}{4}{6.3}{8}{E}{wash}
\picbox{4}{2.4}{8}{4}{B}{bluepale}
\picbox{2}{0}{4}{4}{D}{wash}
\picbox{4}{0}{8}{2.4}{\mathcal R_B}{sand}
\node at (2,6.8) {$\mathcal R_A$};
\node at (1,2.2) {$\mathcal R_D$};
\node at (7.12,6.1) {$\mathcal R_E$};
\draw[very thick,->,brick] (3.4,4.6)--(4.6,3.4);
\draw[very thick,->,teal] (3.4,3.4)--(4.6,4.6);
\end{tikzpicture}
\end{minipage}
\begin{minipage}{.58\linewidth}\small
\textbf{Two short routes meeting only at a junction.}
Write \(\mathcal R_i\) for the roles in the unused part of the quadrant containing \(i\). The first deletion is shaded orange. Rotating it gives
\[
\begin{array}{ll}
 \{A\}\cup\mathcal R_B,&\{E\}\cup\mathcal R_D,\\
 \{B\}\cup\mathcal R_A,&\{D\}\cup\mathcal R_E .
\end{array}
\]
Every other role lies in one remainder. A role crossing one of the quadrant boundaries would overlap an arm. Each arm and each remainder is therefore used once.
\end{minipage}
\end{center}

The four quadrants contain respectively the indicated role and the rectangular remainder beyond it, since each role fills one full side of its quadrant. Delete \(A\) and the southeast remainder below \(B\). Any surviving vertical route must use \(D\) or start in the southwest remainder. This latter remainder cannot lead to \(E\), as it is separated from \(E\) by the positive width of \(D\). It cannot enter \(D\) which already touches the bottom. Nor can it reach \(B\), which is strictly to the right. From \(D\) the only remaining upward step is to \(E\). Thus at most one vertical route survives, which is sufficient by the common role test. Rotate this construction four ways. Each arm and each remainder is deleted once.

\subsection{Notation for routes with a common role}
Reflect so that the common role \(A=[0,u]\times[0,v]\) is in the lower left. Write \(AB\) and \(AC\) for the chosen routes. Then
\[
 B=[u,1]\times[b_0,b_1],\qquad C=[c_0,c_1]\times[v,1],
 \qquad b_0\le v,\quad c_0\le u.
\]
By disjoint interiors, \(b_1\le v\) or \(c_1\le u\). Exchange axes to make \(b_1\le v\), and when \(c_1<u\) and \(b_1=v\) exchange them again. Thus \(AB\) has a positive overlap in height. Every vertical route contains \(A\) or \(B\), whence \(p_A+p_B\ge d\). When \(c_0<u\), every horizontal route contains \(A\) or \(C\). Both facts follow by crossing a line strictly inside the overlap.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.35cm,y=3.35cm,font=\small]
\def\tile#1#2#3#4#5#6{\filldraw[fill=#6!11,draw=#6,thick](#1,#2) rectangle (#3,#4);
\node at ({(#1+#3)/2},{(#2+#4)/2}) {$#5$};}
\foreach \s in {0,1.44,2.88}{
 \draw[thick] (\s,0) rectangle ++(1,1);
 \draw[gray,dashed] (\s+.53,0)--++(0,1) (\s,.52)--++(1,0);}
\tile{0}{0}{.53}{.52}{A}{navy}\tile{.53}{.13}{1}{.36}{B}{teal}\tile{.1}{.52}{.36}{1}{C}{teal}
\fill[brick](.53,.52)circle(1.6pt);
\node at (.5,-.13){\(c_1<u,\ b_1<v\)};
\begin{scope}[xshift=4.824cm]
\tile{0}{0}{.53}{.52}{A}{navy}\tile{.53}{.13}{1}{.36}{B}{teal}\tile{.14}{.52}{.53}{1}{C}{teal}
\tile{.53}{.52}{1}{.73}{K}{brick}
\node at (.5,-.13){\(c_1=u\)};
\end{scope}
\begin{scope}[xshift=9.648cm]
\tile{0}{0}{.53}{.52}{A}{navy}\tile{.53}{0}{1}{.25}{B}{teal}\tile{.53}{.52}{.85}{1}{C}{teal}
\tile{.26}{.52}{.53}{.8}{D}{brick}\tile{.53}{.25}{.76}{.52}{E}{brick}
\node at (.5,-.13){\(c_0=u\)};
\end{scope}
\end{tikzpicture}
\caption{Three contact patterns at \((u,v)\). The right drawing allows a horizontal passage from \(D\) to \(E\) or a vertical passage from \(E\) to \(D\). It cannot have both. The middle drawing shows a role \(K\) that can be a vertical successor of \(A\) at a corner.}
\end{figure}

For a role \(U\), let \(X(U)\) consist of its immediate horizontal successors that do not reach the right wall, and \(Y(U)\) of its immediate vertical successors that do not reach the top. Let \(J(U)\) denote its immediate horizontal predecessors not reaching the left wall. Write \(X=X(A)\), \(Y=Y(A)\). The sets \(L,R\) consist of left and right wall roles outside \(\{A,B,C\}\), respectively. No further role spanning the square horizontally is possible since \(AC\) joins the bottom to the top.

There is at most one role per quadrant with corner \((u,v)\). Write \(D\) for the northwest one, \(E\) for the southeast one, and \(K\) for the northeast one, whenever present. A name may denote an already specified role, for example \(E=B\). If \(c_0=u\) and \(E\) reaches the right wall, choose \(B=E\). This is permissible because \(AE\) is a positive side contact. If \(c_0=u\), a horizontal route avoiding \(A,C\) must use \(D\to E\) by Lemma~\ref{G:lem:cross}. A vertical route passing in the opposite direction from the lower right region to the upper left without using either \(A\) or \(C\) must use \(E\to D\). Indeed, below \(v\) it stays right of \(A\) and above \(v\) it must be left of \(C\) to enter this region. The transition can only occur at \((u,v)\). We use the indicated arrow only when present.

\paragraph{How to read the case analysis.}
When all remaining witnesses of an axis use the same role, we apply Lemma~\ref{G:lem:common} to the routes that have not yet been ruled out. In particular that common role cannot itself be a cycle role, because the opposite witness through it would have to contain a second cycle role. A route reduced to one possible cycle role can then be discarded. We do not subsequently use any discarded route to exclude a cycle.

\subsection{Two positive overlaps}\label{G:sec:positive}
First suppose \(c_0<u\). Both \(\{A,B\}\) and \(\{A,C\}\) are cuts on their opposite axes. We will put \(B\) in \(F_1\), \(C\) in \(F_2\), and \(A\) in \(F_3\). After \(F_2\), all horizontal routes start at \(A\). After \(F_3\), all horizontal routes use \(C\) and all vertical routes use \(B\). No role before \(C\) on such a horizontal route can be a cycle role. Indeed these roles lie above \(A\), to the left of \(C\). Below height \(v\) a vertical route avoiding \(A\) stays to the right of \(A\). It cannot cross directly to the left of \(C\) because \(c_0<u\). Above that height the entire strip of \(C\) is blocked, and \(C\) itself cannot be on a vertical witness by the common role test.

\paragraph{A rule for two paths.}
Suppose all horizontal witnesses go through a common role \(I\) and no earlier role is available for a cycle. If \(I\) has at most one surviving horizontal successor that does not reach the right wall, discard routes from \(I\) directly to that wall. They have only one possible cycle role. The remaining witnesses have a new common role, namely that unique successor if it exists. Repeating this argument rules out every cycle if at each step there is at most one such successor. We call the successive common roles a chain.

We construct two chains simultaneously, starting at \(A\) for the deletion \(F_2\) and at \(C\) for \(F_3\). We describe the other two sets first. Write \(J_0(C)\) for \emph{all} immediate horizontal predecessors of \(C\), including left-wall ones.

\begin{enumerate}
\item If \(c_1<u\), we have \(b_1<v\). By exchanging axes if necessary take \(Y\cap R=\varnothing\). Indeed a vertical successor of \(A\) reaching the right wall and a horizontal successor reaching the top would both occupy a small northeast neighborhood of \((u,v)\). They cannot be distinct, and one pair cannot use both axes. Put
\[
 F_1=\{B\}\cup Y,\qquad F_4=R .
\]
After \(F_1\) every vertical route is a pair through \(A\). After \(F_4\) every horizontal route ends at \(B\) and its only possible predecessor is \(A\), since \(b_1<v\).
\item If \(c_1\ge u\), put
\[
 F_1=\{B\}\cup (L\setminus J_0(C)),\qquad F_4=R\cup J_0(C).
\]
When \(c_1=u\) and \(A\to K\) is vertical, add \(K\) to \(F_1\) if it stops short of the right wall. When this \(K\) reaches the right wall but stops below the top, use the separate construction below. A \(K\) reaching both walls needs no change.

After \(F_4\), the only horizontal route using \(A\) is \(AB\). A horizontal route avoiding \(A\) must use \(C\), which has lost all predecessors. It can therefore exist only when \(C\) starts at the left wall. Such a route would have to end at \(B\), because \(C\) alone cannot be a route. All horizontal routes then end at \(B\). Hence vertical witnesses avoid \(B\) and use \(A\). Horizontal witnesses must avoid \(A\), leaving only the possible pair \(CB\), as \(c_1\ge u\).

After \(F_1\), all vertical routes use \(A\), ruling out \(AC\) as a witness. They can enter the region right of \(C\) above the lower side of \(C\) only via a direct step from \(A\) to \(K\) when \(c_1=u\). This follows from the width of \(A\) and the barrier \(C\). That step has lost \(K\) or leads directly to the top. Horizontal witnesses avoid \(A\), so use \(C\). At most one role can precede \(C\), since any surviving left-wall start other than \(A,C\) ends exactly at \(c_0\). No role after \(C\) is available on a vertical witness. For a successor touching only the bottom corner of \(C\) from below, observe that its left coordinate would have to be \(c_1\ge u\), whereas a vertical witness from \(A\) uses only roles starting at or above \(v\) after \(A\). This proves sufficiency.
\end{enumerate}

\paragraph{Assigning the remaining roles.}
Initialize \(F_2=\{C\}\), \(F_3=\{A\}\). Process the right endpoints of the two current chain roles in increasing order, taking a tie together. At abscissa \(x\) only roles starting at \(x\) and stopping short of the right wall need to be considered. A role requested by just one chain is put in that chain's deletion set whenever it is free. If a role is requested by both chains it must survive for at least one of them.

For a tie, the two current roles are distinct and have disjoint open vertical intervals. There are at most two common successors. Indeed the vertical projection of each must contain the gap between the two intervals, possibly a single point. If there are two, their projections meet at that point. With no previously assigned successors, give one to each deletion set when there are two, and choose either set for one. The two chains will then have at most one continuation each, and these are different. The invariant is that the current ends are distinct roles, and no free role strictly to the right of the processed abscissa has yet been assigned by the sweep. Each new continuation has positive width. A later merger would require choosing the same role twice at its left coordinate, which the tie rule excludes.

We check all prior assignments. When \(c_1<u\), a nonterminal successor already assigned to \(F_1\) can only be in \(Y\). All such roles start at height \(v\), and their left coordinates are at most \(u\). At each \(x<u\) only the chain from \(C\) can be active, with at most one such forced continuation. At \(x=u\) a forced role would be \(K\) with \(A\to K\) vertical, so it is unavailable as a horizontal successor of \(A\). If it also continues the other chain, there is at most one common successor, below \(K\). Put that successor in \(F_3\), letting it continue the chain from \(A\). When \(c_1\ge u\), the roles of \(J_0(C)\) start strictly before \(u\), so the only possible forced continuation is again the indicated \(K\) at \(u\), handled in just the same way. All right-wall roles are terminal and never require a decision. This completes the sweep. Put leftover roles in any one set. Enlarging a sufficient deletion preserves sufficiency.

\auditrow{Why the sweep does not pay twice}
A successor has one fixed left edge. Hence it is considered at one sweep coordinate only. If both chains request it, only one of the two deletions can receive it. The exception for a role already assigned to one of the other deletions is handled at initialization. Since every proper successor has positive width, subsequent choices are strictly to the right of that coordinate. No earlier assignment is changed by a later step.

\paragraph{A step reaching the right wall.}
It remains to consider \(c_1=u\), \(A\to K\) vertical and \(K=[u,1]\times[v,t_0]\) with \(t_0<1\). Let \(Z\) consist of all roles above \(K\) in the right strip, with left coordinate at least \(u\) and bottom at least \(t_0\). Let \(T\subseteq Z\) be those reaching the top. Use
\[
 \begin{aligned}
 F_1&=\{B\}\cup(L\setminus J_0(C))\cup T,&
 F_4&=(R\setminus Z)\cup J_0(C),\\
 F_2&=\{C\}\cup X,& F_3&=\text{the remainder}.
 \end{aligned}
\]
If \(E\in X\) and \(C\to E\) is horizontal, move \(E\) from \(F_2\) to \(F_3\) and put \(X(E)\) in \(F_2\), removing it from the remainder. These roles start strictly to the right of \(u\), below \(K\) or touching it from below, and do not reach the right wall. The sets are disjoint.

The proof for \(F_1\) still applies because after using \(AK\) a vertical route needs a member of \(T\). After \(F_2\), horizontal routes start at \(A\). Their only possible nonterminal successor is the spared \(E\), which has no nonterminal successor left. After \(F_4\), a new horizontal route can end in \(Z\). No vertical route can enter \(Z\), since \(K\) is gone and \(C\) extends to the top. Such a horizontal route must use \(C\), since \(A\) cannot enter \(Z\) from below \(K\) or via \(C\). With all predecessors of \(C\) gone, only \(C\) could be a cycle role on this route. The remaining routes are covered by the earlier argument.

After \(F_3\) the earlier observation for \(C\) again excludes \(C\) and its predecessors as cycle roles. A route using \(C\) can step to \(K\), which ends the route, or go below \(K\) only through \(E\), which is deleted when nonterminal and otherwise ends the route. All other continuations are in \(Z\), of which only \(T\) survives. A vertical route contains at most one top-wall role. Hence a cycle using just those roles is impossible.

\subsection{A diagonal contact with the upper neighbor}
Now \(c_0=u\). We first handle \(c_1=1\).

The two remaining regions are the northwest and southeast quadrants. We first handle the case where \(D\) reaches the left wall and \(E\) the right wall. Here \(B=E\). Write \(U\) for the roles above \(D\) and \(W\) for those below \(B\). Use the four disjoint sets
\[
 \{A\}\cup J(C),\quad \{B\}\cup (L\setminus\{D\}),\quad
 \{C\}\cup X,\quad \{D\}\cup R.
\]
Here \(J(C)\) lies in \(U\) and \(X\) in \(W\). In the first alternative all horizontal routes are pairs ending at \(C\), or the single pair \(DB\). In this last case all vertical routes use \(B\), since \(A\) is absent and \(B\) covers the entire top of the southeast quadrant. Thus \(DB\) cannot be a witness. In the second alternative vertical routes use \(A\), and a horizontal witness avoiding \(A\) must start at \(D\) and go directly to \(C\). The other two cases follow by a half turn. These arguments remain valid when \(U\) or \(W\) is empty.

In the remaining case we may assume that \(D\) is absent or does not reach the left wall. Otherwise use \(DC\) as horizontal pair and turn the diagram through \(180^\circ\). In the new coordinates the northwest corner role does not reach the left wall. Start with
\[
         F_1=\{B\}\cup J(C),\quad F_2=\{C\}\cup X,\quad F_3=\{A\}.
\]
Make the following edits in the indicated cases.
\begin{itemize}
\item If \(E\to D\) is vertical, move \(D\) from \(F_1\) to \(F_3\) and include \(J(D)\) in \(F_1\).
\item If \(D\to E\) is horizontal and \(E=B\), move \(D\) from \(F_1\) to \(F_2\) and include \(J(D)\) in \(F_1\).
\item If \(D\to E\) is horizontal and \(E\ne B\), add \(X(E)\) to \(F_3\).
\end{itemize}
The sets are disjoint since proper predecessors of \(D\) end strictly before \(u\), and successors of \(E\) start strictly after \(u\). The fourth set is the remainder.

After \(F_1\), vertical routes go through \(A\). Besides \(A\), their roles lie in the northwest quadrant or consist of \(C\) alone. A route through \(C\) vertically is just \(AC\), unusable since \(A\) is common. A horizontal witness avoiding \(A\) must reach \(C\) or use \(D\to E\). In the unedited predecessor set, reaching \(C\) permits only one other role, and \(D\to E\) loses \(D\). When \(D\) was moved, \(D\to E\) is unavailable or \(E=B\) has been deleted. All horizontal witnesses with at least two possible roles must now pass through \(D\), with at most one role before it. This again leaves too few cycle roles.

After \(F_2\) every horizontal route uses \(A\) with just one partner. The possible bypass \(D\to E\) has lost one endpoint. After \(F_3\) all vertical routes use \(B\) and cannot enter the northwest quadrant, since the only possible transition \(E\to D\) loses \(D\) whenever present. Thus horizontal routes ending at \(C\) have at most one possible cycle role. For the other horizontal routes the passage \(D\to E\) is necessary. A passage through \(B\) is already excluded. Otherwise \(E\) is common and has at most one successor on a remaining route, since \(X(E)\) was removed. Finally after \(F_4\) only \(A\) can start a horizontal route, and a route starting there cannot use \(C\) since the pair \(AC\) is vertical. The only possible end is \(B\). This finishes this case.

\paragraph{The diagonal case with \(c_1<1\).}
Use \(F_1=\{B\}\cup L\), \(F_2=\{C\}\cup X\). If \(D\) exists, exclude it from \(L\) in this construction. Put \(D\) in \(F_2\) if \(D\to B\) is horizontal and otherwise in \(F_3\). Take \(F_4\) to consist of \(R\) and all remaining roles above \(A\) ending at or before \(u\), excluding \(D\). Put all still unassigned roles into \(F_3\), including \(A\).

After \(F_1\) every vertical route uses \(A\). The pair \(AC\) cannot be a vertical witness. No other vertical route through \(A\) can enter the strip to the right of \(C\), since \(c_1>u\), or the region below \(C\) to the right of \(A\). Horizontal witnesses must avoid \(A\), hence start at the spared \(D\) if it reaches the left wall. After \(D\) they are to the right of \(u\), leaving at most one possible cycle role.

After \(F_2\) all horizontal routes use \(A\) with just one partner. The only possible bypass \(D\to E\) has lost \(E\in X\) or, when \(E=B\), has lost \(D\). After \(F_4\) all horizontal routes end at \(B\). Thus vertical witnesses avoid \(B\) and must use \(A\). Horizontal witnesses then avoid \(A\) and cannot reach \(B\) through \(C\), because \(c_1>u\). They must reach \(B\) through its unique possible predecessor other than \(A\), namely \(D\) when \(b_1=v\) and \(D\to B\) is present. Both \(B\) and \(D\) are common. Only left-wall starts are available before \(D\), too few for a cycle.

After \(F_3\) vertical routes use \(B\). Horizontal witnesses must avoid \(B\), and the passage \(D\to E\) has lost \(D\) or uses \(B\). Hence horizontal witnesses use \(C\). Vertical witnesses avoiding \(C\) cannot reach the northwest region, since the only possible transition \(E\to D\) loses \(D\) whenever present. After \(C\), the only surviving roles starting at or beyond \(c_1>u\) are terminal right-wall roles. This leaves at most one possible cycle role. We have constructed four disjoint sufficient deletions in all cases, completing the proof of Theorem~\ref{G:th:short}. \hfill\(\square\)

\section{Coordinate comparisons and turning angles}\label{app:angles}
\begin{lemma}[One horizontal orientation]\label{G:lem:winding}
Use the full-junction convention. On a surviving set, suppose rank constraints on the horizontal axis are imposed only along horizontal contact arcs and all point east. For any selected vertical contacts use the following rank rule on a list made monotone in the actual top and bottom coordinates of every role. At a vertical contact from \(i\) below to \(j\) above, add a rank arc from \(i\) to \(j\) if the top of \(i\) and the bottom of \(j\) both increase, and from \(j\) to \(i\) if both decrease. Add neither if a coordinate is constant or the trends differ. The resulting directed graph is acyclic. The same holds after reflection or exchange of the axes.
\end{lemma}
\begin{proof}
A directed path cannot change from north to south at a role. Both the entering and leaving contacts would use its bottom, requiring opposite trends there. The same excludes a change from south to north.

Suppose a simple directed cycle exists. Draw its contacts as in Lemma~\ref{G:lem:cross}, including the same slanted segments at a diagonal passage. At each port extend the passage a short distance into its shrunken rectangle normally to the side and join the two inner endpoints by a straight segment. Take these equal extensions sufficiently short that the ports are away from the adjacent corners by more than twice that distance. The resulting three-segment connection is simple inside the role. At a turn its middle segment points northeast for an east--north pair in either order and southeast for an east--south pair in either order. For a straight-through pair the middle segment has a strictly positive component along the common direction of travel.

The only possible self-crossings are the mixed diagonal passages at full junctions. Indeed the cycle uses a role only once, ordinary passages occupy disjoint contact neighborhoods, and no two diagonals at one point have the same axis. Subdivide the drawing at all crossings, retaining the orientation of every piece. This finite directed plane graph contains a simple directed cycle, drawn as a Jordan polygon.

Give the direction of each directed segment its angle in \((-\pi,\pi)\), with east zero. No segment points due west. At every ordinary bend consecutive angles differ by strictly less than \(\pi\), by the normal extensions and the description of the middle segments. This remains true at a crossing even when the new cycle switches from one passage to the other. In fact, for \(\theta=\arctan 2\), the eastward passage has angle \(\theta\) or \(-\theta\), and the transverse passage has angle obtained by adding or subtracting \(\pi/2\), still in \((-\pi,\pi)\). Thus every signed exterior angle of the polygon is the ordinary difference of its two consecutive direction angles, with no change of branch. Their sum telescopes to zero, contradicting total turning \(\pm2\pi\) for a Jordan polygon.
\end{proof}

\paragraph{Why the coordinate rank rule suffices.}
Assign offset blocks in a topological ordering as in Lemma~\ref{G:lem:order}. Bound each role's vertical extent by the interval from its minimum bottom to its maximum top on its block. This dominates its maximum height. At a contact \(i\to j\) the maximum top of \(i\) is at most the minimum bottom of \(j\). For equal trends this follows by the block order. For opposite trends the adverse values of both coordinates are bounded using the same end of the entire list, and a constant coordinate needs no comparison. Thus vertical routes fit. On horizontal contacts the corresponding coordinate rule uses the right coordinate of the left-hand role and the left coordinate of the right-hand role. It suffices to apply the rule on contacts used by surviving routes, since nonroute separation paths are handled by individual group maxima as before.

\section{More than two middle roles}\label{app:many}
In this and the next appendix a sufficient deletion may also be certified by the coordinate comparisons of Appendix~\ref{app:angles}. Each certification gives a unit-cost layout on the retained roles.
\begin{lemma}[Isolating the three-role routes]\label{lem:isolate}
Assume the opposite-diagonal convention at full junctions and that the shortest horizontal route has length three. Call each middle of a horizontal route of length three a marker. The markers admit a linear ordering and a list of parity requirements between consecutive markers, with at most one requirement for each consecutive pair, with the following property. Any red-blue coloring respecting those requirements extends to all interior roles so that every monochromatic horizontal route has length three. Here the two wall sets are colorless and always available.
\end{lemma}
\begin{proof}
Label nonmarker interiors \(I\) or \(J\), requiring an immediate successor of a left-wall role to be \(I\) and an immediate predecessor of a right-wall role to be \(J\). These demands are compatible. Impose unlike colors on every horizontal contact of types \(I\to J\), \(I\to M\), \(M\to J\), \(M\to M\), where \(M\) denotes any marker. On a monochromatic horizontal route, the first interior role is \(I\) or \(M\), the last is \(J\) or \(M\). If at least two interior roles occur, the first transition to \(J\) or \(M\) after the first role is forbidden. Thus only a single marker can survive on a route.

At each contact abscissa \(x\) the constraints form a bipartite graph between roles ending there and roles starting there. For each nonmarker there is at most one abscissa where it participates. A constraint path between markers with no internal marker therefore requires equal colors when the two markers share a left or a right endpoint, and distinct colors when the right endpoint of one is the left endpoint of the other. These requirements cannot disagree for a fixed pair. Indeed equal left endpoints forbid either right endpoint from equalling that common left endpoint, and likewise at equal right endpoints. A constraint path cannot return to a single marker by opposite sides either, since its two endpoints would then have to coincide.

Choose one horizontal route of length three through each marker. In the drawing of the intersection lemma their portions outside the wall roles are disjoint, since no two horizontal diagonals can cross and their interior roles are distinct. At shared left-wall roles the exits to different markers are ordered by their heights, as those markers share a left coordinate. Connect these to distinct left-wall points in the same order within the shared role. Use the reflected construction at the right. This gives disjoint curves ordered from bottom to top. The three-role curves can be taken disjoint including at tangencies. At positive contacts take distinct ports in the open contact segments, away from their ends. At a corner use the shrunken drawing of Lemma~\ref{G:lem:cross}, which has at most one horizontal passage at any corner. Other horizontal contacts stay out of these corner neighborhoods. Inside each shrunken role a path can be drawn joining its ports without leaving the role. In particular a horizontal contact cannot intersect an unrelated marked curve at a tangency. A constraint path with only nonmarker interiors between its ends cannot cross a third such curve. It uses no wall role, cannot enter the third marker, and uses horizontal contacts only. Hence each induced parity requirement links consecutive markers. We can assign the colors in order and extend within each contact graph component. If two prescribed markers of a component are connected through further markers, consistency follows along the component path by cutting it at those further markers.
\end{proof}

\begin{lemma}[A common wall endpoint]\label{G:lem:commonwall}
Suppose that every shortest horizontal route has length three and every horizontal route of length three starts at one fixed role \(A\). Under the opposite-diagonal convention, four disjoint sufficient deletions exist for the coordinate rank rule.
\end{lemma}
\begin{proof}
Use the two wall sets as the first two deletions. The cases of at most one marker are already proved. Take the bottommost and topmost marked curves in the preceding lemma. Call a nonmarker interior inner if its shrunken role is between the two curves, outer otherwise. Each inner role is to the right of \(A\) in the sense that any horizontal route wholly inside the band must start at \(A\). Indeed along the left wall the band lies inside \(A\). On any horizontal route, delete the initial and final wall roles from its drawing, retaining just the chain from the first interior role to the last. This chain cannot go from one side of a boundary curve to the other without visiting its marker. Indeed every contact of the chain is horizontal, tangencies have already been separated, and none of its roles can be a wall role. A role on the left wall has no horizontal predecessor and a role on the right wall has no horizontal successor, by positivity. Thus sharing a wall role can only affect the start or end of the drawing and cannot connect an outer interior to an inner one. Moreover a route with its first interior strictly inside the band must start at \(A\). A different initial wall role lies outside the band and its first contact cannot enter the band, since it is horizontal and does not use a role of either boundary curve. No inner role can be an immediate horizontal predecessor of one of the boundary markers. Such a predecessor would end at the right side of \(A\) and would lie to its left at a height between two exits from \(A\), which is impossible by disjoint interiors.

Color every inner role and every marker by the monotone trend of its actual right endpoint, breaking constant ties freely. For outer roles use the preceding constraint construction with the boundary markers precolored. No constraint path in an outer region can reach both boundary markers. The same separation argument shows that it cannot meet any other marker. Thus this extension exists. A surviving monochromatic horizontal route has no outer interior. A route entirely on the outer side avoiding a boundary marker is forbidden by the constraints. If it uses the boundary marker, a nonempty prefix or suffix on its outer side requires a forbidden transition in just the same way. All surviving horizontal routes start at \(A\), and all horizontal rank arcs after \(A\) point in one direction in each color.

Use the coordinate rank rule on the horizontal and vertical contacts belonging to surviving routes. No directed rank cycle can use \(A\). Indeed, a maximal vertical subpath of a cycle runs consistently north or south by the side trends. Its contacts can be completed to a single vertical route by taking the initial and final pieces of the routes supporting its extreme contacts. If the subpath contains \(A\), it also contains a different endpoint incident with a horizontal contact on the cycle. This endpoint lies on a surviving horizontal route, which necessarily contains \(A\). That gives two common roles, a contradiction. A cycle through the left-wall role \(A\) must have such a vertical subpath since a horizontal reversal there is impossible. A cycle avoiding \(A\) is now excluded by the one-orientation lemma. The two interior color classes are therefore the remaining deletions.
\end{proof}

\section{A two-role route in one direction}\label{G:sec:anypair}

\begin{theorem}[A two-role route on either axis]\label{G:th:anypair}
Suppose a diagram with the full-junction convention of Section~\ref{G:sec:diagram} has a two-role route on either axis. After refining the groups and including the columns constructed below, \(P\le 4/3\).
\end{theorem}

Fix the initial choices of separating axes, with one of each kind at every full junction. We prove the theorem by finding four disjoint deletions that admit unit-cost rounding. As in Lemma~\ref{G:lem:signtest}, when a choice uses trends we average the four layouts on each monotone list. We include all coordinates and maxima used below in the bounded collection of functions made monotone. Whenever the choice of a separating axis changes, it changes only at an isolated corner of the diagram and is required to fit the true display. Lemma~\ref{G:lem:coverpaths} still applies because the changed pair already touches on both axes. Grouping by all the specified choices and comparisons takes only a bounded refinement.

Write the given vertical route as \(AC\), from the bottom to the top, and let \(v\) be their common ordinate of contact. The horizontal wall sets \(L,R\) consist of the roles touching the left and right walls, respectively. If a horizontal bar occurs, remove it for one deletion. Every vertical route meets this bar. Unless there is also a horizontal two-role route, the other three deletions can be the two horizontal wall sets and the remaining interiors, excluding the bar from all three. Thus assume there is no horizontal bar. If the initial diagram also has a horizontal two-role route, Theorem~\ref{G:th:short} applies. Hence assume that there is none. We use this reduction before allowing the local changes of axis below. Write \(\ell_i,r_i,b_i,t_i\) for the left, right, bottom and top coordinates of a role \(i\) in the diagram. We specify explicitly when we use true coordinates.

For a role \(i\), let \(X(i)\) be its immediate horizontal successors outside \(R\), \(J(i)\) its immediate horizontal predecessors outside \(L\), and \(Y(i)\) its immediate vertical successors off the top wall. We call these neighbors proper. Write \(X(S)=\bigcup_{i\in S}X(i)\) for a set of roles \(S\). Omit all terms involving an absent role. We call right-wall roles terminals. A middle is the second role of a horizontal route of length three. Except when stated otherwise, we may suppose that there are at least three middles, by distance layers and Lemma~\ref{G:lem:two-middle}. The tie argument in that lemma only needs the prohibition on two horizontal diagonals at one junction.

\begin{center}
\begin{tikzpicture}[x=.36cm,y=.36cm,font=\small]
\foreach \p in {0,10,20,30}{\draw[thick,navy] (\p,0) rectangle ++(8,8);}
\picbox{1.4}{0}{5.2}{3.8}{A}{bluepale}\picbox{3}{3.8}{6.7}{8}{C}{wash}
\picbox{10}{0}{15.3}{3.8}{A}{bluepale}\picbox{13}{3.8}{18}{8}{C}{wash}
\picbox{20}{0}{24}{3.8}{A}{bluepale}\picbox{22}{3.8}{26.6}{8}{C}{wash}
\picbox{30}{0}{34}{3.8}{A}{bluepale}\picbox{30}{3.8}{34}{8}{C}{wash}
\draw[brick,densely dashed] (34,0)--(34,8);
\foreach \p/\t in {4/{(a) Interior},14/{(b) Opposite},24/{(c) One corner},34/{(d) Aligned}}
 \node[below] at (\p,-.35) {\t};
\end{tikzpicture}
\parbox{.96\linewidth}{\small\textbf{Where the vertical pair meets the side walls.}
After reflection these are the positions used in the next four subsections. In (c) the upper role may also touch the left wall. If both do, order them by right endpoint and use (d) for equality. The horizontal contact between \(A\) and \(C\) in the drawing represents a vertical route. A contact at a single point requires the separate diagonal tests.}
\end{center}

\begin{center}\small
\begin{tabular}{@{}lp{.36\linewidth}p{.46\linewidth}@{}}
\toprule
Position & What is separated & How the argument finishes\\\midrule
(a) & Proper neighbors on either side & Sweep in both directions. At a junction first check whether the other diagonal has a wall endpoint.\\
(b) & Opposite corners & Delete the corner roles separately. The diagonal case uses the order of the four neighbor sets.\\
(c) & Right edges \(a,d\) & For \(d\le a\) test for a terminal of \(C\). For \(d>a\) select \(AMB\) and distinguish a side contact from a corner at \(B\).\\
(d) & Equal edges \(a=d\) & Inspect vertical continuations, ordered terminals and finally the coloring of the tied groups.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Rounding tests used in the proof.}
Whenever all the remaining horizontal paths contain \(i\), their prefixes before \(i\), the role \(i\), and the suffixes after \(i\) can be examined separately. Every prefix combines with every suffix, and by Lemma~\ref{G:lem:cross} no vertical route meets two parts. More generally the same rule applies if the sum of the three maximum part widths is at most one in each display and no vertical route meets two parts. Here a part width is the sum of the actual widths on a subpath. The proof of Lemma~\ref{G:lem:two-middle} orders disjoint ranges of offsets by the trends of the part maxima and uses a separate rank order within each range. This works whenever the alternating-cycle test succeeds inside each part, using the subpaths for the horizontal test and the full surviving vertical routes for the vertical test. The rule applies also to just two parts.

To see both comparisons explicitly, fix an output block index and a horizontal subpath of one part. The offsets within that part put all its increasing widths before all its decreasing widths. A display in this range therefore bounds the sum of the rounded widths by the part maximum at that display. The displays obtained for different parts can differ. The order of the ranges now puts increasing part maxima before decreasing ones. A single intervening display bounds their sum. Constant maxima can be ignored in this comparison. For roles on no horizontal route put increasing heights before the ranges and decreasing heights after them. All vertical rank constraints are then respected, since a vertical route meets at most one part. The part maxima are among the subset sums recorded in Lemma~\ref{lem:uniform}.

In particular, a chain with terminal exits suffices. This means that from its initial role there is at most one proper continuation at each step, and there may also be direct exits to terminals. Every nontrivial subpath in the family contains the initial role, so this role cannot lie on a vertical witness by Lemma~\ref{G:lem:common}. Discard paths exiting immediately and repeat. Adding singleton subpaths has no effect. We also use the vertical and reflected versions. Two chains in two different deletions can be enforced by the sweep in Appendix~\ref{G:sec:positive}. At each right endpoint, in increasing order, delete all requested proper successors for the requesting chain, apart from common requests. For tied endpoints there are at most two common requests and we let each chain retain at most one, different for the two chains. These requests cause no conflict with later choices, which are strictly farther right. We check any previously assigned neighbors explicitly.

\begin{lemma}[The junction convention for coordinate ranks]\label{G:lem:windextended}
Lemma~\ref{G:lem:winding} still holds when both diagonals at a junction have the same separating axis. Lemma~\ref{G:lem:commonwall} needs only that no junction have two horizontal diagonals.
\end{lemma}
\begin{proof}
On the tuple of block endpoints in Lemma~\ref{lem:uniform}, omit a vertical rank constraint from a lower role \(i\) and an upper role \(j\) if \(\max t_i\le\min b_j\) over the true coordinates of the tuple. Both extrema agree with those of the underlying list by monotonicity. This comparison uses the coordinate values themselves. The two sides can then be rounded independently. Suppose the southwest, southeast, northwest and northeast quadrants have roles \(I,J,K,N\), respectively. If the vertical rank arcs on the diagonals were \(I\to N\) north and \(K\to J\) south, their trends would make \(t_I,b_N\) increasing and \(t_J,b_K\) decreasing. The ordinary side contacts give
\(\max t_I\le\min b_K\) and \(\max t_J\le\min b_N\), using the appropriate common end of the list in each inequality. Retention of both arcs would imply
\[
  \min b_N<\max t_I\le\min b_K<\max t_J\le\min b_N.
\]
Reflection handles the other choice. Thus two crossing vertical rank arcs have the same vertical direction. Both angles then belong to \((0,\pi)\) or both to \((-\pi,0)\), and a switch between them preserves the angle argument of Lemma~\ref{G:lem:winding}. The same holds for two eastward horizontal arcs, with angles in \((-\pi/2,\pi/2)\). The ordering of horizontal curves and the coloring in Lemma~\ref{G:lem:commonwall} only require absence of two horizontal diagonals. Apply the extended winding argument to its final rank test.
\end{proof}

\subsection{Neither endpoint on a vertical wall}

First let the horizontal projections of \(A,C\) have positive overlap. Every horizontal route goes through \(A\) or \(C\). Take \(L,R\) for the first two deletions. The other two contain \(A,C\), respectively. Sweep simultaneously from the retained role in each of these deletions, both to the left and to the right, deleting only proper neighbors. The two sides of the sweep are disjoint because \(\max(\ell_A,\ell_C)<\min(r_A,r_C)\). Every remaining horizontal route has a common role with chains and terminal exits on both sides, so the preceding test applies.

\begin{center}
\begin{tikzpicture}[x=.43cm,y=.43cm,font=\small]
\draw[navy] (0,0) rectangle (9,7);
\picbox{1.1}{0}{4.2}{3.4}{A}{bluepale}
\picbox{4.2}{3.4}{7.3}{7}{C}{wash}
\picbox{1.6}{3.4}{4.2}{5.3}{D}{sand}
\picbox{4.2}{1.1}{6.6}{3.4}{E}{sand}
\draw[->,teal,very thick] (3.68,2.88)--(4.72,3.92);
\draw[->,brick,very thick] (3.68,3.92)--(4.72,2.88);
\draw[navy] (11,0) rectangle (20,7);
\picbox{12.1}{0}{15.2}{3.4}{A}{bluepale}
\picbox{15.2}{3.4}{18.3}{7}{C}{wash}
\picbox{11}{3.4}{15.2}{5.3}{D}{sand}
\picbox{15.2}{1.1}{17.6}{3.4}{E}{sand}
\draw[->,teal,very thick] (14.68,2.88)--(15.72,3.92);
\draw[->,brick,very thick] (14.68,3.92)--(15.72,2.88);
\draw[navy] (22,0) rectangle (31,7);
\picbox{22}{0}{26.2}{3.4}{A}{bluepale}
\picbox{26.2}{3.4}{31}{7}{C}{wash}
\picbox{23.6}{3.4}{26.2}{5.3}{D}{sand}
\picbox{26.2}{1.1}{28.6}{3.4}{E}{sand}
\draw[->,teal,very thick] (25.68,2.88)--(26.72,3.92);
\draw[->,brick,very thick] (25.68,3.92)--(26.72,2.88);
\node[below] at (4.5,-.35) {Both neighbors interior};
\node[below] at (15.5,-.35) {\(D\) on the left wall};
\node[below] at (26.5,-.35) {Opposite corners};
\end{tikzpicture}
\parbox{.96\linewidth}{\small\textbf{A contact at \((a,v)\).} The green passage is \(A\to C\). A horizontal route avoiding both roles has to use the other diagonal \(D\to E\), drawn in orange. The last panel belongs to the opposite-corner case.}
\end{center}

For a corner contact, reflect so that \(A\) is southwest and \(C\) northeast of the junction \((a,v)\), where \(a=r_A=\ell_C\). Call the northwest and southeast roles there \(D,E\), respectively, when present. A horizontal route avoiding \(A,C\) must use \(D\to E\) horizontally by Lemma~\ref{G:lem:cross}. If this passage is unavailable, or both \(D,E\) are off the vertical walls, again use \(L,R\) and take
\[
  \{A\}\cup J(C)\cup X(C),\qquad \{C\}\cup J(A)\cup X(A).
\]
The neighbor sets are disjoint since \(r_A=\ell_C\) and all widths are positive. In the case of a passage, \(D\) is removed by the first displayed set and \(E\) by the second. The retained common role now has only wall neighbors.

If a passage has a wall endpoint, a half turn makes \(D\in L\), \(E\notin R\), since a horizontal pair is excluded. Use the opposite-axis convention at all full junctions, keeping the indicated passage. Write \(R_A\) for the terminals reached directly from \(A\). Each such role begins at \(a\), lies below \(E\), and can have only \(A\) as a horizontal predecessor. Indeed \(A\) fills the region immediately to the left of \(a\) below \(v\), and \(E\) has positive height. Start with
\[
 L,\qquad R\setminus R_A,\qquad
 F_A=\{A,E\}\cup J(C),\qquad F_C=\{C\}\cup R_A\cup(X(A)\setminus\{E\}).
\]
For \(F_A,F_C\) sweep rightward from \(C,E\), respectively. All new proper choices start strictly after \(a\). Divide the roles outside \(L\) ending at or before \(\ell_A\) between the second deletion and \(F_C\) by the monotone trend of their true left coordinate, breaking constant ties freely. These roles have not been used yet.

After \(F_A\) every horizontal route has just one role before \(C\) and a chain with terminal exits after it. After the second deletion all horizontal routes end with \(A\) and a terminal in \(R_A\). After \(F_C\) all horizontal routes go through \(E\), with a prefix consisting of \(D\) alone or a path ending at \(A\), followed after \(E\) by a chain with terminal exits.

We give the rank argument for the last two descriptions. Use the coordinate rule of Lemma~\ref{G:lem:winding} on contacts of the surviving routes. In a directed cycle a maximal horizontal or vertical run has consistent direction, since a reversal at a side would require opposite trends of that side. The run is contained in a surviving route, by concatenating its contacts and extending at the ends. At a role common to all horizontal routes a cycle cannot turn, by Lemma~\ref{G:lem:cross}. Nor can it pass straight through horizontally, since no vertical run can join a prefix role to a suffix role, and the common role cannot be used twice on a simple cycle. Thus any cycle uses horizontal contacts on just one side of the common role. In a chain with terminal exits, successively remove the first role by this same argument, ignoring singleton paths. For the prefixes ending at \(A\), there is no turn at \(A\) since all nonsingleton prefixes use it, and there is no straight passage through it inside a prefix. All remaining horizontal rank arcs there point in just one direction because the second role of the contact lies outside \(L\), ends at or before \(\ell_A\), and has the retained trend. Lemma~\ref{G:lem:winding} excludes the cycle. This argument covers a free diagonal \(AC\) irrespective of the order of the true right sides of \(A,D\).

\subsection{Opposite corners}

Let \(A\) touch the left wall and \(C\) the right wall. For positive overlap, deleting \(A\) leaves \(C\) common to every route on either axis. In fact a vertical route avoiding \(A\) must stay to its right until height \(v\), where \(C\) extends strictly left of \(r_A\). A half turn gives the same conclusion for deletion of \(C\). The other deletions are \((L\cup R)\setminus\{A,C\}\) and all roles outside \(L\cup R\). The first would require a horizontal route through both \(A,C\), and the second would require a horizontal pair.

In the corner case use \(a,D,E\) as above. With four roles present take \(D\to E\) horizontally. If their true horizontal projections overlap, then in true coordinates \(r_A\le\ell_E<r_D\le\ell_C\). Choose \(AC\) horizontally and \(ED\) vertically instead and transpose the argument. In either orientation a second short route on the other axis already suffices. Now use
\[
 (L\setminus\{A\})\cup X(A),\quad (R\setminus\{C\})\cup J(C),\quad
 \{A\}\cup X(E),\quad\{C\}\cup J(D).
\]

\auditrow{Separation of the four sets}
Among off-wall roles, \(J(D)\) ends strictly before \(a\), \(J(C)\) ends at \(a\), \(X(A)\) starts at \(a\) and \(X(E)\) starts strictly after \(a\). These four descriptions are pairwise incompatible because widths are positive. Proper neighbors cannot be in the remaining wall parts. For instance a successor of \(A\) is outside \(R\) by definition and has left coordinate \(a>0\). The same reasoning applies to the other three sets. The four wall parts themselves partition \(L\cup R\).
The first two destroy every horizontal route. After the third deletion, every vertical route contains \(C\), since the only passage from the region right of \(A\) into the region left of \(C\) would be \(E\to D\) vertically. Thus any horizontal witness uses \(D\to E\) and has no available cycle role before \(E\). After \(E\) it has at most one role, so every witness would use \(E\), which is impossible by Lemma~\ref{G:lem:common}. The fourth case is symmetric.

\subsection{One corner or a common wall}

Reflect as necessary to write
\[
 A=[0,a]\times[0,v],\qquad C=[c,d]\times[v,1],
 \qquad 0\le c\le a,\quad d<1 .
\]
When both roles touch the left wall, reflect vertically if needed to have \(a\le d\). Keep \(AC\) vertical. At each other corner where both separations are available choose the vertical one, subject to the specific junction rule in the aligned case below. This first change only removes horizontal arcs. Thus every horizontal contact has positive overlap in height in the true displays. In particular two diagonals at one junction cannot both be horizontal, since the two strict overlaps would contradict the vertical order on the two sides. Two vertical diagonals are allowed by Lemma~\ref{G:lem:windextended}.

\begin{center}
\begin{tikzpicture}[x=.48cm,y=.52cm,font=\small]
\foreach \x/\l/\t in {0/1/{\(d<a\)},10/2/{\(d=a\)},20/3/{\(d>a\)}}{
\begin{scope}[xshift=\x*.48cm]
\draw[navy] (0,0) rectangle (8,5.7);
\picbox{0}{0}{4}{2.4}{A}{bluepale}
\picbox{1.5}{2.4}{2+\l}{5.7}{C}{wash}
\draw[brick,densely dashed] (4,2.4)--(4,5.7);
\node[below] at (4,-.14) {\t};
\end{scope}}
\end{tikzpicture}
\parbox{.96\linewidth}{\small\textbf{One corner.} Compare the right edges of \(C\) and \(A\). For \(c>0\), equality belongs to the first construction. With \(c=0\) the shorter lower role has \(a\le d\), and equality is the aligned case in Appendix~\ref{G:sec:pairaligned}.}
\end{center}

\paragraph{The cases \(c>0,\ d\le a\).}
Here \(c<a\). Suppose \(C\) has a terminal neighbor \(B\). Its bottom is at least \(v\), since \(a\ge d\) and \(A\to B\) horizontally is excluded. Delete \(L\setminus\{A\}\) and the terminals below \(B\). No horizontal route remains. A route from \(A\) cannot enter \(B\) or get above it, since \(B\) fills the strip from \(d\le a\) to the right wall throughout its height.

As a second deletion take \(B\), the terminals above it, \(J(C)\), and also the southeast role \(E\) at \((a,v)\) when \(d=a\) and \(E\to C\) is vertical. Such an \(E\) is not a terminal, by the absence of a horizontal pair. Every surviving vertical route uses \(A\). Indeed a route avoiding \(A\) starts to the right of its interior. Since \(c<a\), it cannot cross to the left of \(C\) at level \(v\). It could enter \(C\) from this side of \(A\) only at \(d=a\) via the removed \(E\). To the right of \(C\) it cannot cross the strip occupied by \(B\). A horizontal witness thus uses \(C\) with at most one preceding role. A vertical witness avoiding \(C\) must stay to its left above \(A\), again by the missing \(B\), so no role after \(C\) on the horizontal witness is available. The second deletion suffices.

The last two deletions contain \(A,C\), respectively. Sweep from \(C,A\) to the right. The only possible previously assigned proper successor is \(E\), available from \(A\) alone. In this event any common successor would have to be above \(E\) at height \(v\), so is unique and can be deleted for the chain from \(A\). After deleting \(A\) no role before \(C\) is on a vertical route. Such a role lies above \(A\) to the left of \(C\), a region inaccessible from the bottom since \(c<a\). Thus the chain test applies in both deletions.

If \(C\) has no terminal neighbor, all three-role horizontal routes begin at \(A\). Apply Lemmas~\ref{G:lem:commonwall} and~\ref{G:lem:windextended}.

\paragraph{The case \(d>a\).}
First suppose \(c>0\). Every horizontal triple has middle \(C\) or a proper successor of \(A\). Indeed, a triple through \(C\) uses it as an interior role, and one through \(A\) starts there. The only possible bypass is in the diagonal case \(c=a\). Write \(D,E\) for the northwest and southeast roles at \((a,v)\). The bypass uses \(D\to E\). Since \(E\) touches \(A\) along a side, it cannot reach the right wall. It must therefore be the middle of the triple and belongs to \(X(A)\). Outside the diagonal case take \(D,E\) absent. If \(D\) reaches the top, use the positive vertical pair \(AD\) instead. Its top member ends at \(a\), so this reduces to the preceding case or to the aligned case below.

When \(c=0\) the roles \(A,C\) themselves cover the left wall. A triple can start at either of them. In particular its middle need not be a successor of \(A\).

Choose a three-role route \(A M B\) with \(M\ne E\). When \(c>0\) such a choice exists since there are at least three middles. If \(c=0\) and no such choice exists, every horizontal triple starts at \(C\). Apply Lemmas~\ref{G:lem:commonwall} and~\ref{G:lem:windextended} in this case as well.

Write \(e=\ell_B\). For now let the contact of \(M,B\) be positive. The contact \(A,M\) is positive by \(d>a\) and \(M\ne E\). Define
\[
 W=(Y(A)\setminus\{D\})\cup Y(D),\quad
 F_1=\{M,B\}\cup W,\quad F_A=\{A,D\},\quad
 F_C=\{C\}\cup(X(A)\setminus\{M\}).
\]
Here and below omit absent roles, taking \(Y(D)=\varnothing\) when necessary. The fourth deletion \(F_4\) receives all roles left unassigned at the end. Every role in \(W\) is above \(A\), off the top wall and to the left of \(C\), since \(d>a\). After \(F_1\) every vertical route uses \(A\) by the two positive contacts of \(A M B\). It then goes to the top directly or by way of \(D\). This is a chain with terminal exits. After \(F_A\) every horizontal route uses \(C\). No preceding role lies on a surviving vertical route, since such a route would have to enter the region left of \(C\) at height \(v\), impossible by \(c<a\) or the removal of \(D\). After \(F_C\) every horizontal route starts with \(A M\), since any bypass has lost \(E\).

If \(d\ge e\), sweep rightward from \(C,M\) for \(F_A,F_C\), respectively. The previous proper assignments all begin strictly before \(e\). If \(d<e\), let \(S\) be empty unless some member of \(X(C)\) has an arc to \(B\). In that event let \(S\) be all terminals beginning at \(e\) above \(B\), and set
\[
 K=\{i\in X(C): i\text{ has an arc to }B\text{ or to a member of }S\}.
\]
In either event add \(S\), \(X(C)\setminus K\), and \(X(K)\) to \(F_A\), and add \(X(M)\) to \(F_C\). A member of \(K\) runs from \(d\) to \(e\) above \(M\), since they overlap in horizontal projection and the member meets \(C\). If \(K\ne\varnothing\), the true vertical interval of \(B\) spans the gap from \(M\) to a member of \(K\) meeting \(B\). Thus a proper successor of \(M\) cannot meet any member of \(K\) horizontally, as the true horizontal projections of roles starting at \(e\) overlap in positive length and their vertical interiors are disjoint. Also no terminal below \(B\) can meet a member of \(K\). After \(F_A\), the only continuations of \(C\) are now direct terminal exits or \(C P B\) with \(P\in K\). Once \(C\) and its prefix are excluded as cycle roles, a direct terminal exit has only one possible cycle role. All remaining witnesses would contain \(B\), which is impossible. After \(F_C\) all routes have a terminal immediately after \(M\).

Consider \(F_4\). The only surviving terminals are \(B\) and the members of \(S\). No member of \(S\) receives a step from \(X(A)\), since its true bottom is at least the true top of \(B\), which lies strictly above the true bottom of a member of \(K\) meeting \(B\). Any role in \(X(A)\) ending at \(e\) is below that member of \(K\), by their horizontal overlap and the true contact with \(A\). For \(d<e\), no surviving route goes from \(C\) to \(B\) or \(S\), because the relevant members of \(K\) are gone, and the remaining extra successors start at \(e\) or later. For \(d\ge e\) the only possibility from \(C\) is directly to \(B\) when \(d=e\). The remaining routes end at \(B\) via \(A P B\) or via a prefix through \(D\) followed by \(E B\). To see this, the roles in \(W\) lie left of \(C\), all surviving assigned successors to the right of \(M\) start at or beyond \(e\), and if \(d<e\) a step from a member of \(X(A)\) into \(X(C)\) cannot reach the terminal at \(e\) since the relevant members of \(K\) are missing.

No role above \(A\) and to the left of \(C\) is on a surviving vertical route after \(F_4\). Indeed no top-wall role in this region survives, since \(W\) omits such roles and \(D\) does not reach the top. A vertical route through \(A\) can therefore only be \(AC\). The terminal \(B\) is common to the horizontal routes and cannot be a cycle role. Any remaining horizontal route using \(C\) has at most one available role other than \(B\). Thus \(C\) is unavailable, ruling out \(A\) as well. This leaves at most one possible cycle role per horizontal route.

\paragraph{Corner contacts of \(M,B\).}

\begin{center}
\begin{tikzpicture}[x=.42cm,y=.42cm,font=\small]
\foreach \x in {0,11,22}{\draw[navy] (\x,0) rectangle ++(9,7);}
\picbox{0}{0}{3}{3.7}{A}{bluepale}\picbox{1.6}{3.7}{5.8}{7}{C}{wash}
\picbox{3}{.8}{6.3}{3.2}{M}{sand}\picbox{6.3}{.5}{9}{2.6}{B}{bluepale}
\picbox{11}{0}{14}{3.7}{A}{bluepale}\picbox{12.6}{3.7}{16.8}{7}{C}{wash}
\picbox{14}{.6}{17.3}{2.2}{M}{sand}\picbox{17.3}{2.2}{20}{4.5}{B}{bluepale}
\picbox{17.3}{.4}{19.4}{2.2}{P}{wash}
\picbox{22}{0}{25}{3.7}{A}{bluepale}\picbox{23.6}{3.7}{27.8}{7}{C}{wash}
\picbox{25}{1.8}{28.3}{3.35}{M}{sand}\picbox{28.3}{.3}{31}{1.8}{B}{bluepale}
\picbox{26}{.3}{28.3}{1.8}{Q}{wash}
\draw[brick,thick,->] (16.9,1.8)--(17.7,2.6);
\draw[brick,thick,->] (27.9,2.2)--(28.7,1.4);
\node[below] at (4.5,-.35){Side contact};
\node[below] at (15.5,-.35){\(M\) below \(B\)};
\node[below] at (26.5,-.35){\(M\) above \(B\)};
\end{tikzpicture}
\parbox{.95\linewidth}{\small\textbf{The last step of \(AMB\).} The last two panels show the possible extra role at the corner. For \(M\) below \(B\) this role is southeast of the contact. For \(M\) above \(B\) it is southwest. An empty quadrant requires no extra role.}
\end{center}

If their contact is a point, a vertical route avoiding \(A,M,B\) must cross on the other diagonal there, by Lemma~\ref{G:lem:cross}. If \(M\) is below \(B\), take the southeast role \(P\) at the junction when present. Its true top is at most the true bottom of \(B\), strictly below the true top of \(M\) by the choice of horizontal separation. If \(P\) reaches the wall, replace \(B\) by \(P\) in the positive-contact construction. Otherwise put \(P\) in \(F_1\) and delete its proper successors for \(F_C\), allowing one extra chain step from \(M\) through \(P\). When \(d\ge e\), simply run the sweep from \(C,P\) after deleting the other proper successors of \(M\) for \(F_C\). There is no conflict at \(d=e\) since \(C\) lies above \(M\), so cannot have a horizontal arc to \(P\). When \(d<e\), no member of \(K\) has such an arc either, for the same reason. All new choices beyond \(P\) start strictly after \(e\).

If \(M\) is above \(B\), there is no member of \(K\) since its bottom would be at least the top of \(M\). Take the southwest role \(Q\) if present. If \(Q\in X(A)\), use \(Q\) in place of \(M\) for a positive last contact. Otherwise put \(Q\) into \(F_1\). This allows an extra route \(A P Q B\) after \(F_4\), with \(P\in X(A)\) below \(M\). Indeed \(Q\) ends at \(e\) and lies below the bottom of \(M\), so neither \(C\) nor a successor of \(C\) can be its horizontal predecessor. It cannot be reached from \(E\) either. Every horizontal witness would now have to contain \(Q\), after ruling out \(A,B\), so no cycle exists. At a missing quadrant no edit is needed in either case.

\subsection{Two aligned roles on the same wall}\label{G:sec:pairaligned}
It remains to consider \(c=0,\ d=a\). At the junction \((a,v)\) choose one diagonal on each axis if the four roles there are present. This is feasible by the full-junction argument. A new horizontal diagonal here cannot create a two-role route. Its right-hand role also has positive side contact with the other left-wall role, which would already give such a route. All horizontal contacts strictly to the right of that junction still have positive overlap in height in the true displays. Put \(X_A=X(A)\), \(X_C=X(C)\). There is at most one common member \(U\), by the order of the vertical intervals and the diagonal choice. The exclusive members of \(X_A\) are below the exclusive members of \(X_C\), with \(U\) in between if present. Here exclusive means different from \(U\). Every role starting at \(a\) is in \(X_A\cup X_C\). The exclusive members have positive contact with their respective corner roles.

We use a simple separation fact. For any middle \(T\) and terminal \(B'\) reached from it, draw the horizontal curve \(T B'\) in the strip right of \(a\) as in Lemma~\ref{G:lem:cross}. It runs from the left to the right side of the strip. A horizontal path above it cannot reach a terminal strictly below \(B'\) unless it uses \(T\) or \(B'\). Indeed a crossing would require two horizontal diagonals. In particular terminal choices of different middles respect their vertical order. Vertical paths starting above this curve cannot cross to its lower side, since every crossing is from below to above. The same applies to a single contact drawn as a portion of such a path, even if it is not on a complete route. All these statements concern paths with no shared role at the putative crossing.

\begin{center}
\begin{minipage}{.42\linewidth}\centering
\begin{tikzpicture}[x=.46cm,y=.46cm,font=\small]
\draw[navy] (0,0) rectangle (12,9);
\picbox{0}{0}{3.7}{4.5}{A}{bluepale}
\picbox{0}{4.5}{3.7}{9}{C}{wash}
\picbox{3.7}{.3}{7.3}{1.6}{M}{bluepale}\picbox{7.3}{.4}{12}{1.55}{B}{bluepale}
\picbox{3.7}{2.2}{8.25}{3.55}{T}{bluepale}\picbox{8.25}{2.1}{12}{3.5}{B'}{bluepale}
\picbox{3.7}{4.1}{7.55}{5.55}{U}{sand}
\picbox{3.7}{6.3}{6.4}{8.2}{N}{wash}
\draw[thick,brick,->] (3.72,2.42)--(8.15,2.43)--(11.9,2.4);
\node[below] at (3.7,-.05) {$a$};
\node[left] at (0,4.5) {$v$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.55\linewidth}\small
\textbf{Aligned right edges.} The drawing illustrates the ordered contacts used below. The shared successor \(U\) need not exist. Here \(M,T\) belong only to \(X_A\), whereas \(N\) belongs only to \(X_C\). The curve \(TB'\) separates proper successors of \(M\) from those of \(U\). The vertical chain test is made first, in both orientations.

\smallskip
If this type of ordered pair cannot be chosen, test for a higher terminal of the common middle. The last case has just one middle or just one terminal in each nonempty group.
\end{minipage}
\end{center}

\paragraph{Vertical continuations at the wall.}
Starting with \(K_0=A\), proceed upward to the member of \(Y(K_i)\cap X_C\) whenever present. It is unique, since both its left and bottom coordinates are fixed. Every further chain role begins at \(a\), is exclusive to \(C\), and is above \(U\) if \(U\) exists. If \(K_1\) exists, only \(AC\) enters \(C\) vertically, since the opposite diagonal passage at \((a,v)\), when present, is horizontal. Apply the same construction also after interchanging top and bottom. First handle a proper vertical successor \(B\in R\) of some chain role \(K\) in either orientation.

Write \(k=r_K\) and \(r=\ell_B\). We have \(K\ne A\), since a terminal starting at \(a\) would give a horizontal pair. Thus \(a<r\le k\), and \(B\) starts at the top of \(K\). No element of \(X_A\) can precede \(B\) horizontally. To do so it would run from \(a\) to \(r\) below \(K\) and also have to reach the height of the top of \(K\).

If \(J(B)\cap X_C=\varnothing\), begin with
\[
  \{K,B\},\qquad (R\setminus\{B\})\cup J(B),\qquad
  \{C\}\cup (X_A\setminus\{U\}),\qquad
  \{A\}\cup (X_C\setminus\{K\}).
\]
For \(r<k\) the first deletion leaves only \(AC\) vertically. In fact \(C,K,B\) connect the two vertical walls by positive contacts, so any surviving vertical route uses \(C\). The second deletion kills all horizontal routes. If \(r=k\), the only possible vertical bypass between \(K,B\) uses the southeast role and the northwest role \(D\) there. When that passage exists, move \(D\) from the second deletion to the first, and add \(J(D)\setminus X_C\) to the second. Its remaining horizontal routes can only be \(C P D B\), \(P\in X_C\), since the extra predecessors of \(D\) lie above \(K\) and cannot be reached directly from \(A\). These routes have no alternating cycle by the common role test.

For the third and fourth deletions sweep rightward from \(U,K\), respectively. If \(U\) is absent the third deletion already kills all horizontal routes. A proper successor of \(U\) ending at \(r\) cannot be a predecessor of \(B\), since it lies below \(K\). The same holds for any assigned predecessor of \(D\), which ends even earlier. All such assignments start strictly before \(k\). Thus the initial choices are free, and a tie at \(k\) or a later step imposes no extra restriction. The surviving horizontal routes start at \(A U\) or \(C K\), respectively, with a chain and terminal exits.

If \(J(B)\cap X_C\ne\varnothing\), choose \(M\) in this intersection, preferring positive contact with \(B\). The role \(M\) lies above \(K\). Begin with
\[
 F_1=\{M,B\},\qquad
 F_C=\{C\}\cup(X_A\setminus\{U\}),\qquad
 F_A=\{A\}\cup(X_C\setminus\{M\}).
\]
The remaining roles go to \(F_4\) after the following steps. If \(M,B\) touch diagonally, \(M\) must be above \(B\), because \(K\) fills the interval from \(a\) to \(r\) immediately below \(B\). Put the southwest role \(Q\) at the contact, if present, into \(F_1\). It lies above \(K\) and cannot start at \(a\), by the preference for positive contact. The route \(C M B\) now implies that \(F_1\) leaves only \(AC\) vertically.

Sweep rightward from \(U,M\) for \(F_C,F_A\), respectively, to give the required chains. When \(r_U=r\) the first proper successor sets can overlap even with \(K\) between \(U\) and \(M\), since contact at a corner is allowed. The sweep handles precisely this situation. No previously assigned role can be a proper successor of either starting role, since \(Q\), if present, lies above \(K\) and ends at \(r\). After \(F_4\) only \(B\) remains as a terminal. Any proper successor of \(U\) ending at or before \(r\) lies below \(K\), so cannot reach \(B\) or \(Q\). If \(r_U<r\), the sweep for \(U\) stops at its first step, since the other chain starts at \(r\). Otherwise all its assignments start at or beyond \(r\). Thus the only possible routes are \(C P B\) and \(C P Q B\), \(P\in X_C\). After excluding \(C,B\), every witness would contain \(Q\), which finishes this case.

\paragraph{Two ordered contacts.}
From now on neither orientation has a proper vertical exit to a terminal. Set \(W=\bigcup_i(Y(K_i)\setminus X_C)\). After deleting \(W\), all vertical routes through \(A\) follow the chain with possible terminal exits. Each member of \(W\) has bottom strictly above \(v\) and starts strictly to the right of \(a\). Indeed, a proper step out of \(A\), other than along the wall to \(C\), could only go to \(K_1\). Thus \(W\) is disjoint from \(X_A,X_C\), and from \(X(U)\) when \(U\) is present, since in that case \(U\) lies below \(K_1\). Every member of \(W\) lies above each separating curve from a middle in \(X_A\). The chain begins above that middle and each vertical step stays above its curve.

Suppose two exclusive middles \(M,T\) in \(X_A\), in order from below, have different terminals \(B,B'\), respectively. We may use either orientation of the square to find this situation. Then \(B\) lies below \(B'\). For a positive contact of \(M,B\), use
\[
\begin{aligned}
 F_1&=\{M,B\}\cup W,\\
 F_A&=\{A\}\cup (X_C\setminus\{U\})\cup X(U),\\
 F_C&=\{C\}\cup (X_A\setminus\{M\})\cup X(M),
\end{aligned}
\]

\auditrow{Checking the partition}
The wall roles \(A,C\) are different, \(B\) is a terminal and the other named sets contain only proper roles. At \(a\) the two neighbor sets have at most \(U\) in common. It is omitted from \(F_A\), and \(M\), already placed in \(F_1\), is omitted from \(F_C\). The later sets \(X(M)\) and \(X(U)\) begin strictly to the right of \(a\). The first lies below \(TB'\), the second above it. The earlier separation of \(W\) places it above that curve and outside \(X(U)\). These statements also hold with all terms involving an absent \(U\) omitted. No role is used twice, and \(F_4\) is defined by the complement.
The proper successors of \(M\) lie below the curve \(T B'\), while those of \(U\) lie above. Thus all choices are disjoint. After \(F_1\) the positive contacts on \(A M B\) force every surviving vertical route through \(A\), and the chain test applies. After \(F_A,F_C\) all horizontal routes start at \(C U,A M\), respectively, with at most a terminal exit. If \(U\) is absent the first of these families is empty. After \(F_4\) only \(B\) is a terminal. The members of \(X(M)\) begin at \(\ell_B\) and the upper roles cannot reach \(B\) across \(T B'\). Thus all horizontal routes have the form \(A P B\). The common role test proves sufficiency.

For diagonal \(M,B\), apply the same edits as in the preceding subsection. In the southeast case replace \(B\) by a terminal there, or move the proper southeast role from \(F_C\) to \(F_1\) and add its proper successors to \(F_C\). These choices remain below \(T B'\) and the new successors start after \(\ell_B\). In the southwest case use the southwest role as \(M\) when possible, and otherwise add it to \(F_1\). Its only effect after \(F_4\) can be an extra route \(A P Q B\) through that southwest role \(Q\). Again a missing quadrant requires no edit.

\paragraph{A common middle with a higher terminal.}
In each exclusive group there is now at most one middle or all its middles share a single terminal. Reflect so that the true right side of \(A\) is at least that of \(C\), refining the groups if necessary. We will use the following observation. Suppose every surviving horizontal suffix after \(C\) also occurs after \(A\), and both \(A,C\) are present. We can bound the width of the first role in every route by the true right side of \(A\). For this deletion alone choose a horizontal arc from \(C\) to the southeast role at \((a,v)\) when present. Its true left side is at least the true right side of \(A\), hence also of \(C\). This adds no new suffix to the union, since that role was already a successor of \(A\). It removes the only possible vertical entry into \(C\) other than from \(A\). Thus \(AC\) is the only vertical route through \(C\). No vertical route through \(A\) can contain an active suffix role by Lemma~\ref{G:lem:cross}. Thus the first role and the suffix can be treated as separate parts. This local change can give two horizontal diagonals. It is made only after ordering the curves. The intersection test for one curve of each kind remains valid, as observed after Lemma~\ref{G:lem:cross}.

Suppose \(U\) has a terminal \(B'\) strictly above a terminal \(B\) of an exclusive lower middle \(M\). Use the ordered construction with \(T=U\) and curve \(U B'\). Put \(e=\ell_B\), \(f=r_U\). The proof for \(F_1\) is unchanged. For \(F_A,F_C\) sweep from \(U,M\), respectively. With a tie \(e=f\), at most one proper successor can be common, since it must contain the true lower endpoint of \(U\) strictly in its vertical interval. Delete it for \(F_A\), continuing from it for \(F_C\). All additional choices then start strictly beyond \(e\) and are below \(U B'\). If \(e\ne f\) the two chains stop at once.

After \(F_4\) every horizontal route ends at \(B\). Besides a direct step from a member of \(X_A\), a proper successor \(P\) of \(U\) ending at \(e\) may occur just before \(B\) when \(f<e\). No other role can occur there. All members of \(W\) and all first roles strictly above \(U\) are separated from \(B\) by the curve, and successors starting at \(e\) or later cannot reach it. If such a \(P\) also receives a step from a member of \(X_A\) below \(U\), it is unique since it must contain the true lower endpoint of \(U\) strictly inside its vertical interval. Move this \(P\) to \(F_4\) and put \(X(P)\) into \(F_A\). This leaves at most one proper continuation after \(U\) in that deletion. The sets \(X(M)\) and \(X(P)\) are disjoint. Both \(M\) and \(P\) end at \(e>a\), with disjoint open vertical intervals. In the true display \(B\) overlaps each of them strictly in height. Any other common successor would have to overlap both strictly as well. The two successors would then overlap in height and, since they start at the same diagram coordinate, also in width. This is impossible even when the intervening gap in the diagram is zero. The added successors lie below \(U B'\).

In the resulting fourth deletion, \(C\) can continue only via \(U\). The preceding observation separates the first role from all suffixes. The last role is fixed, and after omitting it, every horizontal pair remaining inside a suffix uses \(U\). This proves sufficiency.

In a diagonal southeast edit with a proper southeast role, continue the chain from this role instead of \(M\). If its right endpoint is \(f\), use the sweep from that role and \(U\). Any common continuation is below \(U B'\), hence its further proper successors are disjoint from \(W\). All these choices start strictly after \(e\). In the southwest case, no proper successor of \(U\) ending at \(e\) can reach \(B\), since it would have to cross \(M\) to reach the height of the bottom of \(M\). The earlier extra route \(A P Q B\) has the same proof as before.

\paragraph{Two groups with one middle or one terminal each.}
The lower group now consists of all middles in \(X_A\), including \(U\) when it is a middle. The upper group consists of the exclusive upper middles. Unless the preceding construction applies, each group is empty, has just one middle, or has one terminal for all its middles. Indeed any terminal reached from a lower exclusive middle lies at or below every terminal of \(U\).

Use \(L,R\) as the first two deletions and color the interior roles red and blue for the other two. Call roles starting at \(a\) first roles. Give lower middles red and upper middles blue. Each nonempty group has just one right coordinate for its middles. At each coordinate \(s>a\) which is the right end of middles of at most one color, give every first role ending there that color and every proper continuation starting there the other color. In the absence of middles use either color. This kills every monochromatic extension at that coordinate.

There is at most one tied coordinate \(e\). There let \(T\) be the highest lower middle. Color the first roles ending at \(e\) up through \(T\) red, and those above it blue. If only the upper group is a singleton, use the reflected rule with its middle as the lowest blue role. Give each proper successor at \(e\) the opposite of the color of its possible first predecessors whenever unambiguous. A role receiving both colors must contain the true upper endpoint of \(T\) strictly inside its left side, or the corresponding lower endpoint in the reflected rule. It is therefore unique. If one group has a single middle, give any such ambiguous successor the color of that group, using red in case both are singletons. Among first roles of that color it can follow only the singleton middle, since reaching a role beyond that middle on its own side would require spanning the middle's height, impossible because of its terminal neighbor. Color all further proper continuations with the opposite color, as is already allowed beyond the tie.

In the absence of ambiguity every surviving horizontal route is a triple through a middle of the retained group. For a singleton this is a product of the possible initial and terminal roles. For one terminal and one initial role the common role test applies. For the enlarged lower group with \(U\) the observation separating the first role applies, and the last role is fixed. With a singleton group's extra continuation every route of its color still uses the same middle with a chain and terminal exits on its right. This proves sufficiency in all these cases.

Finally suppose both groups have several middles and an ambiguous proper successor occurs. Let \(B\) be the common lower terminal. Its true top is strictly below the true top of \(T\), since the ambiguous successor spans that height and \(B\) itself meets \(T\). Return to the displayed ordered construction with any exclusive lower middle \(M\) below \(T\) reaching \(B\). If \(U\) exists but is not a middle, put \(U\) into \(F_A\) and \(X(U)\) into \(F_C\) instead of the reverse. Then \(U\) has no continuation there. If \(U\) is a middle it equals \(T\), and no proper successor of \(U\) also touches \(M\) since \(B\) touches both.

The proofs for the first three deletions are unchanged. In the fourth every member of \(W\) is above \(T\) when meeting its open horizontal projection, so none ending at \(e\) can meet \(B\). Nor can a successor of a nonmiddle \(U\) ending at \(e\) meet \(B\), since it lies above \(T\), which spans \([a,e]\). Thus all surviving routes simply go through a lower middle to \(B\). Use the first-role separation if \(U\) is a middle. A diagonal last contact can only have \(M\) below \(B\), since \(T\) also reaches \(B\). The southeast edit applies as before. This completes the proof of Theorem~\ref{G:th:anypair}. \hfill\(\square\)

\clearpage
\section{Reproducing the finite proofs}\label{app:source}
The computations below depend only on the constants of the proof. They are performed once, independently of the instance and of $\eps$. The full source is printed here so that the reader can check both the generation of cases and the acceptance tests.

\paragraph{Geometric computation.}
For each of fourteen wall patterns, \texttt{orders.py} generates the two endpoint orders. The two programs reading these orders serve different purposes. The first, \texttt{contacts.cpp}, constructs the graphs and checks the deletions. The second, \texttt{placements.cpp}, counts placements independently. The driver requires agreement on the first three counts, agreement with every row of the table and zero unresolved cases. The additional generator \texttt{crosscheck.py} checks the orders. In total the calculation counts $116\,521\,825$ placements with multiplicity, of which $115\,861\,009$ are consistent. An unresolved branch would invalidate the verification even if every other count agreed.

The logical steps are distinct. The reduction in the geometric proof places each actual diagram among the tested cases. The test on the graphs only certifies a sufficient condition for that case. Its conclusion is transferred back to the actual roles by the proof of Theorem~\ref{struct}. The independent count checks the enumeration and does not by itself establish the deletion property.

\paragraph{Execution.}
In an empty directory save the following lines as \texttt{extract.py}. Pass the name of this paper's \LaTeX{} source as the argument to \texttt{python3 extract.py}. The script writes the listings as separate files. Then run \texttt{sh verify.sh} in the same directory. It stops on the first failure. Keep Python assertions enabled. One may increase the last argument of each geometric command to use more workers. The reference computation used Python 3.12 and a C++17 compiler invoked as \texttt{g++}. A hooked arrow denotes a continuation on the printed page.
\begin{lstlisting}
from pathlib import Path
import sys
lines = iter(Path(sys.argv[1]).read_text().splitlines())
for line in lines:
    if line.startswith("% FILE "):
        name = line.split()[2]
        assert Path(name).name == name and name.endswith(
            (".py", ".cpp", ".hpp", ".sh"))
        assert next(lines) == chr(92) + "begin{lstlisting}"
        with Path(name).open("x") as out:
            for row in lines:
                if row == chr(92) + "end{lstlisting}":
                    break
                print(row, file=out)
\end{lstlisting}
\par\medskip\noindent\textbf{\texttt{verify.sh}}\par\nopagebreak
\begin{lstlisting}
set -eu
export OPENBLAS_NUM_THREADS=1 OMP_NUM_THREADS=1
python3 -B crosscheck.py 1
python3 -B orders.py 1
\end{lstlisting}
\clearpage
\subsection{Generating and counting the geometric cases}
\par\medskip\noindent\textbf{\texttt{orders.py}}\par\nopagebreak
\begin{lstlisting}
#!/usr/bin/env python3
"""Exhaustive crossing arrays and coordinate orders for six triples."""
from collections import Counter
from itertools import product, combinations_with_replacement
from functools import lru_cache
from pathlib import Path
from subprocess import run, PIPE
import sys
from concurrent.futures import ProcessPoolExecutor
from tempfile import TemporaryDirectory
I = range(3)
COUNTS = Counter()

@lru_cache(None)
def options(first,last,i,pat):
    def ok(w):
        for j in (0,1):
            if w[j]==w[j+1]:
                if w[j]%2:return False
                if first==j+1:pass
                elif last==j+1:pass
                else:return False
        return True
    return [w for w in combinations_with_replacement(range(5),3)
            if tuple(k%2 for k in w)==pat and ok(w)]

def crossing_arrays(reps):
    F=reps
    for parity in product(range(2),repeat=9):
        choices=[options(*F[2:4],i,parity[3*i:3*i+3]) for i in I]+[options(*F[:2],j,parity[j::3]) for j in I]
        for data in product(*choices):
            COUNTS['ordered arrays'] += 1
            if equalities(data,0,reps,check=True):
                COUNTS['checked arrays'] += 1
                yield data


def equalities(data, signs, reps, check=False):
    """Labels 0,...,8 are horizontal and 9,...,17 vertical occurrences.
    Coordinates 4i+0,...,4i+3 are left,bottom,right,top of occurrence i.
    The boundary of the square has the same four coordinates at indices 72:76.
    """
    group = list(range(76))
    labels = list(range(18))

    def merge(a, b):
        old, new = group[b], group[a]
        if old != new:
            for i, t in enumerate(group):
                if t == old:
                    group[i] = new

    def join(u,v):
        x,y=labels[u],labels[v]
        for k in range(18):
            if labels[k]==y:labels[k]=x
        if not check:
            for k in range(4):merge(4*u+k,4*v+k)
    for k,j in enumerate(reps):
        if j==0:continue
        u=9*(k//2)+3*(j-1)+2*(k%2)
        join(u,u+3)
    orig=labels[:]
    for i, j in product(I, repeat=2):
        x, y = data[i][j], data[3+j][i]
        left, low = 3*i+x//2, 9+3*j+y//2
        if x % 2 == 0:
            join(left,low)
        elif not check:
            # At the junction the horizontal passage goes upwards (s=0)
            # or downwards (s=1). The vertical passage uses the other pair.
            s = signs % 2
            signs //= 2
            merge(4*left+3-2*s, 4*low+3)
            merge(4*(left+1)+1+2*s, 4*low+3)
            merge(4*low+2*s, 4*left+2)
            merge(4*(low+1)+2-2*s, 4*left+2)

    if check:
        if len(set(labels[:9]))!=len(set(orig[:9])) or len(set(labels[9:]))!=len(set(orig[9:])):return False
        for i,j in product(I, repeat=2):
            for a,b in product(I, repeat=2):
                if (labels[3*i+a]==labels[9+3*j+b])!=((data[i][j],data[3+j][i])==(2*a,2*b)):return False
        return True

    for t in range(6):
        a, start = t//3, 3*t
        merge(4*start+a, 72+a)
        merge(4*(start+2)+a+2, 74+a)
        for u in (start, start+1):
            merge(4*u+a+2, 4*(u+1)+a)

    return group, labels


def axis_orders(group, axis, labels):
    """Generate the weak orders of the endpoints on one axis by choosing
    the next nonempty level. Include every equality allowed by the inequalities.
    """
    values = sorted(set(group[axis::2]))
    pos = {v: i for i, v in enumerate(values)}
    n = len(values)
    start, end = pos[group[72+axis]], pos[group[74+axis]]
    if start == end:
        return
    lo = [pos[group[4*i+axis]] for i in range(18)]
    hi = [pos[group[4*i+2+axis]] for i in range(18)]
    strict = list(zip(lo, hi))
    weak = [(start, i) for i in range(n)] + [(i, end) for i in range(n)]
    for j in I:
        u = 9*(1-axis)+3*j
        # Ordered disjoint curves. Only an extreme curve can meet its wall.
        for k in range(u, u+3):
            if j > 0 and labels[k]!=labels[k-3]:
                strict.append((start, lo[k]))
            if j < 2 and labels[k]!=labels[k+3]:
                strict.append((hi[k], end))
        # Closed transverse projections meet at every contact.
        for k in (u, u+1):
            weak.extend(((lo[k], hi[k+1]), (lo[k+1], hi[k])))

    for j in (0,1):
        for d in (0,2):
            u=9*(1-axis)+3*j+d
            if labels[u]!=labels[u+3]:
                weak.append((hi[u],lo[u+3]))
    before, required = [0]*n, [0]*n
    for i, j in strict:
        before[j] |= 1 << i
    for i, j in weak:
        required[j] |= 1 << i

    # Propagate weak and strict predecessor relations. This skips
    # impossible orientations before the weak orders are generated.
    for i in range(n):
        required[i] |= before[i]
    for k in range(n):
        for j in range(n):
            if (required[j] >> k) & 1:
                required[j] |= required[k]
                before[j] |= before[k]
                if (before[j] >> k) & 1:
                    before[j] |= required[k]
    if any((before[i] >> i) & 1 for i in range(n)):
        return

    ranks = [0]*n
    def visit(remaining, level):
        if not remaining:
            yield [(ranks[lo[k]], ranks[hi[k]]) for k in range(18)]
            return
        candidates = sum(1 << i for i in range(n)
                         if (remaining >> i) & 1 and not (remaining & before[i]))
        batch = candidates
        while batch:
            rest = remaining ^ batch
            ids = [i for i in range(n) if (batch >> i) & 1]
            if not any(rest & required[i] for i in ids):
                for i in ids:
                    ranks[i] = level
                yield from visit(rest, level+1)
            batch = (batch-1) & candidates

    yield from visit((1 << n)-1, 0)


def emit(r,filename):
 with open(filename,'w') as f:
    def emitline(*args):print(*args,file=f)
    for data in crossing_arrays(r):
        count=sum(x%2 for w in data[:3] for x in w)
        for signs in range(1<<count):
            group,labels=equalities(data,signs,r)
            kept=sorted(set(labels))
            axes=[]
            for a in range(2):
                axes.append([tuple(x for k in kept for x in v[k]) for v in axis_orders(group,a,labels)])
                if not axes[-1]:break
            if not axes[-1]:continue
            ids=[kept.index(k) for k in labels]
            emitline(len(kept),len(axes[0]),len(axes[1]),*ids)
            for v in axes:
                for t in v:emitline(*t)
    emitline(0)


def rotate(rep):
    a,b,c,d=rep
    flip=lambda v: 3-v if v else 0
    return (flip(c),flip(d),b,a)

def reflect(rep):
    a,b,c,d=rep
    flip=lambda v: 3-v if v else 0
    return (b,a,flip(c),flip(d))

def orbit(rep):
    for _ in range(4):
        yield rep
        yield reflect(rep)
        rep=rotate(rep)

reps=sorted({min(orbit(x)) for x in product(range(3),repeat=4)})
assert len(reps)==15 and reps[10]==(0,1,2,2) and reps[6]==(0,1,1,1)
# An axis with two fixed pairs can repeat either of its classes. When
# the other axis has one repetition, choose 0111 instead of 0122.
active=[i for i in range(len(reps)) if i!=10]

# order arrays, placements, consistent placements, junction splits,
# gate branches, extra-tile branches, unresolved
expected = {
    0: (171, 47603, 47603, 73, 0, 0, 0),
    1: (242, 466144, 466144, 360, 21, 6, 0),
    2: (384, 2205384, 2205384, 1600, 244, 8, 0),
    3: (165, 835800, 835800, 1022, 30, 0, 0),
    4: (218, 2252856, 2252856, 4196, 1274, 22, 0),
    5: (271, 2083150, 2083150, 1699, 423, 49, 0),
    6: (270, 7236844, 7236844, 44525, 31890, 238, 0),
    7: (184, 2311190, 2311190, 6988, 2830, 64, 0),
    8: (381, 38137064, 37890932, 398936, 392740, 620, 0),
    9: (224, 56393360, 56007200, 41576, 29252, 136, 0),
    11: (296, 162384, 162384, 14212, 616, 32, 0),
    12: (205, 701310, 694098, 13304, 3441, 71, 0),
    13: (150, 2420320, 2399008, 3616, 1914, 64, 0),
    14: (99, 1268416, 1268416, 2513, 1185, 64, 0),
}
def check_one(arg):
    i,folder=arg
    path=folder/('orders'+str(i))
    emit(reps[i],path)
    with path.open() as f:
        out=run([str(folder/'contacts')],stdin=f,stdout=PIPE,check=True)
    with path.open() as f:
        second=run([str(folder/'placements')],stdin=f,stdout=PIPE,check=True)
    path.unlink()
    got=tuple(map(int,out.stdout.split()))
    assert tuple(map(int,second.stdout.split()))==got[:3]
    assert len(got)==7 and got[-1]==0
    print(i,''.join(map(str,reps[i])),*got,flush=True)
    assert got==expected[i],(got,expected[i])
    return i,got

if __name__=='__main__':
    if not __debug__: raise RuntimeError("Enable assertions.")
    workers=int(sys.argv[1]) if len(sys.argv)>1 else 1
    here=Path(__file__).resolve().parent
    with TemporaryDirectory() as tmp:
        folder=Path(tmp)
        run(['g++','-std=c++17','-O3',str(here/'contacts.cpp'),'-o',str(folder/'contacts')],check=True)
        run(['g++','-std=c++17','-O3',str(here/'placements.cpp'),'-o',str(folder/'placements')],check=True)
        order=[8,9,6]+[i for i in active if i not in (8,9,6)]
        with ProcessPoolExecutor(max_workers=workers) as pool:
            result=dict(pool.map(check_one,[(i,folder) for i in order]))
        assert sorted(result)==active
        print("Totals",*(sum(row[j] for row in result.values()) for j in range(7)))
        print("All 14 endpoint patterns verified. Independent placement counts agree.")
\end{lstlisting}
\par\medskip\noindent\textbf{\texttt{crosscheck.py}}\par\nopagebreak
\begin{lstlisting}
#!/usr/bin/env python3
"""Independent generation of the crossing data and full weak orders.

The alternate algorithm chooses a cell at a time, encodes the two
diagonal directions geometrically, then inserts one endpoint variable at
a time in all compatible gaps and equality classes. At most one array's
orders are stored in memory. This does not invoke the C++ search.
"""
from itertools import product
from concurrent.futures import ProcessPoolExecutor
from collections import defaultdict
import sys
import orders

def names(pattern):
    def index(a,i,k):
        if k!=1 and i>0 and pattern[2*a+k//2]==i:
            i-=1
        return 9*a+3*i+k
    return [index(*q) for q in product(range(2),range(3),range(3))]

def arrays(pattern):
    ids=names(pattern)
    cells=[]
    pairs=[(i,j) for i in range(5) for j in range(5) if (i+j)%2==0]
    options=[]
    for r,s in product(range(3),repeat=2):
        ok=[]
        for i,j in pairs:
            if i%2==0:
                u=ids[3*r+i//2];v=ids[9+3*s+j//2]
                # A shared end would touch a wall. It must also occur on
                # the extreme curve of the other family.
                if i!=2 and v!=ids[9+3*(i//2)+j//2]:continue
                if j!=2 and u!=ids[3*(j//2)+i//2]:continue
            ok.append((i,j))
        options.append(ok)
    def visit(h,v):
        r,s=divmod(len(cells),3)
        if r==3:
            # At an even crossing each shared occurrence is prescribed.
            for k,(i,j) in enumerate(cells):
                row,col=divmod(k,3)
                for pos in range(3):
                    other=h.get(ids[3*row+pos])
                    if other is None:continue
                    for vert in range(3):
                        if other==ids[9+3*col+vert] and (i,j)!=(2*pos,2*vert):return
            w=tuple(tuple(cells[3*a+b][0] for b in range(3)) for a in range(3))
            w+=tuple(tuple(cells[3*a+b][1] for a in range(3)) for b in range(3))
            yield w
            return
        for i,j in options[len(cells)]:
            if s and (cells[-1][0]>i or (i%2 and cells[-1][0]==i)):continue
            if r and (cells[-3][1]>j or (j%2 and cells[-3][1]==j)):continue
            if i%2:
                cells.append((i,j))
                yield from visit(h,v)
            else:
                u=ids[3*r+i//2];z=ids[9+3*s+j//2]
                if h.get(u,z)!=z or v.get(z,u)!=u:continue
                cells.append((i,j))
                yield from visit({**h,u:z},{**v,z:u})
            cells.pop()
    yield from visit({},{})

def constraints(pattern,w,signs):
    ids=names(pattern)
    diagonals=[]
    for r,s in product(range(3),repeat=2):
        a,b=w[r][s],w[s+3][r]
        h,v=3*r+a//2,9+3*s+b//2
        if a%2:
            # Order the four occurrences SW, SE, NW, NE.
            if signs%2:diagonals.append((v,h+1,h,v+1))
            else:diagonals.append((h,v,v+1,h+1))
            signs//=2
        else:
            ids=[ids[h] if t==ids[v] else t for t in ids]
    return ids,diagonals

def orders_of_axis(ids,junctions,d):
    # Indices 0,1 are walls. All coordinates here are separate nodes
    # initially. Weak cycles will identify equal coordinates.
    uniq=sorted(set(ids));m=len(uniq)
    n=2+2*m
    l=[2+2*uniq.index(t) for t in ids];r=[v+1 for v in l]
    need=[1<<i for i in range(n)]
    strict=[]
    def le(i,j):need[j]|=1<<i
    def lt(i,j):
        le(i,j);strict.append((i,j))
    def eq(i,j):
        le(i,j);le(j,i)
    for i in range(2,n,2):
        le(0,i);lt(i,i+1);le(i+1,1)
    for a in range(0,18,3):
        if a//9==d:
            eq(l[a],0);eq(r[a+2],1);eq(r[a],l[a+1]);eq(r[a+1],l[a+2])
        else:
            for i in (a,a+1):
                le(l[i],r[i+1]);le(l[i+1],r[i])
            offset=9*(1-d)
            for i in range(a,a+3):
                if ids[i] not in ids[offset:offset+3]:lt(0,l[i])
                if ids[i] not in ids[offset+6:offset+9]:lt(r[i],1)
            if a>offset:
                for i in (a,a+2):
                    if ids[i-3]!=ids[i]:le(r[i-3],l[i])
    for sw,se,nw,ne in junctions:
        opposite=([sw,nw],[se,ne]) if d==0 else ([sw,se],[nw,ne])
        for a,b in product(*opposite):eq(r[a],l[b])
    for k in range(n):
        for i in range(n):
            if need[i]>>k&1:need[i]|=need[k]
    if any(need[i]>>j&1 for i,j in strict):return
    # Identify nodes with equal weak predecessor sets.
    blocks=sorted(set(need),key=lambda s:(s.bit_count(),s))
    k=len(blocks)
    node=[blocks.index(a) for a in need]
    assert node[0]==0 and node[1]==k-1
    low=[]
    for a in range(k):
        inc=[]
        for b in range(a):
            p=blocks[b];q=blocks[a]
            if p&q!=p:continue
            different=any((need[i]&p)==p and q>>j&1 for i,j in strict)
            inc.append((b,int(different)))
        low.append(inc)
    sequence=[node[q] for pair in zip(l,r) for q in pair]
    def insert(vals,count):
        a=len(vals)
        if a==k:
            yield bytes(vals[h] for h in sequence)
            return
        # The next block has no successor already inserted.
        here=max((vals[b]+strict for b,strict in low[a]),default=0)
        for t in range(here,count):
            yield from insert(vals+[t],count)
        start=1+max((vals[b] for b,_ in low[a]),default=-1)
        for t in range(start,count+1):
            yield from insert([p+(p>=t) for p in vals]+[t],count+1)
    yield from insert([],0)

def audit(i):
    p=orders.reps[i]
    received=set(arrays(p))
    count=0;total=[0,0]
    def verify(w,also_primary):
        nonlocal count
        bits=sum(t%2 for r in w[:3] for t in r)
        for mask in range(1<<bits):
            ids,junctions=constraints(p,w,mask)
            if also_primary:
                coords,lab=orders.equalities(w,mask,p)
                assert [ids.index(t) for t in ids]==[lab.index(t) for t in lab]
            else:coords=None
            dims=[]
            for d in (0,1):
                if coords is None:
                    if next(orders_of_axis(ids,junctions,d),None) is None:break
                else:
                    actual=set(bytes(value for pair in row for value in pair)
                               for row in orders.axis_orders(coords,d,lab))
                    check=set(orders_of_axis(ids,junctions,d))
                    assert actual==check,(i,w,mask,d,len(actual),len(check))
                    if not actual:break
                    dims.append(len(actual))
            else:
                assert coords is not None,("omitted array",p,w,mask)
                count+=1
                for d in (0,1):total[d]+=dims[d]
    for w in orders.crossing_arrays(p):
        if w in received:
            received.remove(w);verify(w,True)
        else:
            # An extreme-wall inconsistency can already be excluded in
            # arrays(), although the primary routine tries its signs.
            bits=sum(t%2 for r in w[:3] for t in r)
            for mask in range(1<<bits):
                coords,lab=orders.equalities(w,mask,p)
                if all(next(orders.axis_orders(coords,d,lab),None) is not None for d in (0,1)):
                    raise AssertionError(("extra array",p,w,mask))
    for w in received: verify(w,False)
    assert count==orders.expected[i][0]
    print(i,''.join(map(str,p)),count,*total,flush=True)
    return count,*total

if __name__=='__main__':
    if not __debug__:raise RuntimeError('Assertions required.')
    seq=[11,9,12,8]+[i for i in orders.active if i not in (11,9,12,8)]
    with ProcessPoolExecutor(max_workers=int(sys.argv[1]) if len(sys.argv)>1 else 1) as pool:
        results=list(pool.map(audit,seq))
    print("Independently checked arrays and orders",*[sum(column) for column in zip(*results)])
\end{lstlisting}
\par\medskip\noindent\textbf{\texttt{placements.cpp}}\par\nopagebreak
\begin{lstlisting}
// Second count of the placements. No grid construction or bit sets
// indexed by the opposite order. Combine multiplicities of identical
// signatures, counting two kinds of obstruction independently.
#include <cstdint>
#include <array>
#include <vector>
#include <algorithm>
#include <cassert>
#include <iostream>
#ifdef NDEBUG
#error Enable assertions for verification.
#endif

using namespace std;
using Count = uint64_t;
struct Signature {
    array<Count,5> clashes{};
    Count parallel=0;
    bool operator<(const Signature& r) const {
        return clashes<r.clashes || (clashes==r.clashes && parallel<r.parallel);
    }
    void add(unsigned t){clashes.at(t/64)|=Count(1)<<(t%64);}
};
using Classes=vector<pair<Signature,Count>>;
Classes read_axis(int d,int n,int k,const array<int,18>& id){
    vector<Signature> rows;
    auto repeats=[&](int a){
        int i=9*a;
        return id[i]==id[i+3] && id[i+2]==id[i+5];
    };
    for(int q=0;q<k;q++){
        int L[18]{},R[18]{},wall=0;
        for(int i=0;i<n;++i){
            cin>>L[i]>>R[i];assert(cin && 0<=L[i] && L[i]<R[i]);
            wall=max(wall,R[i]);
        }
        // The extra marker conditions occur only for 1111 and 1112.
        if(repeats(0)){
            int a=9*d,b=9-a;
            if(repeats(d)&&L[id[a+4]]!=L[id[a+7]])continue;
            if(repeats(1-d)&&(R[id[b]]>R[id[b+4]]||L[id[b+6]]<L[id[b+7]]))continue;
        }
        Signature r;
        // Two coordinates per pair. An interior overlap on X
        // conflicts with either an overlap or a two-step span on Y,
        // and conversely.
        int t=0;
        for(int a=0;a<n;a++)for(int b=a+1;b<n;b++,t+=2){
            int l=max(L[a],L[b]),u=min(R[a],R[b]);
            if(l<u){r.add(t);r.add(t+1);}
            else if(l==u&&min(L[a],L[b])==0&&max(R[a],R[b])==wall)r.add(t+d);
        }
        // A conflict at a junction is a pair of forced parallel
        // diagonals. Compare the direction and transverse tests
        // for every unordered pair of steps on a common axis.
        t=0;
        for(int z:{0,1})for(int i=0;i<6;i++)for(int j=0;j<i;j++,t++){
            int u=9*z+i+i/2,v=9*z+j+j/2;
            int a=id[u],b=id[u+1],c=id[v],e=id[v+1];
            if(a==c||a==e||b==c||b==e)continue;
            auto common=[&](int h,int k,int l,int s){
                return R[h]==R[s]&&R[h]==L[k]&&R[h]==L[l];
            };
            bool hit=d==z?R[a]==R[c]:(common(a,b,c,e)||common(c,e,a,b));
            if(hit)r.parallel|=Count(1)<<t;
        }
        rows.push_back(r);
    }
    sort(rows.begin(),rows.end());
    Classes groups;
    for(auto& row:rows){
        if(groups.empty()||groups.back().first<row)groups.emplace_back(row,1);
        else groups.back().second++;
    }
    return groups;
}
int main(){
    ios_base::sync_with_stdio(false);cin.tie(nullptr);
    int n,m,k,arrays=0;Count placements=0,accepted=0;
    while(cin>>n&&n){
        cin>>m>>k;assert(n<=18&&n>0&&m>0&&k>0);
        ++arrays;
        array<int,18> id;
        for(auto& x:id){cin>>x;assert(cin&&x>=0&&x<n);}
        auto xs=read_axis(0,n,m,id),ys=read_axis(1,n,k,id);
        for(auto& [x,f]:xs)for(auto& [y,g]:ys){
            bool ok=true;
            for(int j=0;j<5;++j)if(x.clashes[j]&y.clashes[j]){ok=false;break;}
            if(!ok)continue;
            placements+=f*g;
            if(!(x.parallel&y.parallel))accepted+=f*g;
        }
    }
    assert(cin&&n==0&&arrays>0);cin>>ws;assert(cin.eof());
    cout<<arrays<<' '<<placements<<' '<<accepted<<endl;
}
\end{lstlisting}
\clearpage
\subsection{Testing the deletion sets}
\par\medskip\noindent\textbf{\texttt{contacts.cpp}}\par\nopagebreak
\begin{lstlisting}
// Input is generated by orders.py. Each instance contains a labelled array,
// followed by complete lists of weak orders on the two axes.
#include <iostream>
#include <cstdlib>
#include <ctime>
#include <utility>
#ifdef NDEBUG
#error Enable assertions for verification.
#endif
using namespace std;
#include "simple.hpp"
using u=uint32_t;
using z=uint64_t;
struct Axis {
 int w=0,l[20],r[20]; u inc[20],out[20];
 void read(int m){
    for(int i=0;i<m;i++){
        cin>>l[i]>>r[i];assert(cin && 0<=l[i]&&l[i]<r[i]&&r[i]<=42);
        w=max(w,r[i]);
    }
    // inc = interior overlap. out adds consecutive intervals spanning
    // both walls, which cannot have positive overlap on the other axis.
    for(int i=0;i<m;++i){
        inc[i]=out[i]=0;for(int j=0;j<i;++j){
            if(l[j]<r[i]&&l[i]<r[j])inc[i]|=1u<<j;
            if((l[j]==0&&r[j]==l[i]&&r[i]==w)||(l[i]==0&&r[i]==l[j]&&r[j]==w))out[i]|=1u<<j;
        }
        out[i]|=inc[i];
    }
 }
};
struct Arc{int a,i,j;};
struct Plane{
 u arc[2][32]{};
 void add(int a,int i,int j){if(i!=j)arc[a][i]|=1u<<j;}
 void add(Arc e){add(e.a,e.i,e.j);}
};
int m,n,lab[18],own[42][42],rec; Plane forced; int TOT=0;
long long ne=0,passed=0,split=0,bad=0,unres=0,checks=0,ntest=0; 
int frequency[32];
bool accept(const Plane &p){
    ++checks;
    Rapid r; return r.solve(m,n,p.arc);
}
struct Diag{Arc a,b;};
vector<pair<Diag,Diag>>opts;
bool test(Plane p, int i,const Axis&x,const Axis&y) {
    // If one choice is already present, the other contains their union.
    while(i<(int)opts.size()){
        auto &a=opts[i].first;auto &b=opts[i].second;
        auto has=[&](Arc c){return c.i==c.j||((p.arc[c.a][c.i]>>c.j)&1);};
        bool left=has(a.a)&&has(a.b),right=has(b.a)&&has(b.b);
        if(!left&&!right)break;
        auto d=left?b:a;p.add(d.a);p.add(d.b);
        i++;
    }
    if(i<(int)opts.size()){
        for(Diag d:{opts[i].first,opts[i].second}){
            Plane q=p;q.add(d.a);q.add(d.b);
            if(!test(q,i+1,x,y))return false;
        }
        return true;
    }
    if(!opts.empty()&&accept(p))return true;
    bad++;
    StripTest gt;gt.prepare(m,n,x.w,y.w,own,p.arc);
    if(gt.prove())return true;
    ++ntest;
    if(gt.certify(1))return true;
    unres++;
    frequency[m]++;
    if(unres<=10000){
        cout<<m<<" "<<n<<" "<<rec<<" ";for(int j=0;j<m;j++)cout<<x.l[j]<<" "<<y.l[j]<<" "<<x.r[j]<<" "<<y.r[j]<<" ";
        for(int a:{0,1})for(int j=0;j<=n;j++)cout<<p.arc[a][j]<<" ";
        for(int j=0;j<18;j++)cout<<lab[j]<<" ";
        cout<<'\n';if(unres<=5)cout.flush();
    }
    return false;
}
void verify(const Axis&x,const Axis&y){
    int w=x.w,h=y.w;
    assert(w<=42&&h<=42);
    for(int i=0;i<w;i++)fill(own[i],own[i]+h,-1);
    for(int k=0;k<m;k++)for(int i=x.l[k];i<x.r[k];i++)for(int j=y.l[k];j<y.r[k];j++){
        assert(own[i][j]<0);own[i][j]=k;
    }
    // A vertex for each side-connected free component. The rectangle
    // mask rec is used for diagnostics only.
    n=m;rec=0;
    for(int i=0;i<w;i++)for(int j=0;j<h;j++)if(own[i][j]<0){
        int l=i,r=i,b=j,t=j;int freq=1;int q[42*42],idx=0;
        q[0]=i*42+j;own[i][j]=n;
        while(idx<freq){
            int a=q[idx]/42,c=q[idx++]%42;
            l=min(l,a);r=max(r,a);b=min(b,c);t=max(t,c);
            auto add=[&](int f,int g){
                if(f>=0&&g>=0&&f<w&&g<h&&own[f][g]<0){own[f][g]=n;q[freq++]=f*42+g;}
            };
            add(a+1,c);add(a-1,c);add(a,c+1);add(a,c-1);
        }
        assert(n<29);
        if(freq==(r-l+1)*(t-b+1))rec|=1u<<n;
        n++;
    }
    Plane p;opts.clear();
    for(int i=0;i<w;i++)for(int j=0;j<h;j++){
        int sw=own[i][j];
        if(!i)p.add(0,n,sw);
        if(!j)p.add(1,n,sw);
        p.add(0,sw,i==w-1?n+1:own[i+1][j]);
        p.add(1,sw,j==h-1?n+1:own[i][j+1]);
        if(i==w-1||j==h-1)continue;
        int se=own[i+1][j],nw=own[i][j+1],nn=own[i+1][j+1];
        Diag d{{0,sw,nn},{1,se,nw}},e{{1,sw,nn},{0,nw,se}};
        // A marked role spanning two adjacent quadrants prevents either
        // diagonal from being an isolated corner contact.
        if((sw<m&&(sw==se||sw==nw))||(se<m&&(se==sw||se==nn))||
           (nw<m&&(nw==sw||nw==nn))||(nn<m&&(nn==se||nn==nw)))continue;
        {
            auto must=[&](Arc a){return (forced.arc[a.a][a.i]>>a.j)&1;};
            bool a=must(d.a)||must(d.b),b=must(e.a)||must(e.b);
            if(a&&b)return;
            if(a){p.add(d.a);p.add(d.b);}else if(b){p.add(e.a);p.add(e.b);}else opts.emplace_back(d,e);
        }
    }
    for(int a:{0,1})for(int i=0;i<m;i++)if(forced.arc[a][i]&~p.arc[a][i])return;
    passed++;
    Plane q=p;for(auto &[d,e]:opts){q.add(d.a);q.add(d.b);q.add(e.a);q.add(e.b);}
    if(accept(q))return;
    split++;
    test(p,0,x,y);
}
int main(){
    ios_base::sync_with_stdio(false);cin.tie(nullptr);
    int nx,ny;
    while(cin>>m&&m){
        TOT++;cin>>nx>>ny;assert(0<m&&m<=18&&nx>0&&ny>0);
        for(auto&v:lab){cin>>v;assert(cin&&v>=0&&v<m);}
        forced=Plane();
        for(int i=0;i<18;i++)if(i%3!=2)forced.add(i/9,lab[i],lab[i+1]);
        vector<Axis>X(nx),Y(ny);for(auto&x:X)x.read(m);for(auto&y:Y)y.read(m);
        // In the two cases with repeated endpoint pair horizontally
        // take the common left level, also the bottom level for 1111.
        bool repH=lab[0]==lab[3]&&lab[2]==lab[5];
        bool repV=lab[9]==lab[12]&&lab[11]==lab[14];
        if(repH){
            X.erase(remove_if(X.begin(),X.end(),[](const Axis& x){
                return x.l[lab[1]]!=x.l[lab[7]];
            }),X.end());
            if(repV){
               X.erase(remove_if(X.begin(),X.end(),[](const Axis& x){
                   return x.r[lab[13]]<x.r[lab[9]]||x.l[lab[16]]>x.l[lab[15]];
               }),X.end());
            }
            Y.erase(remove_if(Y.begin(),Y.end(),[](const Axis& y){
                return ((lab[9]==lab[12]&&lab[11]==lab[14])&&y.l[lab[10]]!=y.l[lab[16]])||
                       y.r[lab[4]]<y.r[lab[0]]||y.l[lab[7]]>y.l[lab[6]];
            }),Y.end());
        }
        nx=X.size();ny=Y.size();
        if(!nx||!ny)continue;
        // Pair orders in batches of 64. Remove (overlap,overlap),
        // (overlap,two-role) and (two-role,overlap) for every pair.
        int num=(ny+63)/64;vector<vector<vector<z>>> f(2,vector<vector<z>>(400,vector<z>(num)));
        for(int i=0;i<ny;++i)for(int j=0;j<m;++j)for(int t=0;t<j;++t){
            if(Y[i].inc[j]>>t&1)f[0][j*20+t][i/64]|=1ull<<(i%64);
            if(Y[i].out[j]>>t&1)f[1][j*20+t][i/64]|=1ull<<(i%64);
        }
        for(auto &x:X){
            vector<z> ok(num,~0ull);if(ny%64)ok.back()=(1ull<<(ny%64))-1;
            for(int j=0;j<m;++j)for(int t=0;t<j;++t)if(x.out[j]>>t&1){
                auto &w=f[x.inc[j]>>t&1][j*20+t];for(int i=0;i<num;i++)ok[i]&=~w[i];
            }

            for(int j=0;j<num;++j)for(z v=ok[j];v;v&=v-1){
                auto &y=Y[j*64+__builtin_ctzll(v)];
                ++ne;verify(x,y);
            }
        }
    }
    if(!cin || m!=0 || !TOT || unres){
        cerr<<"input failure or unresolved cases: "<<unres<<endl;return 1;
    }
    cin>>ws;assert(cin.eof());
    cout<<TOT<<' '<<ne<<' '<<passed<<' '<<split<<' '<<bad<<' '<<ntest<<' '<<unres<<endl;
}
\end{lstlisting}
\par\medskip\noindent\textbf{\texttt{simple.hpp}}\par\nopagebreak
\begin{lstlisting}
#pragma once
#include "bridges.hpp"
// Fast test without any splits. A positive result is always rechecked
// by reachability with the current partition, including cached candidates.
struct Rapid {
    using U=uint32_t;
    using Cert=std::array<U,4>;
    U adj[2][32],back[2][32],all,marks;
    int m,n;
    U reach(const U arr[],int s,U available){
        U todo=arr[s]&available,seen=todo;
        while(todo){
            int i=__builtin_ctz(todo);
            todo&=todo-1;
            U row=arr[i]&available;
            todo|=row&~seen;seen|=row;
        }
        return seen;
    }
    bool thorough(U del){
        U open=all^del,turns=open;
        for(int d:{0,1}){
            U forward=reach(adj[d],n,open);
            turns&=forward;
            if(!turns)return true;
            U reverse=reach(back[d],n+1,forward);
            turns&=reverse;
            if(!turns)return true;
        }
        if(turns&~marks)return false; // an unresolved pocket
        if(__builtin_popcount(turns)<4)return true;
        U pairs[2][32]{};
        for(int d:{0,1})for(U t=turns;t;t&=t-1){
            int i=__builtin_ctz(t);
            U z=reach(adj[d],i,open)&turns&~(1u<<i);
            pairs[d][i]|=z;
            for(;z;z&=z-1)pairs[d][__builtin_ctz(z)]|=1u<<i;
        }
        while(__builtin_popcount(turns)>=4){
            U keep=turns;
            for(U t=turns;t;t&=t-1){
                int i=__builtin_ctz(t);
                if(!(pairs[0][i]&turns)||!(pairs[1][i]&turns))keep&=~(1u<<i);
            }
            if(keep==turns)return false;
            turns=keep;
        }
        return true;
    }
    alignas(64) U path[2][128];
    int count[2]{},steps;
    // If enumeration encounters a cycle or its limit, use reachability.
    bool build(int axis,int u,U mask){
        if(++steps>2500)return false;
        U row=adj[axis][u];
        if(row&mask)return false;
        if(row&(1u<<(n+1))){
            if(count[axis]>=128)return false;
            path[axis][count[axis]++]=mask;
        }
        for(row&=all;row;row&=row-1){
            if(!build(axis,__builtin_ctz(row),mask|(row&-row)))return false;
        }
        return true;
    }
    bool exact;
    bool pass(U del){
        if(!exact)return thorough(del);
        U turns=all;
        for(int d:{0,1}){
            U cover=0;
            for(int j=0;j<count[d];++j){
                U row=path[d][j];
                cover|=(row&del)?0:row;
            }
            turns&=cover;
        }
        if(turns&~marks)return false; // an unresolved pocket
        while(__builtin_popcount(turns)>=4){
            U keep=turns;
            for(int d:{0,1}){
                U used=0;
                for(int j=0;j<count[d];++j){
                    U row=path[d][j],present=row&turns;
                    if(!(row&del)&&(present&(present-1)))used|=present;
                }
                keep&=used;
            }
            if(keep==turns)return false;
            turns=keep;
        }
        return true;
    }
    std::vector<U> candidates;
    Cert solution;
    bool audit(){
        U chosen=0;
        for(U d:solution) {
            assert(!(chosen&d));chosen|=d;
            assert(thorough(d));
        }
        assert(chosen==all);
        return true;
    }
    bool combine(int start,int level,U taken){
        if(level==3){
            solution[3]=all^taken;
            return pass(solution[3]);
        }
        for(int i=start;i<int(candidates.size());++i)if(!(candidates[i]&taken)){
            solution[level]=candidates[i];
            if(combine(i+1,level+1,taken|candidates[i]))return true;
        }
        return false;
    }
    template<class Graph>
    bool solve(int marked,int vertices,const Graph& arcs){
        m=marked;n=vertices;all=(1u<<n)-1;marks=(1u<<m)-1;
        for(int d:{0,1}){
            std::fill(back[d],back[d]+n+2,0);
            U ends=0;
            for(int i=0;i<m;i++)if(arcs[d][i]>>(n+1)&1)ends|=1u<<i;
            for(int i=0;i<=n;++i){
                U row=arcs[d][i];
                // A direct marked-to-marked two-role route is excluded.
                if(i<m&&(arcs[d][n]>>i&1))row&=~ends;
                adj[d][i]=row;
                for(;row;row&=row-1)back[d][__builtin_ctz(row)]|=1u<<i;
            }
        }
        steps=0;exact=build(0,n,0)&&build(1,n,0);
        static std::vector<Cert> saved[32][32];
        auto& store=saved[m][n];
        for(int j=0;j<int(store.size());++j){
            int i=0;
            while(i<4&&pass(store[j][i]))++i;
            if(i==4){std::swap(store[0],store[j]);solution=store.front();return audit();}
            std::swap(store[j][0],store[j][i]);
        }
        for(int k=1;k<=std::min(n,5);++k){
            for(U x=(1u<<k)-1;x<=all;){
                bool ok=true;
                if(n<=20){
                    // Every smaller nonempty set was recomputed on this graph.
                    static unsigned char sufficient[1u<<20];
                    for(U row=x;row;row&=row-1)
                        if(sufficient[x^(row&-row)]){ok=false;break;}
                    sufficient[x]=!ok||pass(x);
                    if(ok&&sufficient[x])candidates.push_back(x);
                }else {
                    for(U y:candidates)if((x&y)==y){ok=false;break;}
                    if(ok&&pass(x))candidates.push_back(x);
                }
                U r=x&-x,t=x+r;x=(((t^x)>>2)/r)|t;
            }
            if(combine(0,0,0)){
                if(store.size()>127)store.pop_back();
                store.push_back(solution);
                std::swap(store.front(),store.back());return audit();
            }
        }
        return false;
    }
};
\end{lstlisting}
\par\medskip\noindent\textbf{\texttt{gates.hpp}}\par\nopagebreak
\begin{lstlisting}
#pragma once
#include <algorithm>
#include <array>
#include <unordered_set>
#include <unordered_map>
#include <vector>
#include <cassert>
#include <cstdint>

// Four disjoint sufficient deletions, with optional gate splits on a pocket.
// A gate is an incident horizontal/vertical arc to a known role or a wall.
// A split suppresses two families of gates with disjoint sets of pocket tiles.
struct GateTest {
    using U = std::uint32_t;
    using Rows = std::array<U,32>;
    using List = std::vector<U>;
    int m,n,w,h;
    int cells[42][42];
    int lo[2][32]{},hi[2][32]{},area[32]{};
    Rows adj[2],reach[2];
    U all,marks;
    struct Gate { int axis,i,j,side,at,external; };
    struct Part { U first,second; };
    struct Pocket {
        int id;
        std::vector<Gate> gates;
        std::vector<Part> ways[5]; // no full H, no full V, singleton, no direct H bridge, no direct V bridge
        bool rectangular;
        int hypothesis=0, choice=-1;
    };
    std::vector<Pocket> pockets;
    static U bit(int i){return U(1)<<i;}
    static int idx(U u){return __builtin_ctz(u);}
    // x and y are gates in pocket id. Is a single tile using both possible?
    bool compatible(int id,Gate x,Gate y,int forbidden){
        if(x.axis==y.axis){
            if(x.side==y.side)return x.at==y.at;
            if(x.side>y.side)std::swap(x,y);
            if(x.at>=y.at||x.axis+3==forbidden)return false;
            if(x.axis==forbidden&&x.at==lo[x.axis][id]&&y.at==hi[y.axis][id])return false;
            for(int j=lo[1-x.axis][id];j<hi[1-x.axis][id];++j){
                int i=x.at;
                while(i<y.at&&(x.axis?cells[j][i]:cells[i][j])==id)++i;
                if(i==y.at)return true;
            }
            return false;
        }
        if(x.axis)std::swap(x,y);
        if(x.external==y.external&&x.external<m)return false;
        int a=x.at-x.side,b=y.at-y.side;
        return 0<=a&&a<w&&0<=b&&b<h&&cells[a][b]==id;
    }
    void splits(Pocket& p,int forbidden){
        int k=p.gates.size();
        if(k>16)return; // A larger pocket is still available for deletion en bloc.
        U nb[16]{};
        for(int i=0;i<k;++i)for(int j=0;j<k;++j)
            if(!compatible(p.id,p.gates[i],p.gates[j],forbidden))nb[i]|=bit(j);
        auto common=[&](U s){
            U res=bit(k)-1;
            for(;s;s&=s-1)res&=nb[idx(s)];
            return res;
        };
        auto& ways=p.ways[forbidden];
        for(U left=1;left<bit(k);++left){
            U right=common(left);
            if(left<right&&common(right)==left)ways.push_back({left,right});
        }
        std::stable_sort(ways.begin(),ways.end(),[](Part u,Part v){
            return __builtin_popcount(u.first|u.second)>__builtin_popcount(v.first|v.second);
        });
    }
    template<class Grid,class Graph>
    void prepare(int marked,int vertices,int width,int height,const Grid& owners,const Graph& arcs){
        m=marked;n=vertices;w=width;h=height;
        assert(0<m&&m<=n&&n<=29&&w<=42&&h<=42);
        all=bit(n)-1;marks=bit(m)-1;
        for(int d:{0,1}){
            std::fill(lo[d],lo[d]+32,42);
            std::fill(hi[d],hi[d]+32,0);
            lo[d][n+1]=d?h:w;
            U ends=0;
            for(int i=0;i<m;i++)if(arcs[d][i]&bit(n+1))ends|=bit(i);
            for(int i=0;i<=n;++i){
                adj[d][i]=arcs[d][i];
                if(i<m&&(arcs[d][n]&bit(i)))adj[d][i]&=~ends;
            }
        }
        std::fill(area,area+32,0);
        for(int x=0;x<w;++x)for(int y=0;y<h;++y){
            int id=cells[x][y]=owners[x][y];area[id]++;
            lo[0][id]=std::min(lo[0][id],x);lo[1][id]=std::min(lo[1][id],y);
            hi[0][id]=std::max(hi[0][id],x+1);hi[1][id]=std::max(hi[1][id],y+1);
        }
        pockets.clear();
        for(int i=m;i<n;++i){
            pockets.emplace_back();auto& p=pockets.back();p.id=i;
            p.rectangular=area[i]==(hi[0][i]-lo[0][i])*(hi[1][i]-lo[1][i]);
            for(int d:{0,1})for(int j=0;j<=m;++j){
                int a=j<m?j:n,b=j<m?j:n+1;
                if(adj[d][a]&bit(i))p.gates.push_back({d,a,i,0,hi[d][a],a});
                if(adj[d][i]&bit(b))p.gates.push_back({d,i,b,1,lo[d][b],b});
            }
            for(int d:{0,1})splits(p,d);
        }
        std::stable_sort(pockets.begin(),pockets.end(),[](const Pocket&x,const Pocket&y){
            return x.gates.size()>y.gates.size();
        });
    }
    int roles,extra[32];
    U primary,single;
    Rows blocked[32][2];
    List candidates,solution;
    bool assemble(){
        roles=n;primary=0;single=marks;
        for(auto& p:pockets)if(p.hypothesis==2){assert(p.rectangular);single|=bit(p.id);}
        else if(p.choice>=0){
            int i=p.id;
            if(roles>=30)return false;
            primary|=bit(i);extra[i]=roles++;
            auto add=[&](int r,U s){
                blocked[r][0].fill(0);blocked[r][1].fill(0);
                for(;s;s&=s-1){
                    Gate g=p.gates[idx(s)];blocked[r][g.axis][g.i]|=bit(g.j);
                }
            };
            Part t=p.ways[p.hypothesis][p.choice];
            assert(!(t.first&t.second));
            for(U x=t.first;x;x&=x-1)for(U y=t.second;y;y&=y-1)
                assert(!compatible(i,p.gates[idx(x)],p.gates[idx(y)],p.hypothesis));
            add(i,t.first);add(extra[i],t.second);
        }
        candidates.clear();solution.clear();
        return true;
    }
    bool pass(U d){
        U removed=d&all&~primary;
        for(U u=d&primary;u;u&=u-1)if(d>>extra[__builtin_ctz(u)]&1u)removed|=u&-u;
        U turns = all & ~removed;
        for(int a:{0,1}){
            auto& row=reach[a];
            for(int i=0;i<=n;i++)row[i]=adj[a][i]&~removed;
            for(U u=d&(primary|~all);u;u&=u-1){
                auto &bl=blocked[__builtin_ctz(u)][a];
                for(int i=0;i<=n;i++)row[i]&=~bl[i];
            }
            U seen=row[n]&all,todo=seen,end=0;
            while(todo){
                int j=__builtin_ctz(todo);todo&=todo-1;
                todo|=row[j]&all&~seen;seen|=row[j]&all;
                if(row[j]>>(n+1))end++;
            }
            if(!end)return true;
            for(U u=seen;u;u&=u-1){
                int i=__builtin_ctz(u);
                for(U v=seen;v;v&=v-1){
                    int j=__builtin_ctz(v);
                    if(row[j]>>i&1u)row[j]|=row[i];
                }
            }
            turns&=seen;
            for(U v=turns;v;v&=v-1)if(!(row[__builtin_ctz(v)]>>(n+1)))turns^=v&-v;
            if(!turns)return true;
        }
        if(turns&~single)return false;
        while(__builtin_popcount(turns)>=4){
            U next=turns;
            for(int a:{0,1}){
                U used=0;
                for(U u=turns;u;u&=u-1){
                    U w=reach[a][__builtin_ctz(u)]&turns&~(u&-u);
                    if(w)used|=w|(u&-u);
                }
                next&=used;
            }
            if(next==turns)return false;
            turns=next;
        }
        return true;
    }
    bool branch(int j,U d){
        if(solution.size()==3){
            U last=((1u<<roles)-1)^d;
            if(!pass(last))return false;
            solution.push_back(last);return true;
        }
        for(int i=j;i<int(candidates.size());i++)if(!(d&candidates[i])){
            solution.push_back(candidates[i]);
            if(branch(i+1,d|candidates[i]))return true;
            solution.pop_back();
        }
        return false;
    }
    using Cert = std::array<U,4>;
    struct Hash {
        std::size_t operator()(const List& k)const{
            std::size_t h=1;
            for(U v:k)h=(h^v)*0x9E3779B97F4A7C15ULL;
            return h;
        }
    };
    // Validate every split without using compatible(). Shrink a proposed
    // rectangle to the footprint of grid cells meeting its open interior.
    // Two used gates must still be on the corresponding footprint sides.
    // Positions of sides not prescribed by the pair play no role.
    void check_footprints(const Pocket& p){
        int v=p.id,hyp=p.hypothesis;
        if(hyp==2){
            for(int x=lo[0][v];x<hi[0][v];++x)
                for(int y=lo[1][v];y<hi[1][v];++y)assert(cells[x][y]==v);
            return;
        }
        if(p.choice<0)return;
        Part pair=p.ways[hyp][p.choice];
        for(U left=pair.first;left;left&=left-1){
            auto a=p.gates[idx(left)];
            for(U right=pair.second;right;right&=right-1){
                auto b=p.gates[idx(right)];
                if(a.axis!=b.axis&&a.external==b.external&&a.external<m)continue;
                int req[4]={-1,-1,-1,-1};
                int s=2*a.axis+a.side,t=2*b.axis+b.side;
                if(s==t&&a.at!=b.at)continue;
                req[s]=a.at;req[t]=b.at;
                if(hyp>=3&&req[2*(hyp-3)]>=0&&req[2*(hyp-3)+1]>=0)continue;
                if(hyp<=1&&req[2*hyp]==lo[hyp][v]&&req[2*hyp+1]==hi[hyp][v])continue;
                // It suffices to check a shortest positive footprint
                // in each direction, retaining the prescribed sides.
                auto possible=[&](int dim,int u,int& e){
                    int l=req[2*dim],r=req[2*dim+1];
                    if(l>=0&&u!=l)return false;
                    e=l>=0&&r>=0?r:u+1;
                    return (r<0||r==e)&&u<e&&e<=hi[dim][v];
                };
                for(int x=lo[0][v];x<hi[0][v];++x){
                    int X,Y;if(!possible(0,x,X))continue;
                    for(int y=lo[1][v];y<hi[1][v];++y){
                        if(!possible(1,y,Y))continue;
                        bool outside=false;
                        for(int i=x;i<X;i++)for(int j=y;j<Y;j++)if(cells[i][j]!=v)outside=true;
                        assert(outside);
                    }
                }
            }
        }
    }
    // Independent breadth-first searches recheck each accepted partition.
    void audit(){
        for(const auto& p:pockets)check_footprints(p);
        assert(solution.size()==4);
        U used=0;
        for(U d:solution) {
            assert(!(d&used));used|=d;
            U deleted=0;
            for(int v=0;v<n;++v)if((d&bit(v))&&
               (!(primary&bit(v))||(d&bit(extra[v]))))deleted|=bit(v);
            Rows paths[2]{};
            U both=all&~deleted;
            for(int a:{0,1}){
                Rows arcs{};
                for(int v=0;v<=n;++v)arcs[v]=adj[a][v]&~deleted;
                for(int v=0;v<n;++v)if(primary&bit(v)){
                    for(int e:{v,extra[v]})if(d&bit(e)){
                        for(int t=0;t<=n;++t)arcs[t]&=~blocked[e][a][t];
                    }
                }
                for(int v=n;v>=0;--v) {
                    if(v!=n&&!(paths[a][n]&bit(v)))continue;
                    U seen=bit(v),todo=seen;
                    while(todo){
                        int j=idx(todo);todo&=todo-1;
                        U newly=arcs[j]&~seen;
                        todo|=newly&all;seen|=newly;
                    }
                    paths[a][v]=seen;
                    if(v<n&&!(seen&bit(n+1)))both&=~bit(v);
                }
                both&=paths[a][n];
            }
            assert(!(both&~single));
            while(__builtin_popcount(both)>=4){
                U old=both;
                for(U q=old;q;q&=q-1){
                    int i=idx(q);
                    for(int a:{0,1}) {
                        bool supported=false;
                        for(U r=both&~bit(i);r;r&=r-1){
                            int j=idx(r);
                            if((paths[a][i]&bit(j))||(paths[a][j]&bit(i)))supported=true;
                        }
                        if(!supported)both&=~bit(i);
                    }
                }
                assert(both!=old);
            }
        }
        assert(used==bit(roles)-1);
    }
    bool solve(){
        if(!assemble())return false;
        static std::unordered_set<List,Hash> missed;
        static std::unordered_map<U,std::vector<Cert>> found;
        auto& candidatesSaved=found[(U(n)<<10)|(U(m)<<5)|U(roles)];
        for(int i=0;i<int(candidatesSaved.size());++i){
            bool ok=true;
            for(U d:candidatesSaved[i])if(!pass(d)){ok=false;break;}
            if(ok){
                std::swap(candidatesSaved[i],candidatesSaved[0]);
                solution.assign(candidatesSaved[0].begin(),candidatesSaved[0].end());audit();
                return true;
            }
        }
        List key{U(n),U(single),U(primary)};
        key.reserve(4+2*(n+1)*(roles-n+1));
        for(auto& row:adj)key.insert(key.end(),row.begin(),row.begin()+n+1);
        for(U t=primary;t;t&=t-1){
            int i=idx(t);key.push_back(extra[i]);
            for(int j:{i,extra[i]})for(auto& row:blocked[j])
                key.insert(key.end(),row.begin(),row.begin()+n+1);
        }
        // A cached failure never proves a case.
        if(missed.count(key))return false;
        U bound=1u<<roles;
        for(int z=1;z<=std::min(5,roles);z++){
            for(U d=(1u<<z)-1;d<bound;){
                bool ok=true;
                for(U c:candidates)if((c&d)==c){ok=false;break;}
                if(ok&&pass(d))candidates.push_back(d);
                U r=d&-d,t=d+r;d=(((t^d)>>2)/r)|t;
            }
            if(branch(0,0)){
                assert(solution.size()==4);
                if(candidatesSaved.size()>=24)candidatesSaved.pop_back();
                candidatesSaved.push_back({solution[0],solution[1],solution[2],solution[3]});
                std::swap(candidatesSaved.front(),candidatesSaved.back());audit();
                return true;
            }
        }
        if(missed.size()>64000)missed.clear();
        missed.emplace(std::move(key));
        return false;
    }
    bool choose(int k){
        if(k<0)return solve();
        auto& p=pockets[k];
        if(p.hypothesis==2)return choose(k-1);
        // Any single split is stronger than leaving the chamber unsplit.
        if(p.ways[p.hypothesis].empty())return choose(k-1);
        for(int i=0;i<int(p.ways[p.hypothesis].size());++i){
            p.choice=i;
            bool ok=choose(k-1);p.choice=-1;
            if(ok)return true;
        }
        return false;
    }
    bool prove(int k=0){
        if(k==int(pockets.size()))return false;
        auto& p=pockets[k];
        int cases=p.rectangular?3:2;
        for(int a=0;a<cases;++a){
            p.hypothesis=a;
            bool ok=choose(k)||prove(k+1);
            p.hypothesis=0;
            if(!ok)return false;
        }
        return true;
    }
};
\end{lstlisting}
\par\medskip\noindent\textbf{\texttt{bridges.hpp}}\par\nopagebreak
\begin{lstlisting}
#pragma once
#include "gates.hpp"

// First discharge the case of no tile connecting two opposite gates. Otherwise
// mark the lowest/highest (respectively leftmost/rightmost) bridge,
// and enumerate its allowed transverse endpoint ranks on the marked grid.
struct StripTest : GateTest {
    struct Arc { int a,i,j; };
    struct Pair { Arc e[2]; };
    struct Choice { Pair opt[2]; };
    bool verifyChild(int newN,int W,int H,int (&owner)[42][42],int from[],int selected,
                     int axis,int first,bool isLow,int depth){
        Rows arcs[2]{};
        std::vector<Choice> choices;
        auto put=[&](Arc e){
            int i=from[e.i],j=from[e.j];
            if(e.i!=e.j&&(i==j||(adj[e.a][i]&bit(j))))arcs[e.a][e.i]|=bit(e.j);
        };
        for(int x=0;x<W;++x)for(int y=0;y<H;++y){
            int a=owner[x][y];
            if(x==0)put({0,newN,a});
            if(y==0)put({1,newN,a});
            put({0,a,x+1<W?owner[x+1][y]:newN+1});
            put({1,a,y+1<H?owner[x][y+1]:newN+1});
            if(x+1==W||y+1==H)continue;
            int b=owner[x+1][y],c=owner[x][y+1],d=owner[x+1][y+1];
            if((a<=m&&(a==b||a==c))||(b<=m&&(b==a||b==d))||
               (c<=m&&(c==a||c==d))||(d<=m&&(d==b||d==c)))continue;
            Pair one{{{0,a,d},{1,b,c}}},two{{{1,a,d},{0,c,b}}};
            choices.push_back({one,two});
        }
        auto evaluate=[&](){
            StripTest child;
            child.prepare(m+1,newN,W,H,owner,arcs);
            U inc=0;
            for(int i=0;i<m;++i)inc|=child.adj[axis][i];
            inc|=child.adj[axis][newN];
            if(!(inc&bit(m))||!(child.adj[axis][m]&(marks|bit(newN+1))))return true;
            if(child.solve())return true;
            // A residual pocket on the excluded side with no link to
            // the new tile has no bridge by our extremal choice.
            for(auto& p:child.pockets){
                int j=p.id;
                if(from[j]!=selected||(child.adj[axis][m]&bit(j))||(child.adj[axis][j]&bit(m)))continue;
                if(isLow?child.hi[1-axis][j]<=first:child.lo[1-axis][j]>=first)
                    if(child.under(j,axis))return true;
            }
            return child.certify(depth-1);
        };
        auto save0=arcs[0],save1=arcs[1];
        for(auto& c:choices)for(auto& option:c.opt)for(auto e:option.e)put(e);
        if(evaluate())return true;
        arcs[0]=save0;arcs[1]=save1;
        // When one option adds nothing, the other covers the union.
        std::vector<Choice> remaining;
        for(auto& c:choices){
            auto a=arcs[0],b=arcs[1];
            for(auto e:c.opt[0].e)put(e);
            bool same0=arcs[0]==a&&arcs[1]==b;
            arcs[0]=a;arcs[1]=b;
            for(auto e:c.opt[1].e)put(e);
            if(same0)continue;
            if(arcs[0]==a&&arcs[1]==b){
                for(auto e:c.opt[0].e)put(e);
            }else{
                arcs[0]=a;arcs[1]=b;
                remaining.push_back(c);
            }
        }
        choices.swap(remaining);save0=arcs[0];save1=arcs[1];
        if(choices.size()>20)return false;
        for(U subset=0;subset<bit(choices.size());++subset){
            arcs[0]=save0;arcs[1]=save1;
            for(int i=0;i<int(choices.size());++i)
                for(auto e:choices[i].opt[(subset>>i)&1].e)put(e);
            if(!evaluate())return false;
        }
        return true;
    }
    bool placement(int j,int d,int left,int right,bool first,int depth,int start,int stop){
        // Triple-grid coordinates. Old ranks are multiples of 3. Two
        // endpoints within the same open gap can use the two interior ranks.
        int cuts[2][45],k[2]={},extent[2]={w,h};
        for(int a:{0,1}){
            for(int i=0;i<=extent[a];++i)cuts[a][k[a]++]=3*i;
            if(a!=d){
                if(left%3)cuts[a][k[a]++]=left;
                if(right%3)cuts[a][k[a]++]=right;
                std::sort(cuts[a],cuts[a]+k[a]);
            }
        }
        int W=k[0]-1,H=k[1]-1;
        if(W>42||H>42)return false;
        int original[42][42],owner[42][42],from[32],newN=m+1;
        for(int a=0;a<m;++a)from[a]=a;
        from[m]=j;
        for(int x=0;x<W;++x)for(int y=0;y<H;++y){
            int u=original[x][y]=cells[cuts[0][x]/3][cuts[1][y]/3];
            owner[x][y]=u<m?u:-1;
            int t=d?x:y,s=d?y:x;
            if(start<=s&&s<stop&&left<=cuts[1-d][t]&&cuts[1-d][t]<right){
                if(u!=j)return true; // impossible bridge placement
                owner[x][y]=m;
            }
        }
        int q[42*42];
        for(int x=0;x<W;++x)for(int y=0;y<H;++y)if(owner[x][y]<0){
            if(newN>=29)return false;
            from[newN]=original[x][y];
            int t=0;
            auto add=[&](int a,int b){
                if(a<0||b<0||a>=W||b>=H||owner[a][b]>=0)return;
                assert(original[a][b]==from[newN]);
                owner[a][b]=newN;q[t++]=42*a+b;
            };
            add(x,y);
            for(int p=0;p<t;++p){
                int a=q[p]/42,b=q[p]%42;
                add(a-1,b);add(a+1,b);add(a,b-1);add(a,b+1);
            }
            ++newN;
        }
        from[newN]=n;from[newN+1]=n+1;
        int edge=std::lower_bound(cuts[1-d],cuts[1-d]+k[1-d],first?left:right)-cuts[1-d];
        return verifyChild(newN,W,H,owner,from,j,d,edge,first,depth);
    }
    bool under(int j,int d){
        int i=0;while(pockets[i].id!=j)++i;
        std::swap(pockets[0],pockets[i]);
        if(pockets[0].ways[d+3].empty())splits(pockets[0],d+3);
        pockets[0].hypothesis=d+3;
        bool ok=choose(0)||prove(1);
        pockets[0].hypothesis=0;
        std::swap(pockets[0],pockets[i]);
        return ok;
    }
    bool allStrips(int j,int d,bool first,int depth){
        int x=3*lo[1-d][j],y=3*hi[1-d][j];
        bool in[43]{},out[43]{};
        for(auto& p:pockets)if(p.id==j)
            for(auto& g:p.gates)if(g.axis==d)(g.side?out:in)[g.at]=true;
        for(int s=lo[d][j];s<hi[d][j];++s)if(in[s])
          for(int t=s+1;t<=hi[d][j];++t)if(out[t])
        for(int l=x;l<y;++l)if(l%3!=2)
            for(int r=l+1;r<=y;++r)if(r%3!=2||r==l+1)
                if(!placement(j,d,l,r,first,depth,s,t))return false;
        return true;
    }
    bool certify(int depth=1){
        if(prove())return true;
        if(depth<=0)return false;
        for(int i=0;i<int(pockets.size());++i){
            int j=pockets[i].id;
            for(int d:{0,1})if(under(j,d)){
                if(allStrips(j,d,true,depth)||allStrips(j,d,false,depth))return true;
            }
        }
        return false;
    }
};
\end{lstlisting}
\end{document}